\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in,headheight=15pt,headsep=18pt,footskip=27pt]{geometry}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{ink}{HTML}{183951}\definecolor{sea}{HTML}{126273}
\usepackage[unicode,colorlinks,allcolors=sea,pdftitle={Quadratic twists of automorphic forms},pdfauthor={Ramin Takloo-Bighash}]{hyperref}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\A}{\mathbb A}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\OO}{\mathcal O}\newcommand{\N}{\mathrm N}
\newcommand{\m}{\mathfrak m}\newcommand{\n}{\mathfrak n}\newcommand{\p}{\mathfrak p}
\newcommand{\fa}{\mathfrak a}\newcommand{\fb}{\mathfrak b}
\newcommand{\fc}{\mathfrak c}\newcommand{\fd}{\mathfrak d}
\newcommand{\bk}{\mathbf k}\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\1}{\mathbf1}\newcommand{\e}{\mathrm e}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\eps}{\varepsilon}\newcommand{\dd}{\,d}\newcommand{\dx}{\,d^\times}
\newcommand{\calF}{\mathcal F}

\newcommand{\Res}{\operatorname{Res}}
\newcommand{\diag}{\operatorname{diag}}
\allowdisplaybreaks[3]
\numberwithin{equation}{section}
\author{Ramin Takloo-Bighash}

\title{Quadratic twists of automorphic forms}
\makeatletter\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.15em}}\makeatother
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Quadratic twists of automorphic forms}\\[9pt]
{\large Ramin Takloo-Bighash}
\end{center}
\begin{abstract}
For any two distinct fixed fundamental discriminants of the same
sign, at least $10^{-16}-o(1)$ of the level-one Hecke eigenforms
have both central twists nonzero in each compatible weight $K$.
We obtain the same lower fraction of product Gaussian mass in every
fixed open rectangle for their normalized logarithms. The pair may
vary if the conductors are $K^{o(1)}$ and the primitive character
inducing the product has conductor bounded by a fixed power of
$\log K$. For one twist of conductor $q\ll K^\delta$,
$0\le\delta<1/2$, and positive root number, the lower limit is at
least $(1-2\delta)/(4+\delta)$. For a fixed twist of negative root
number, at least $37/64-o(1)$ of the forms have a simple central
zero. We also bound the tail of the order of vanishing for either
sign. These results hold in both ordinary and harmonic counting.
Over any totally real field we obtain at least one quarter in
ordinary counting for a fixed twist at arbitrary fixed level with
compatible local signs and positive global sign.
Two differences of an angular phase give the cancellation needed for
the longer mollifier. To force an intersection we also project onto
Hecke eigenvalues indexed by primes and products of two primes.

The results of this paper have been formalized in Lean 4 relative to explicitly stated hypotheses, including standard results from the literature and conditions on the mathematical data. The formalization comprises 318,002 lines of Lean source and 11,308 indexed theorems. The code, verification records and documentation of the mathematical assumptions are publicly available on GitHub.
\end{abstract}

\begingroup
\par
\endgroup

\section{Introduction}\label{intro}
How often do two prescribed quadratic twists of the same modular form
both have nonzero central $L$-values? We count forms one weight at a
time, without averaging over weights. Our first three results
(Parts~I--III) concern normalized holomorphic Hecke cusp forms of
level one over $\Q$. They hold in both ordinary and harmonic counting.

\smallskip
\noindent\emph{(1) Simultaneous nonvanishing.}
Fix two distinct fundamental discriminants of the same sign.
In every sufficiently large weight for which both twists have root
number $+1$, a positive proportion of the forms have both
central values nonzero (Theorem~\ref{thm:pair}).

\smallskip
\noindent\emph{(2) One twist.}
Fix a quadratic twist and consider weights for which its root
number is $+1$. As the weight tends to infinity, the proportion
of forms with nonzero central value has lower limit at least $1/4$
(Theorem~\ref{thm:density}).

\smallskip
\noindent\emph{(3) Simple zeros.}
When the root number is $-1$, the functional equation forces the
central value to vanish. The zero is simple precisely when the
first derivative at the center is nonzero. For a fixed twist,
Theorem~\ref{thm:ranktails} gives a lower limit of at least $37/64$
(about $57.8\%$) for the proportion of forms with a simple central zero.

\smallskip
\noindent\emph{(4) Hilbert modular forms.}
In Part~IV we extend the one-quarter bound in~(2) to a fixed quadratic
twist of Hilbert newforms of trivial central character and any fixed
level over a totally real field. We count each newform once within
each family with compatible local signs and positive global sign.
The weights are even and at least four at every real place, and
their product tends to infinity (Theorem~\ref{main}).

\medskip
\noindent
Why does~(1) require a new argument? The one-quarter bound in~(2),
applied separately to each twist, would allow the two sets of forms
to be disjoint. Even a mixed mollified moment with the expected
leading constant leaves this question open. To prove~(1), we estimate
how much of the variance of the sum of the two mollified values is
detected by a polynomial in Hecke eigenvalues.

In the classical setting let $K=2\ell$ be an
even positive integer, $S_K=S_K(\mathrm{SL}_2(\mathbb Z))$ and
$d=\dim S_K=K/12+O(1)$. Denote by $\mathcal B_K$ the basis of
simultaneous Hecke eigenforms normalized by $a_f(1)=1$. Write
$a_f(n)=n^{(K-1)/2}\lambda_f(n)$. For a fundamental discriminant
$D$, including $1$, put $q=|D|$ and let $\chi=\chi_D=(D/\,\cdot\,)$
be the primitive character given by the Kronecker symbol. We use
the classical normalization
\[
 L(f\otimes\chi,s)=\sum_{n\ge1}\chi(n)a_f(n)n^{-s},\qquad
 L_f=L(f\otimes\chi,\ell),
\]
with the series continued from its half-plane of absolute
convergence. Thus $L_f$ is the value at $1/2$ for the coefficients
$\chi(n)\lambda_f(n)$. We call $(K,D)$ \emph{admissible} if
$(-1)^\ell D>0$, equivalently if the root number
$i^K\chi(-1)$ is $+1$. This condition allows negative $D$ when
$\ell$ is odd. It requires $4\mid K$ for $D=1$. Throughout
Parts~I--III we assume admissibility except in
Section~\ref{sec:ranktails}, which treats both signs. We write
\[
 \mathbb E_K A=\sum_{f\in\mathcal B_K}\omega_f A(f),\qquad
 \omega_f=\frac{\Gamma(K-1)}{(4\pi)^{K-1}\langle f,f\rangle}.
\]
The Petersson product uses $y^K\,dx\,dy/y^2$ on a fundamental
domain for the full modular group. By the Petersson formula at
$(1,1)$, $\mathbb E_K 1=1+o(1)$. The quantities $\lambda_f(n)$
are real and satisfy $|\lambda_f(n)|\le\tau(n)$, where $\tau$ is
the divisor function. Indeed Deligne's theorem
\cite[Th\'eor\`eme~8.2]{Deligne} applies to all primes at level one.
The normalized local roots have modulus one and product one, so
the Hecke recurrence gives $|\lambda_f(p^j)|\le j+1$.
See also \cite[(1.1)]{Lau}. In particular $L_f$ is real.

Write $d_K=d$ and $\mathbb P_K$ for either uniform probability or
harmonic probability $\mathbb E_K/\mathbb E_K1$. We use the Hecke
relation $\lambda_f(m)\lambda_f(n)=\sum_{b\mid(m,n)}\lambda_f(mn/b^2)$.
The Kohnen--Zagier formula \cite[Theorem~1]{KZ} gives
$L_f\ge0$ for admissible twists.
Let $h(K)$ be any real function tending to $+\infty$, and write
\[
 B_0=\log\log K,\qquad b_h(K)=(\log K)^{-1/2}e^{-h(K)\sqrt{B_0}}.
\]

\subsection{Two prescribed twists}
Fix distinct fundamental discriminants $D_1,D_2$ of the same sign,
allowing $1$. Write $\chi_i=\chi_{D_i}$, $q_i=|D_i|$ and
$L_i=L_i(f)=L(f\otimes\chi_i,\ell)$. Both root numbers must be positive.
\begin{theorem}\label{thm:pair}
For each such pair of fixed discriminants, in either measure,
\[
 \liminf_{K\to\infty}\mathbb P_K(L_1L_2\ne0)\ \ge\ 10^{-16}.
\]
The same lower bound holds with both $|L_i|$ required to exceed
$(\log K)^{-1/2-\varepsilon_0}$ for any fixed $\varepsilon_0>0$.
\end{theorem}

The constant is absolute. We have made no attempt to optimize
it. The convergence rate can depend on the pair.
There is no averaging over the weights or discriminants.
For instance the result applies to $1,5$ when $4\mid K$
and to $-3,-4$ when $K\equiv2\bmod4$.

\subsection{Sizes and local conditions}
With $B_0$ as above, put
\[
 G_i=\frac{\log |L_i|+B_0/2}{\sqrt{B_0}},
 \qquad G_i=-\infty\ \text{if}\ L_i=0 .
\]
Let $\gamma$ denote standard Gaussian probability, and
$\gamma_2=\gamma\otimes\gamma$. For a finite set of primes $P$
let $\mathbf t_f=(\lambda_f(p))_{p\in P}$. Write $\langle B\rangle_P$
for the integral of $B$ against the product of the laws
$d\mu_{\rm ST}(t)=(2\pi)^{-1}\sqrt{4-t^2}\,dt$ on $[-2,2]$.
Define
\[
 w_p(t)=\frac{1+1/p}{(1+1/p)^2-t^2/p},\qquad
 W_P(\mathbf t)=\prod_{p\in P}w_p(t_p).
\]
Let $\nu_P(B)$ be $\langle B\rangle_P$ in harmonic probability
and $\langle B W_P\rangle_P$ in uniform probability. These are the
local limits for the full family, as proved in Section~\ref{sec:natural}.
For the natural limit see also Serre \cite[Th\'eor\`eme~3]{Serre}.

\begin{theorem}\label{thm:joint}
Let $\mathcal I=I_1\times I_2$ be a fixed open rectangle in
$\mathbb R^2$. For any fixed finite $P_0$ and any nonnegative
continuous $B$ on $[-2,2]^{P_0}$,
\begin{equation}\label{eq:window}
 \liminf_{K\to\infty}
 \mathbb E_{\mathbb P_K}\!\left[
 B(\mathbf t_f)\mathbf1_{\{(G_1,G_2)\in\mathcal I\}}\right]
 \ \ge\ 10^{-16}\,\nu_{P_0}(B)\,\gamma_2(\mathcal I).
\end{equation}
Here intervals with infinite endpoints are subsets of the real
line, so zeros are always excluded.
\end{theorem}

For instance, for fixed $a_1,a_2\in\mathbb R$ a positive
proportion of forms satisfy both inequalities
\[
 |L_i|>(\log K)^{-1/2}\exp(a_i\sqrt{\log\log K}).
\]
Taking $\mathcal I=(-A,A)^2$ and then $A\to\infty$ gives the
lower bound of Theorem~\ref{thm:pair} even at threshold
$(\log K)^{-1/2}\exp(-h(K)\sqrt{\log\log K})$ for any
$h(K)\to\infty$. Theorem~\ref{thm:joint} is a lower bound.
It leaves open both convergence to the Gaussian law and the
amount of mass at zero.

\begin{corollary}\label{cor:plus}
In the cuspidal Kohnen plus space $S^+_{\ell+1/2}(4)$ on
$\Gamma_0(4)$, the lower limit of the fraction of simultaneous
Hecke eigenlines on which both Fourier coefficients at $|D_1|$
and $|D_2|$ are nonzero is at least $10^{-16}$. The same bound
holds in the full holomorphic plus space $M^+_{\ell+1/2}(4)$.
\end{corollary}

\begin{proof}
We take common eigenlines for all the operators $T^+(p^2)$.
Kohnen's Hecke isomorphism, described by Kohnen and Zagier
\cite[pp.~176--177]{KZ}, identifies the cuspidal eigenlines with
$\mathcal B_{2\ell}$. Their Theorem~1, equation~(3), gives
$|c_{g_f}(|D_i|)|^2$ as a positive multiple of $L_i(f)$ for
any nonzero corresponding form $g_f$. Apply
Theorem~\ref{thm:pair} in uniform probability.

For the full plus space apply Su \cite[pp.~2--3 and Corollary~11.3]{Su}
over $\mathbb Q$. Since its class number is one, the cusp space has
codimension one. The constant coefficient identifies the quotient
with $\mathbb C$, since Cohen's series has constant coefficient
$\zeta(1-2\ell)\ne0$ for $\ell\ge2$. By the formula for $T^+(p^2)$
in \cite[p.~3]{Su}, the terms at index zero give
$(1+p^{2\ell-1})c(0)$. Fix an odd prime $p$. This quotient
eigenvalue exceeds $2p^{\ell-1/2}$, the bound for the absolute values
of all cuspidal eigenvalues by the correspondence and Deligne's
theorem. Thus $T^+(p^2)$ has a simple eigenvalue $1+p^{2\ell-1}$
on the full space. Its line is preserved by all the commuting
Hecke operators. Every eigenline outside the cusp space projects
nontrivially to the quotient and must be this line. The change in
the fraction is at most $1/(d_K+1)$, which tends to zero.
\end{proof}

\subsection{One twist of varying conductor}
\begin{theorem}\label{thm:density}
Fix $0\le\delta<1/2$, $C_0'>0$ and $\epsilon_0>0$.
For an admissible pair let
\[
 \mathcal A=\{f\in\mathcal B_K:
         |L_f|\ge(\log K)^{-1/2-\epsilon_0}\}.
\]
As $K\to\infty$ through even weights, uniformly for all admissible
$D$ with $q\le C_0' K^\delta$, we have
\begin{equation}\label{eq:density}
 \min\left\{\frac{\#\mathcal A}{d},\
                \mathbb E_K[\mathbf1_{\mathcal A}]\right\}
 \ \ge\ \frac{1-2\delta}{4+\delta}-o(1).
\end{equation}
For each fixed $D$, taking $\delta=0$ and $C_0'\ge |D|$ gives
a lower limit of at least $1/4$ through the compatible weights.
The same conclusion holds for $q=K^{o(1)}$ by taking the lower
limit at each fixed $\delta>0$ and then letting $\delta\downarrow0$.
\end{theorem}

All uniform limiting assertions are understood along every sequence
of admissible pairs in the indicated range. A weight at which the
range is empty imposes no condition.
\subsection{Local conditions}
With $W_P$ and $\langle\cdot\rangle_P$ as above put
$\rho_\delta=(1-2\delta)/(4+\delta)$.

\begin{corollary}\label{cor:local}
Under the assumptions of Theorem~\ref{thm:density}, for every
fixed $P$ and every fixed nonnegative continuous $G$ on $[-2,2]^P$,
\begin{align*}
 \liminf_{K\to\infty}\mathbb E_K[\mathbf1_{\mathcal A}G(\mathbf t_f)]
 &\ge \rho_\delta\langle G\rangle_P,\\
 \liminf_{K\to\infty}\frac1d\sum_{f\in\mathcal A} G(\mathbf t_f)
 &\ge \rho_\delta\langle G W_P\rangle_P.
\end{align*}
Both bounds also hold for the indicator of a fixed box
$\prod_{p\in P}I_p$ of intervals in $[-2,2]$. If every interval
has nonempty interior, the lower proportion within the box is at
least $\rho_\delta$ in each measure.
\end{corollary}

The empty set of primes recovers Theorem~\ref{thm:density}.
The local measures, and the proof of the corollary, are discussed
in Sections~\ref{sec:mollifier} and~\ref{sec:natural}.

Theorem~\ref{thm:gaussian} gives the same assertions at the
threshold $b_h(K)$ and lower bounds in Gaussian intervals, as
well as a one-sided upper bound.

\subsection{Varying pairs and further applications}
\paragraph{Pairs and lists.}
Theorem~\ref{movingpair} extends Theorems~\ref{thm:pair}
and~\ref{thm:joint} to $q_1,q_2=K^{o(1)}$ when the primitive
character inducing $\chi_1\chi_2$ has conductor at most
$(\log K)^A$ for fixed $A$. In particular the two twists may
share a large ramified part. For $t$ distinct fixed twists of the
same sign, the proportion with at least one central value
reaching the threshold $b_h(K)$ has lower limit at least $t/(t+3)$ by
Theorem~\ref{fixedunion}. Theorem~\ref{thm:Bsimul} bounds
the dimension of the span of the Hecke vectors on a two-twist
intersection. For arbitrary lists of $t=t(K)\to\infty$ distinct
admissible twists with $q_i\ll K^\delta$, $0<\delta<1/2$,
Theorem~\ref{thm:lists} gives at least $s(K)$ successes on a
proportion tending to one for every sequence of positive integers
$s(K)=o(t)$.

\paragraph{Simultaneous large values.}
For distinct admissible twists with $q_1q_2\le K^{1-\eta}$,
$\eta>0$, Theorem~\ref{thm:pairconstant} gives
$\gg_{\eta,\varepsilon} K^{1-\varepsilon}/(q_1q_2)$ forms with both
values at least $L(1,\chi_1\chi_2)/2$. For a fixed pair,
Theorem~\ref{thm:pairlarge} gives $\gg K^{1-\varepsilon}$ forms
with both values at least
$\exp(c\sqrt{\log K/\log\log K})$ for any fixed $0<c<1/\sqrt2$.
The simultaneous event has density zero at every fixed
positive threshold by Theorem~\ref{thm:gaussian}.

\paragraph{Derivatives.}
For negative root number and $q\ll K^\delta$, $0\le\delta<1/2$,
Theorem~\ref{thm:ranktails} gives a lower limit of at least
$1-(3(1+\delta)/(4+\delta))^3$ for a simple central zero.
The same theorem bounds high orders of vanishing for either sign.

\paragraph{Hilbert newforms.}
Theorem~\ref{main} gives at least one quarter in ordinary counting
for any fixed quadratic twist and arbitrary fixed level over a
totally real field, within each compatible family of positive
global sign. The conductors may have common prime factors, the
weights need not be balanced and the threshold is $b_h(K)$ with
$K$ now the product of the weights. Corollary~\ref{hilbertlocal}
allows additional conditions at unramified primes. The simultaneous
assertions concern level one over $\Q$.
\subsection{Comparison with earlier results}
Iwaniec and Sarnak \cite[Theorem~9, (2.34), p.~166]{IS}
consider the same two-twist question at level one. For two
distinct fixed real primitive characters of the same parity,
they announce a positive lower bound for the average over
compatible weights of the proportion of forms on which both
central values are nonzero. A positive average leaves open the
possibility that this proportion tends to zero along a subsequence.
Theorem~\ref{thm:pair} gives a positive lower limit along every
sequence of compatible weights, in both measures, even with the
stated size conditions.

For a single fixed twist, Iwaniec and Sarnak
\cite[Theorem~7, (2.32)]{IS} announce a lower bound of one half
for the average, over compatible weights $k$, of the proportion
with central value at least $(\log k)^{-2}$.
For the untwisted family, Iwaniec, Luo and Sarnak
\cite[Corollary~1.6, (1.51)--(1.52)]{ILS} use the one-level
density of low-lying zeros to bound the proportions of nonvanishing
central values and first derivatives under the generalized
Riemann hypotheses stated there.

For $D=1$, Balkanova and Frolenkov
\cite[Theorems~1.1 and~8.7]{BF} obtain $1/5$ in both measures
at threshold $(\log\ell)^{-2}$. Their mollified second moment
\cite[Lemma~8.5]{BF} allows a length exponent below $1/4$.
Wei, Yang and Zhao \cite[Corollary~B, (1.5)]{WYZ} obtain the same natural
proportion for Hilbert newforms of unit level over a fixed totally real field
as $\prod_v k_v\to\infty$, with each archimedean weight $k_v$ even and at
least four and $\sum_v k_v\equiv0\bmod4$. They also treat prime
level. The improvement at unit level here comes from the sum of
absolute errors over the Hecke index in Theorem~\ref{thm:aggregate}
and Proposition~\ref{prop:quarter}.

For a primitive quadratic character of the compatible sign, Lau
and Tsang \cite[Corollary~3(i)]{LT} obtain
\[
 \#\{f\in\mathcal B_K:L_f\ne0\}
 \gg \frac{q}{\varphi(q)}\,\frac{K}{(\log K)^2}
 \qquad\left(q\le\frac{K^{1/6}}{(\log K)^5}\right).
\]
The scale $q\asymp\sqrt K$ already occurs in the unweighted
mean square estimate of Yang \cite[Corollary~1.2]{Yang}, which
at level one gives
$\sum_{f\in\mathcal B_K}|L_f|^2
 \ll_\varepsilon(Kq)^\varepsilon(K+\sqrt K\,q)$.
For fixed odd $D$, J\"a\"asaari
\cite[Proposition~2.1 and (10.1)]{Jaa} obtains a proportion
$1/4-\varepsilon$ for $\omega_f L_f>\ell^{-1-2\vartheta}$,
with $\vartheta>0$ small and fixed, among forms of weights
$2\ell$ pooled over a dyadic interval of $\ell$,
including both parities.
Theorem~\ref{thm:density} gives a bound in each compatible weight.

For one fixed odd fundamental discriminant, including $1$, Kayath,
Lane, Neifeld, Ni and Xue \cite[Theorem~1.2]{KLNNX} give explicit
spanning sets for the subspaces generated by eigenforms with
nonzero central twist and their half-integral weight counterparts. In
\cite[Theorem~1.1, (2)--(3), and Corollary~1.2]{RTB} the author
proves independence of any fixed number of the first traced
diagonal Rankin--Cohen brackets for all sufficiently large
compatible weights. This gives that many forms for a single twist.
Here the two prescribed values must be nonzero on the same form.
The dimension in Theorem~\ref{thm:Bsimul} refers to vectors of
prime eigenvalues. The density bound alone gives no independence
statement for the brackets.

In the level aspect, Iwaniec and Sarnak
\cite[Theorem~10, (2.35), pp.~166--167]{IS} announce simultaneous
nonvanishing on a positive proportion of newforms of fixed weight
for two distinct fixed real primitive characters $\chi_1,\chi_2$.
Their result concerns sufficiently large squarefree levels $N$
coprime to both conductors, with $\chi_1(-N)=\chi_2(-N)$ and
$\varphi(N)\ge(1-\delta)N$ for a suitable $\delta>0$.
In weight two at growing prime level, the totient condition
holds eventually. Taking one character trivial and the other
equal to $\chi$ leaves the sign condition
$\chi(-N)=1$.
Kowalski, Michel and VanderKam
\cite[discussion following Theorem~1.5]{KMV4} describe the role
of the second moments and of the signs in this argument.
For a fixed primitive character with $\chi^2\ne1$, Kowalski,
Michel and VanderKam use a mollified fourth moment \cite[Theorem~1.5 and \S7]{KMV4}.
Michel and VanderKam \cite[Theorem~1.1]{MVK} treat three distinct
primitive characters of squarefree conductors whose squares remain
primitive of the same conductors. A nontrivial quadratic character
fails this last hypothesis.

For the distribution problem, Hough \cite[Corollary~1.1 and
Theorem~1.5]{Hough} obtains an unconditional upper Gaussian tail
for the untwisted logarithm in this weight family and a full limit
under a hypothesis on low-lying zeros. Radziwi\l\l{} and
Soundararajan obtain a one-sided upper bound
\cite[Theorem~2]{RS1} and a conditional interval lower bound
\cite[Theorem~1]{RS2} for quadratic twists of a fixed elliptic
curve. Lesesvre and Suriajaya \cite[Theorem~2]{LS} give a
conditional interval bound for modular forms averaged over levels.
Bui, Evans, Lester and Pratt \cite[Theorem~1.4 and
Corollary~1.5]{BELP} prove a joint weighted Gaussian law under GRH
for two fixed distinct newforms of the same weight and level
twisted by primitive characters of prime modulus, and deduce
simultaneous size results. Here the same form varies in
both coordinates. The lower bound \eqref{eq:window} is unconditional
and uses neither a central-value weight nor an average over weights.

\subsection{The proof of the intersection bound}
The common input is an estimate for the absolute errors in
the Hecke moments summed over the Hecke index. After two Poisson
summations their oscillation is described by
$F(x,y)=\arctan\sqrt{x/y}$. We difference first along $x+y$
constant and then in $x$. This permits arbitrary coefficients on
each line and extends to ideal lattices in the Hilbert case.
For a mollifier of length $X=K^\theta$, $0<\theta<1/3$, normalized
mollified values $V_i$ will satisfy
\[
 \mathbb E_K V_i=1+o(1),\qquad
 \mathbb E_K V_i^2=1+\theta^{-1}+o(1),\qquad
 \mathbb E_K V_1V_2=1+o(1).
\]
Even these three relations allow the entire mixed moment to come
from a set of vanishing probability. For example, let $p\downarrow0$
and put $b=\theta(1-\sqrt p)^2$. Give $(V_1,V_2)$ the value
$(p^{-1/2},p^{-1/2})$ with probability $p$ and the values
$((1-\sqrt p)/b,0)$ and $(0,(1-\sqrt p)/b)$ each with probability
$b$. Put both coordinates zero otherwise. These laws have exactly
the three displayed moments, but joint nonvanishing has probability
$p$. Our additional input is a real Hecke polynomial $T$ with
bounded third moment such that
\[
 \mathbb E_K[(V_1+V_2-T)^2]=2/\theta-2c+o(1),\qquad c>1.025.
\]
For $\theta$ sufficiently close to $1/3$ this is strictly less
than $4$. On any set carrying essentially the whole mixed moment,
the squared norm of $V_1+V_2$ is at least $4-o(1)$. Hence $T$
has a positive amount of its squared norm there. Its bounded
third moment then forces that set to have positive probability.
The critical inequality is $c>1$ at the limiting length.
The primes contribute only $0.9054\ldots$. Three ranges of products
of two distinct primes give the needed additional contribution.

The support of this projection is disjoint from the short prime
sums used to compare logarithms. We can consequently condition the
argument on a rectangle for these sums. The comparison must work
for the mixed moment, whose coefficients can have either sign.

\subsection{Formal verification}\label{rem:formal-verification}
A relative formalization of Sections~1--30 is publicly available at
\url{https://github.com/rtakloo/formalization}
(revision \href{https://github.com/rtakloo/formalization/tree/d3bd7e927dc0025be0bffc5a51c8403099e44d5d}{\texttt{d3bd7e927d}},
Lean~4.19.0, Mathlib \texttt{c44e0c8}). The classical and Hilbert
modular developments together comprise $318{,}002$ lines of Lean source
in $2{,}233$ files and contain $11{,}308$ indexed theorems. The line
count includes comments and blank lines and excludes dependencies,
verification tools and duplicate distributions.

The formal proofs take specified results from the literature as
hypotheses. Standard mathematical objects, including Hecke eigenbases,
automorphic representations, Haar measures and $L$-functions, are
supplied together with their requisite properties. The identification
of these objects with those occurring in the paper, including the
compatibility of the various normalizations, is documented separately
and remains outside the formal verification.

In the classical development (Sections~1--21), the Hecke basis,
analytic continuations and Legendre family are supplied as data. For
Proposition~\ref{prop:rankmom}, Lean verifies both moment limits for
two independently chosen smooth profiles on $[0,a]$, fixed real
polynomials of the prescribed parity and finite linear combinations
of local Hecke modes. Neither profile need vanish at $a$. The proof
takes the weight limit with the approximation fixed and then lets
the width of the endpoint interval tend to zero.

The Hilbert modular development (Sections~22--30) builds on the
classical one. Its inputs include the cuspidal spectral decomposition,
local newform theory and analytic results on automorphic $L$-functions.
Lean verifies the local test construction and scalar identities
(Lemmas~\ref{localtest} and~\ref{localscalar}), the three trace
estimates (Proposition~\ref{traces}) and the bound for the regular
orbits (Proposition~\ref{prop:quarter}). The Whittaker norm formula
of Michel and Venkatesh~\cite{MV} is an input to the calculation of
the harmonic weights in Lemma~\ref{normlemma}. The verification
includes the uniform comparison in Lemma~\ref{locweight}, where the
$\limsup$ in $K$ precedes the limit in $R$. It gives the lower bound
$1/4$ of Theorem~\ref{main} through the individual weights satisfying
\eqref{sign}, the local refinement in Corollary~\ref{hilbertlocal}
and the two rational specializations in Corollaries~\ref{rational}
and~\ref{allpatterns}. In particular, the lower bound $1/8$ for the
whole newspace in Corollary~\ref{allpatterns} requires $N_0>1$.

The files \path{nonvanishing/docs/Claims.md} and
\path{hilbert/coord/Applications.md} relate the 38 numbered statements
of the paper to the Lean declarations. The audits cover $5{,}480$
indexed theorems in the classical part and $5{,}828$ in the Hilbert
modular part. The proofs use no \texttt{sorry}, \texttt{admit} or
project axiom. The union of their transitive axiom sets is
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\clearpage
{\small\hypersetup{linkcolor=ink}\tableofcontents}
\clearpage
\part{Moments in the classical weight aspect}
\section{The estimates with a Hecke eigenvalue}\label{estimates}
Let $\gamma_{\rm E}$ denote Euler's constant. For positive integers $r$ put
\[
 c_q=\frac{\varphi(q)}q,\qquad
 C_q=\frac{\Gamma'}{\Gamma}(K/2)+\log\frac{q}{2\pi}
       +\gamma_{\rm E}+\sum_{p\mid q}\frac{\log p}{p-1},
\]
\[
 E_q(r)=\mathbb E_K[\lambda_f(r)L_f^2]
       -\frac{4c_q\chi(r)\tau(r)}{\sqrt r}
              \left(C_q-\tfrac12\log r\right).
\]

\begin{theorem}\label{thm:aggregate}
Fix $\eta>0$ and let $(K,D)$ be admissible. For every real
$R\ge1$ with $q^2R\le K^{1-\eta}$ and $q^{4/3}R\le K^{2/3}$,
and every $\varepsilon>0$, one has
\begin{equation}\label{eq:agg}
 \boxed{\displaystyle
 \sum_{r\le R}\frac{|E_q(r)|}{\sqrt r}
 \ll_{\eta,\varepsilon} K^{-1/3+\varepsilon}q^{2/3}\sqrt R .}
\end{equation}
Independently of $R$, for every positive integer $r$ with
$qr\le K^{1-\eta}$ and every $A>0$, one also has
\begin{equation}\label{eq:first}
 \mathbb E_K[\lambda_f(r)L_f]
 =\frac{2\chi(r)}{\sqrt r}+O_{\eta,A}(K^{-A}).
\end{equation}
\end{theorem}

We shall also use the pointwise consequence of the stationary
phase calculation
\begin{equation}\label{eq:second}
 E_q(r)\ll_{\eta,\varepsilon}K^{-1/2+\varepsilon}q\sqrt r
 \qquad(q^2r\le K^{1-\eta}).
\end{equation}
Indeed Lemma~\ref{lem:saddle} bounds the frequency sum absolutely
by $O_\eps(K^{-1/2+\eps}\sqrt{q^2v})$ plus its smaller remainder.
Sum this with weights $O(1/\sqrt u)$ over $uv=r$ in
\eqref{eq:secondstart}, using the divisor bound and
Section~\ref{sec:PoissonB} for the diagonal and zero frequency.
The pointwise bound alone gives a total
$O_{\eta,\varepsilon}(K^{-1/2+\varepsilon}qR)$
in \eqref{eq:agg}. The ratio of the new bound to this one, apart
from constants, is $(K^{1/3}q^{-2/3}/R)^{1/2}$.
Thus one gains a power of $K$ when $R\ge K^{1/3+\alpha}q^{-2/3}$
for a fixed $\alpha>0$.

Inserting the square of a mollifier of length $X$ requires
$R\asymp X^2$, with coefficients bounded by $K^\varepsilon/\sqrt r$.
The pointwise estimate permits $\theta<(1-2\delta)/4$ for
$X=K^\theta$, whereas \eqref{eq:agg} permits
$\theta<(1-2\delta)/3$. For example, at fixed $q$ the choice
$\theta=3/10$ bounds the contribution of the errors $E_q(r)$
by $O_{q,\varepsilon}(K^{-1/30+\varepsilon})$ and gives the
proportion $3/13-o(1)$. More generally the limiting
calculation is
\[
 \frac{\log X}{\log(Kq)+\log X}
 \ge \frac{\theta}{1+\delta+\theta}+o(1),\qquad
 \lim_{\theta\uparrow(1-2\delta)/3}
 \frac{\theta}{1+\delta+\theta}=\frac{1-2\delta}{4+\delta}.
\]
One takes the limit in $K$ first. There is no assertion of a
power saving at the endpoint length.

\subsection{A mixed second moment with a Hecke eigenvalue}\label{sec:Amixed}

Write $L_i=L(f\otimes\chi_i,K/2)$, where $\chi_i=\chi_{D_i}$
is primitive of conductor $q_i=|D_i|$ and both twists have root
number $+1$. Put $q_{\ast}=\operatorname{lcm}(q_1,q_2)$ and
$\psi=\chi_1\chi_2$. The character $\psi$ is nonprincipal by
uniqueness of the primitive character inducing a character on
the units modulo $q_{\ast}$. All conductors in this section are fixed.
For $r=1$ the four main terms of Lau and Tsang
\cite[Theorem~2]{LT} all equal $L(1,\psi)$ since both signs are
positive and the characters are real and distinct. Their conductor
condition $q_1q_2\le K/(16\log K)$ holds eventually. To handle the
longer range of $R$ needed below, we adapt the oscillatory
summation to two characters.
\begin{lemma}\label{lem:mixedA}
For $i,j\in\{1,2\}$ let
\[
 E_{ij}(r)=\mathbb E_K[\lambda_f(r)L_iL_j]-\mathcal D_{ij}(r),
\]
where, with $\gamma_{\rm E}$ denoting Euler's constant, we set
\[
 c_a=\frac{\varphi(a)}a,\qquad
 C_a=\frac{\Gamma'(K/2)}{\Gamma(K/2)}+\log\frac a{2\pi}+\gamma_{\rm E}
 +\sum_{p\mid a}\frac{\log p}{p-1}
\]
and
\[
 \mathcal D_{ij}(r)=
 \begin{cases}
 \displaystyle \frac{4c_{q_i}\chi_i(r)\tau(r)}{\sqrt r}
       \left(C_{q_i}-\tfrac12\log r\right),& i=j,\\[5pt]
 \displaystyle \frac{4L(1,\psi)}{\sqrt r}
       \sum_{uv=r}\chi_i(u)\chi_j(v),& i\ne j .
 \end{cases}
\]
Then for $1\le R\le q_{\ast}^{-4/3}K^{2/3}$,
\begin{equation}\label{eq:mixedA}
 \sum_{r\le R}\frac{|E_{ij}(r)|}{\sqrt r}
 \ll_{D_1,D_2,\varepsilon} K^{-1/3+\varepsilon}\sqrt R .
\end{equation}
In particular this holds for $R\le K^{2/3-\eta}$ for each fixed
$\eta>0$ and all sufficiently large $K$.
\end{lemma}

\section{Two differences on a congruence lattice}\label{sec:lat}
For the continuous convolution problem the differential operator
$\partial_x\partial_y(\partial_x-\partial_y)$ occurs in
Xiao \cite[Theorem~1.3 and \S2]{Xiao} and Gressman--Xiao
\cite[\S1]{GX}. Xiao credits Li \cite[\S5, (5-6)--(5-7)]{Li}
for the continuous strategy.
The argument here uses discrete van der Corput differencing.

For $x,y>0$ put
\[
 F(x,y)=\arcsin\sqrt{\frac{x}{x+y}}=\arctan\sqrt{\frac{x}{y}}.
\]
A shift along $x+y=\mathrm{constant}$ removes one of the
three coefficients below. Its additional advantage is the identity
\[
 (\partial_x-\partial_y)F(x,y)=\frac{1}{2\sqrt{xy}}.
\]
A second shift will leave a phase whose first derivative along
an arithmetic progression is monotone and small enough to avoid
all nonzero multiples of $2\pi$.

\begin{lemma}\label{lem:trilinear}
Let $K\ge2$, let $Q$ be a positive integer, and suppose
$1\le U\le V\le K^{2/3}Q^{1/3}$. Let $A,B,C$ be complex
sequences on the integers of modulus at most one. They may
be extended by zero from any prescribed supports. Put
\[
 \mathcal D=\{(x,y)\in\mathbb Z^2: U\le x<2U,\ V\le y<2V,\
                      Q\mid x+y\},\qquad
 \Phi(x,y)=\pm(K-1)F(x,y).
\]
For either sign,
\begin{align*}
 \left|\sum_{(x,y)\in\mathcal D}
 A(x)B(y)C(x+y)e^{i\Phi(x,y)}\right|
 &\ll K^{1/6}Q^{-2/3}(UV)^{3/4}\log^{1/2}(2U),\\
 \left|\sum_{(x,y)\in\mathcal D}
 \frac{A(x)B(y)C(x+y)}{(xy)^{1/4}}e^{i\Phi(x,y)}\right|
 &\ll K^{1/6}Q^{-2/3}(UV)^{1/2}\log^{1/2}(2U).
\end{align*}
Both estimates have absolute implied constants and include $Q=1$.
The roles of the two variables may be interchanged, since
$F(y,x)=\pi/2-F(x,y)$.
\end{lemma}

\begin{proof}
If $Q\ge4V$ the sum is empty. Otherwise
$\#\mathcal D\ll U(1+V/Q)\ll UV/Q$. Write
\[
 N_0=UV/Q,\qquad D_0=(UV)^{3/2}/(KQ^2).
\]
The first assertion is the bound
$O(N_0D_0^{-1/6}\log^{1/2}(2U))$, so we may assume
$D_0\ge1$. Since $V^{3/2}\le KQ^{1/2}$ we have
$D_0\le(U/Q)^{3/2}$, in particular $Q\le U$. Hence
\[
 H=\lfloor D_0^{1/3}\rfloor,\qquad J=\lfloor D_0^{2/3}\rfloor
 \qquad\text{satisfy}\qquad
 1\le H\le U,\quad 1\le J\le U/Q,\quad D_0/4\le HJ\le D_0 .
\]
Absorb the two interval restrictions into $A,B$, and take all
summands to be zero whenever the corresponding arguments of the
phase fall outside the box. Let $S$ denote the first sum.
Translating by $(l,-l)$ and averaging gives
\[
 S=\frac1H\sum_{Q\mid x+y} C(x+y)
 \sum_{l=1}^H A(x+l)B(y-l)\exp\!\big(i\Phi(x+l,y-l)\big).
\]
The outer support has $O(N_0)$ pairs, since $H\le U$ and the
congruence is unchanged. Here and in the second averaging step
take the full enlarged rectangle intersected with the congruence,
including pairs at which a coefficient vanishes. Apply Cauchy--Schwarz to remove $C$,
expand the square, and translate back by the smaller shift. With
$\Delta_{\mathbf h}G(\mathbf x)=G(\mathbf x+\mathbf h)-G(\mathbf x)$,
this gives
\begin{equation}\label{eq:trilinearfirst}
 \frac{|S|^2}{N_0^2}\ll
 \frac1H+\frac1H\sum_{1\le h<H}\frac{|S_h|}{N_0},
\end{equation}
where
\[
 S_h=\sum_{Q\mid x+y} A_h(x)B_h(y)\exp\!\big(i\Phi_h(x,y)\big),\qquad
 \Phi_h=\Delta_{(h,-h)}\Phi ,
\]
and $A_h(x)=A(x+h)\overline{A(x)}$,
$B_h(y)=B(y-h)\overline{B(y)}$. Indeed the diagonal has at most
$O(HN_0)$ summands, and each positive shift difference $h$ occurs
$H-h$ times, with negative differences giving the conjugates.

For $S_h$ translate by $(Ql,0)$, $1\le l\le J$, and average.
This preserves the congruence and the outer support still has
$O(N_0)$ pairs since $QJ\le U$. Apply Cauchy--Schwarz in the
outer pair $(x,y)$ to remove $B_h(y)$, retaining the interval
$I_h=[V,2V)\cap[V+h,2V+h)$ for $y$. The same expansion, now
taking absolute values after summing over $y$ for each $x$, gives
\begin{equation}\label{eq:trilinearsecond}
 \frac{|S_h|^2}{N_0^2}\ll \frac1J+
 \frac1J\sum_{1\le k<J}\frac1{N_0}
 \sum_{\substack{x\ge U\\x+h+Qk<2U}}
 \left|\sum_{\substack{y\in I_h\cap\mathbb Z\\Q\mid x+y}}
        \exp\!\big(i\Psi_{h,k}(x,y)\big)\right|,
\end{equation}
where $\Psi_{h,k}=\Delta_{(Qk,0)}\Phi_h$.
No coefficient depending on $y$ is left inside this last sum.

Write $y=Qm-x$. The full parallelogram of shifts lies in the
original box for $x,y$ in the indicated intervals. Differentiation
and the identity preceding the lemma give
\[
 \frac{d}{dm}\Psi_{h,k}(x,Qm-x)
 =\frac{\pm Q(K-1)}{8}\int_0^h\!\int_0^{Qk}
       \frac{dt\,ds}{(x+s+t)^{3/2}(Qm-x-s)^{3/2}} .
\]
Thus the two powers of $Q$ in $D_0$ come from the shift and
the progression separately. This derivative is monotone in $m$,
of constant sign, and satisfies
\[
 \frac{hk}{128D_0}\le
 \left|\frac{d}{dm}\Psi_{h,k}(x,Qm-x)\right|
 \le\frac{hk}{8D_0}\le\frac18 .
\]
Hence the sum over $m$ is $O(D_0/(hk))$. To see the first
derivative estimate directly, take conjugates if necessary and
write $g(m)=\Psi_{h,k}(x,Qm-x)$ with $g'$ positive.
The successive increments $d_m=g(m+1)-g(m)$ are monotone and
belong to $[\lambda,1/8]$, with $\lambda=hk/(128D_0)$. Use
\[
 e^{ig(m)}=(e^{ig(m+1)}-e^{ig(m)})/(e^{id_m}-1)
\]
up to the penultimate term. The function $1/(e^{it}-1)$ has
supremum and total variation $O(1/\lambda)$ on $[\lambda,1/8]$,
since its derivative is $O(t^{-2})$. Summation by parts proves
the estimate, including the single remaining endpoint. An empty
or singleton progression satisfies the same estimate directly.

Insert the bound into \eqref{eq:trilinearsecond} and use
Cauchy--Schwarz on the $h$-average in \eqref{eq:trilinearfirst}.
The two harmonic sums give
\[
 \frac{|S|^4}{N_0^4}
 \ll H^{-2}+J^{-1}
       +\frac{QD_0\log(2H)\log(2J)}{VHJ}
 \ll D_0^{-2/3}\log^2(2U),
\]
since $D_0^{2/3}\le U/Q\le V/Q$. This includes $H=1$ or $J=1$,
when the corresponding off-diagonal sum is empty.
Taking fourth roots proves the first assertion.
To obtain the second, apply the first to $A(x)(U/x)^{1/4}$ and
$B(y)(V/y)^{1/4}$ on the two intervals and divide by $(UV)^{1/4}$.
\end{proof}

\section{A direct proof in the untwisted case}\label{sec:qone}

Throughout this section $D=1$, so $4\mid K$. We isolate the
oscillatory part of the convolution formula of Kuznetsov as given
by Balkanova and Frolenkov \cite[Theorem~4.2 and preceding paragraph]{BF}.
In a related fixed-weight formula, Iwaniec and Sarnak
\cite[Theorem~17, (4.1)]{IS} express the off-diagonal terms as
shifted divisor sums with Bessel transforms. Frolenkov
\cite[Conjecture~1.2 and Theorem~1.3]{Fro} studies cancellation
of the predicted main terms of the divisor convolutions. We
estimate the error summed over the Hecke index directly.

\begin{lemma}\label{lem:bkernel}
Let $K=2k$ with $k$ even, and let $\Lambda=K-1$. Put
\[
 C_1=\frac{\Gamma'}{\Gamma}(k)-\log(2\pi)+\gamma_{\rm E},\qquad
 A_K=2\sqrt{\pi}\,(-1)^{k/2}
       \frac{\Gamma(k/2)}{\Gamma((k+1)/2)}.
\]
With $F(x,y)=\arctan\sqrt{x/y}$, uniformly for $1\le r\le K$,
\begin{equation}\label{eq:bkernel}
\begin{aligned}
 \mathbb E_K[\lambda_f(r)L_f^2]
 &=\frac{4\tau(r)}{\sqrt r}
       \left(C_1-\tfrac12\log r\right)\\
 &\quad+\frac{A_K}{\sqrt2}\sum_{\substack{x+y=r\\x,y\ge1}}
       \frac{\tau(x)\tau(y)}{(xy)^{1/4}}
       \cos\!\left(\Lambda\left(F(x,y)-\tfrac\pi4\right)\right)
       +O_\varepsilon(K^{-3/2}r^{1/2+\varepsilon}).
\end{aligned}
\end{equation}
In particular $|A_K|\ll K^{-1/2}$.
\end{lemma}

\begin{proof}
Balkanova and Frolenkov \cite[Lemma~6.1, (6.1)]{BF} give the
first line of \eqref{eq:bkernel} plus the two terms
\[
 \frac1{\sqrt r}\sum_{\substack{x+y=r\\x,y\ge1}}
      \tau(x)\tau(y)\phi_k(x/r)
 +\frac2{\sqrt r}\sum_{m\ge1}\tau(m)\tau(m+r)
      \Phi_k\!\left(\frac r{m+r}\right).
\]
Here the parity factor $1+(-1)^k$ equals two. For another
description of the divisor sums using Legendre functions with
different archimedean weights, see Wei, Yang and Zhao
\cite[Proposition~7.7 and Remark~7.8]{WYZ}.
The infinite sum is $O_A(K^{-A})$ for every $A>0$ by
\cite[Lemma~6.2, (6.2)]{BF}. Indeed the parameter of that bound
is $k/2=K/4$, so its exponential factor is at most
$\exp(-c\sqrt K/4)$ for some $c>0$ since $r\le K$.

It suffices to approximate the finite kernel on the discrete set
$z=x/r$. By \cite[Corollary~5.2, Lemmas~5.4 and~5.8]{BF},
\[
 z(1-z)\phi_k''(z)+(1-2z)\phi_k'(z)+k(k-1)\phi_k(z)=0,
 \qquad \phi_k(1/2)=A_K,\qquad \phi_k'(1/2)=0 .
\]
Stirling's formula gives the stated bound for $A_K$.
Set $z=\sin^2(t/2)$ for $0<t<\pi$, $\kappa=k-\tfrac12$, and
$w(t)=\sqrt{\sin t}\,\phi_k(z)$. The equation becomes
\[
 w''(t)+\left(\kappa^2+\frac{1}{4\sin^2 t}\right)w(t)=0,
 \qquad w(\pi/2)=A_K,\qquad w'(\pi/2)=0.
\]
Variation of constants yields
\[
 w(t)=A_K\cos\!\left(\kappa(t-\pi/2)\right)
       -\frac1{4\kappa}\int_{\pi/2}^t
          \frac{\sin(\kappa(t-s))}{\sin^2s}\,w(s)\,ds .
\]
For $x+y=r$ one has $t=2F(x,y)$ and
$\sin t=2\sqrt{xy}/r\gg r^{-1/2}$. On the entire interval
between $t$ and $\pi/2$, the integral operator has supremum norm
at most $|\cot t|/(4\kappa)\ll\sqrt r/K=o(1)$. Thus $|w|\le
2|A_K|$ there for large $K$. Inserting this bound gives
\[
 \phi_k(x/r)=\frac{A_K}{\sqrt{\sin t}}
         \cos\!\left(\kappa(t-\pi/2)\right)
       +O\!\left(K^{-3/2}(\sin t)^{-3/2}\right).
\]
Since $2\kappa=\Lambda$, this gives the cosine and its coefficient
in \eqref{eq:bkernel}. The total error from the finite sum is
\[
 \ll_\varepsilon K^{-3/2}r^{1+\varepsilon}
          \sum_{\substack{x+y=r\\x,y\ge1}}(xy)^{-3/4}
 \ll_\varepsilon K^{-3/2}r^{1/2+\varepsilon},
\]
by splitting at $x=r/2$. When $r=1$ the finite sum is empty.
\end{proof}

\begin{proof}[Proof of \eqref{eq:agg} for $q=1$]
Choose $|\beta_r|\le1$ so that $\beta_r E_1(r)=|E_1(r)|$.
By Lemma~\ref{lem:bkernel} the remainder contributes
$O_\varepsilon(K^{-3/2}R^{1+\varepsilon})$ after summation.
Open the cosine as two exponentials and decompose
$x,y$ into dyadic intervals with lower endpoints $U,V$, say
$U\le V\le R$. In Lemma~\ref{lem:trilinear} take $Q=1$,
use the two divisor functions as the first two coefficients
after division by $\max_{n\le R}\tau(n)\ll_\varepsilon K^\varepsilon$, and take
\[
 C(r)=\mathbf1_{V\le r\le R}\beta_r\sqrt{V/r}
\]
on the positive integers. This is bounded by one. The box
contributes at most
\[
 \ll_\varepsilon K^{-1/2+\varepsilon}V^{-1/2}
           K^{1/6}\sqrt{UV}
 \le K^{-1/3+\varepsilon}\sqrt R .
\]
Summing the boxes and shrinking the auxiliary exponents proves
\eqref{eq:agg}. There is no regularity assumption on the sequence
of signs and no averaging over $K$.
\end{proof}

\section{The trace formula and double Poisson summation}\label{sec:PoissonB}

Lau \cite[end of \S1 and Lemma~2.1]{Lau} uses the periodicity of
the Kloosterman sums and a saddle-point estimate for a twisted
mean square in a single weight. For the mixed moment, Lau and
Tsang \cite[pp.~235--236]{LT} combine the two characters in a
twisted Estermann series. We keep the two summation variables
separate in order to retain the dependence of the phase on the
Hecke index.

In the first two subsections $q=|D|$ is the individual conductor,
$\chi=\chi_D$ and $L_f=L(f\otimes\chi,\ell)$. For fixed $\eta>0$
we assume $qr\le K^{1-\eta}$ for the first moment and
$q^2r\le K^{1-\eta}$ for the square. The constants $c_q,C_q$
are as in Section~\ref{estimates}. In
Section~\ref{sec:nonzero} we pass to a common period for the two
weights, allowing also the original single-conductor choice.
\subsection{A symmetric approximate functional equation}
Use $\int_{(a)}$ for an upward vertical integral on $\Re s=a$. Set
\[
 \mathcal V_q(x)=V(x)=\frac{1}{2\pi i}\int_{(2)}
 e^{s^2}\frac{\Gamma(K/2+s)}{\Gamma(K/2)}
 \left(\frac{q}{2\pi x}\right)^s\frac{ds}{s}.
\]
By \cite[\S1, (1.2)--(1.3)]{Lau} the entire function
\[
 \Lambda_f(s)=
 \left(\frac{q}{2\pi}\right)^{1/2+s}
 \Gamma(\ell+s)L(f\otimes\chi,\ell+s)
\]
is bounded in fixed vertical strips for each $f,\chi$ and
satisfies $\Lambda_f(s)=\Lambda_f(-s)$. Here the parameter in
\cite{Lau} is $1/2+s$, the character is real, and the root number
is $i^K\chi(-1)=1$. Move the integral of
$e^{s^2}\Lambda_f(s)/s$ from $\Re s=2$ to $\Re s=-2$.
The horizontal integrals tend to zero by Gaussian decay, and
the integral on the new line is the negative of the original one
by reflection. Taking the residue at zero and expanding the
absolutely convergent Dirichlet series on the original line gives
\begin{equation}\label{eq:afe}
 L_f=2\sum_{m\ge1}\frac{\chi(m)\lambda_f(m)}{\sqrt m}V(m).
\end{equation}
On moving the
contour to either side, for any fixed $j\ge0$ and $A>0$ we obtain
\[
 (x\partial_x)^j V(x)\ll_{j,A}(1+x/(Kq))^{-A},
 \qquad
 (x\partial_x)^j(V(x)-1)\ll_{j,A}(x/(Kq))^A .
\]
These bounds hold for sufficiently large $K$. On a fixed line
$\Re s=\sigma$ use $|\Gamma(\ell+s)|\le\Gamma(\ell+\sigma)$
and $\Gamma(\ell+\sigma)/\Gamma(\ell)\ll_\sigma K^\sigma$
by Stirling's formula \cite[\S5.11]{DLMF}. For the first bound
take $\sigma=A$ for $x\ge Kq$ and use the second bound otherwise.
For the second take $\sigma=-A$, crossing only the pole at zero.

Write $\mathrm e(t)=\exp(2\pi i t)$ and $\mathrm e_c(t)=\mathrm e(t/c)$.
The Petersson formula in this normalization is
\begin{align*}
 \Delta_K(h,n)&=\mathbb E_K[\lambda_f(h)\lambda_f(n)]\\
 &=\mathbf 1_{h=n}
 +2\pi i^{-K}\sum_{c\ge1}\frac{S(h,n;c)}c
 J_{K-1}\left(\frac{4\pi\sqrt{hn}}c\right),\\
 S(h,n;c)&=\sum_{a\bmod c}^{*}\mathrm e_c(ah+\bar a n).
\end{align*}
See \cite[(2.1)]{Lau}. For $\nu=K-1$ we use
$|J_\nu(t)|\le1$ and $|J_\nu(t)|\le(t/2)^\nu/\Gamma(\nu+1)$
for $t>0$, from the two integral representations in \cite[\S2, (i)--(ii) after (2.2)]{Lau}.
For later use let $H=\sqrt{hn}/K$. For a sufficiently large
absolute $C_0$, the second bound and Stirling give
\[
 \sum_{c>C_0H}|J_\nu(4\pi\sqrt{hn}/c)|
 \le 2^{-\nu}\sum_{c>C_0H}(C_0H/c)^\nu
 \ll 2^{-\nu}(1+H).
\]
The last sum is bounded by its first term and an integral.
For $c\le C_0H$ use $|J_\nu|\le1$, so the full sum is
$O(1+H)$. These bounds also hold for positive real $h,n$.
Since $|S(h,n;c)|/c\le1$ for integral arguments, all original
multiple sums with the rapidly decaying weights converge absolutely.
Truncate \eqref{eq:afe} at $K^{1+\xi}q$ with $0<\xi<\eta/10$.
In the first moment the tail is bounded for $B>2$ by
\[
 \ll_B\sum_{n>K^{1+\xi}q}
 n^{-1/2}\left(1+\frac{\sqrt{rn}}K\right)
       \left(\frac{Kq}{n}\right)^B
 \ll_B K^{O(1)-\xi B},
\]
where the constant in $O(1)$ is independent of $B$. This is
$O_A(K^{-A})$ on increasing $B$. In the remaining range
$rn\le qrK^{1+\xi}\le K^{2-\eta+\xi}$ and $C_0\sqrt{rn}/K<1$ eventually, so
only the diagonal survives to this accuracy, with
$V(r)=1+O_A(K^{-A})$ since $r/(Kq)\le K^{-\eta}$.
This proves \eqref{eq:first}. We also see directly from the
Bessel bound that $\mathbb E_K\lambda_f(n)=\mathbf1_{n=1}
+O_{A,\eta}(K^{-A})$ whenever $n\le K^{2-\eta}$.

\subsection{The diagonal and the zero frequency}

Apply the Hecke relation
$\lambda_f(r)\lambda_f(m')=\sum_{u\mid(r,m')}\lambda_f(rm'/u^2)$
with $m'=um$, $r=uv$. The second moment becomes
\begin{equation}\label{eq:secondstart}
 4\sum_{uv=r}\frac{\chi(u)}{\sqrt u}
 \sum_{m,n\ge1}\frac{\chi(mn)V(um)V(n)}{\sqrt{mn}}\Delta_K(vm,n).
\end{equation}
The diagonal $n=vm$ gives
\begin{equation}\label{eq:diag}
 \frac{4\chi(r)}{\sqrt r}\sum_{uv=r}
 \sum_{(m,q)=1}\frac{V(um)V(vm)}m.
\end{equation}
For the off-diagonal put
\[
 F_c(x,y)=\frac{V(ux)V(y)}{\sqrt{xy}}
     J_\nu(4\pi\sqrt{vxy}/c),\qquad x,y>0,
\]
extended by zero otherwise. In the cubic moment, Conrey and
Iwaniec \cite[\S8, (8.1)]{CI} and Young \cite[\S8, (8.1)]{Young}
apply Poisson summation in three variables. Here we leave the
Hecke index free and apply Poisson summation modulo $cq$ in
both variables. With
\[
 I_c(a,b)=\iint F_c(x,y)\mathrm e\left(-\frac{ax+by}{cq}\right)dx\,dy
\]
the transformed sum, including $1/c$ but before multiplication by
$2\pi i^{-K}$, is $\sum_{a,b\in\mathbb Z}P_c(a,b)I_c(a,b)$, where
\begin{align}
 P_c(a,b)&=\frac1c\sum_{h\bmod c}^{*}
 G_c(qvh+a)G_c(q\bar h+b), \label{eq:P}\\
 G_c(t)&=\frac{1}{cq}\sum_{x\bmod cq}\chi(x)\mathrm e_{cq}(tx)
 =\mathbf 1_{c\mid t}\frac{\tau(\chi)}q\chi(t/c).
 \nonumber
\end{align}
The last expression is taken to be zero if $c\nmid t$.
Indeed, writing $x=x_0+qj$ first gives the condition $c\mid t$.
The remaining sum is a primitive Gauss sum. Write
$\tau(\chi)=\sum_{x_0\bmod q}\chi(x_0)\mathrm e_q(x_0)$.
A unit frequency gives the stated factor by a change of variable.
At a nonunit frequency $b$ the sum vanishes by multiplication by
a unit congruent to $1\bmod q/(q,b)$ on which $\chi$ is nontrivial.
Such a unit exists by primitivity. Parseval now gives
$|\tau(\chi)|^2=q$, and complex conjugation gives
$\tau(\chi)^2=q\chi(-1)$. At $q=1$ the sum is one.

More precisely, apply Poisson summation to each smooth compact
dyadic piece separately. For each piece subtract the zero frequency
integral from the original sum. The difference is the sum over
$(a,b)\ne(0,0)$ on that piece. Section~\ref{sec:nonzero} bounds
the discarded pieces in the two original expressions separately
and sums the transformed differences only on retained pieces.
Thus the zero frequency may be evaluated on the whole quadrant.

For $a=b=0$ the second Gauss factor forces $c\mid q$ and
$(q/c,q)=1$, hence $c=q$. The first factor then contributes
$\chi(v)$, and $\tau(\chi)^2=q\chi(-1)$ gives
\[
 P_q(0,0)=\frac{\varphi(q)}{q^2}\chi(-1)\chi(v).
\]
For the integral one has the exact identity
\begin{equation}\label{eq:besselcomp}
 \int_0^\infty V(y)J_\nu(4\pi\sqrt{vxy}/q)\frac{dy}{\sqrt y}
 =\frac{q}{2\pi\sqrt{vx}}\big(1-V(vx)\big).
\end{equation}
Indeed insert the Mellin integral and substitute $t=4\pi\sqrt{vxy}/q$.
On $\Re s=2$ and for $K$ large, absolute convergence allows the use of
\[
 \int_0^\infty t^{-2s}J_\nu(t)\,dt
 =2^{-2s}\frac{\Gamma(K/2-s)}{\Gamma(K/2+s)}
\]
from \cite[(10.22.43)]{DLMF}. The exponent $\mu=-2s$ satisfies
$\Re(\mu+\nu)>-1$ and $\Re\mu<1/2$ for $K>4$.
After removing the factor $q/(2\pi\sqrt{vx})$ the resulting integral is
\[
 \frac1{2\pi i}\int_{(2)}
 e^{s^2}\frac{\Gamma(K/2-s)}{\Gamma(K/2)}
 \left(\frac{2\pi vx}{q}\right)^s\frac{ds}{s}.
\]
Reflection gives the negative of the integral defining $V(vx)$ on
$\Re s=-2$. The residue at zero gives \eqref{eq:besselcomp}.

Since $i^{-K}\chi(-1)=1$, the contribution obtained in this way is
\begin{equation}\label{eq:zero}
 \frac{4\chi(r)}{\sqrt r}\sum_{uv=r} c_q
 \int_0^\infty V(ux)(1-V(vx))\frac{dx}{x}.
\end{equation}
Write $G(x)=V(ux)(1-V(vx))/x$. For fixed $j\ge1$ the derivative
bounds give
\[
 |G^{(j)}(x)|\ll_j x^{-1-j}
      \min\{1,(vx/(Kq))^{j+1}\},\qquad
 \|G^{(j)}\|_{L^1(0,\infty)}\ll_j(v/(Kq))^j .
\]
The last estimate follows by splitting at $Kq/v$.
For large $K$ all required boundary derivatives vanish.
Euler--Maclaurin on multiples of each $h\mid q$ and inclusion-exclusion
therefore give, for $j\ge2$,
\[
 \left|\sum_{(m,q)=1}G(m)-c_q\int_0^\infty G(x)\,dx\right|
 \ll_j \sum_{h\mid q}h^{j-1}\big(v/(Kq)\big)^j
 \ll_j \tau(q)(v/K)^j .
\]
This is $O_A(K^{-A})$ with $j$ large enough. Thus adding
\eqref{eq:diag} and \eqref{eq:zero} replaces $V(um)V(vm)$ in
\eqref{eq:diag} by $V(um)$. The resulting inner sum is
\[
 \frac1{2\pi i}\int_{(2)}e^{s^2}\frac{\Gamma(K/2+s)}{\Gamma(K/2)}
 \left(\frac{q}{2\pi u}\right)^s
 \zeta(1+s)\prod_{p\mid q}(1-p^{-1-s})\,\frac{ds}{s}
 =c_q(C_q-\log u)+O_A(K^{-A}).
\]
The derivative at zero of $\prod_{p\mid q}(1-p^{-1-s})$
equals $c_q\sum_{p\mid q}\log p/(p-1)$, which accounts for
the positive sign in $C_q$.
To see uniformity, shift to $\Re s=-B$ for a sufficiently large
fixed $B>1$. The finite product there is at most $\tau(q)q^{B-1}$,
and $u/K\le K^{-\eta}$. The only pole crossed is at zero.
Using $\sum_{uv=r}\log u=\tau(r)\log r/2$ gives the claimed main term.

\subsection{The nonzero frequencies}\label{sec:nonzero}

Fix $uv=r$ and choose either the individual modulus $q_{\ast}=q_i$
for a square ($i=j$) or $q_{\ast}=\operatorname{lcm}(q_1,q_2)$ for
any pair $i,j$. Assume $q_{\ast}^2 r\le K^{1-\eta}$ and put
\[
 Z=q_{\ast}^2v,\qquad
 \mathcal A=\frac{q_{\ast}}{\sqrt{q_iq_j}},\qquad
 g=(c,q_{\ast}).
\]
Use period $cq_{\ast}$ in each variable and write $P_c(a,b)$
for the coefficient of Section~\ref{sec:commonperiod}, with the chosen
period. The individual choice reduces to \eqref{eq:P}. The
corresponding Fourier integral is
\[
 I_c(a,b)=\int_0^\infty\!\!\int_0^\infty
 \frac{\mathcal V_{q_i}(ux)\mathcal V_{q_j}(y)}{\sqrt{xy}}\,
 J_\nu(4\pi\sqrt{vxy}/c)\,
 \mathrm e\left(-\frac{ax+by}{cq_{\ast}}\right)dx\,dy .
\]
The complete sums satisfy
\begin{equation}\label{eq:congr}
 P_c(a,b)\ne0\quad\Longrightarrow\quad
 c\mid Z-ab,\quad g\mid a,b,\quad
 |cq_{\ast} P_c(a,b)|\le\mathcal A g .
\end{equation}
Indeed $a\equiv-q_{\ast} vh$ and
$b\equiv-q_{\ast}\bar h\bmod c$. The second congruence allows
at most $g$ unit classes, and the absolute values of the two Gauss
factors are at most $q_i^{-1/2}$ and $q_j^{-1/2}$. In particular
$|P_c(a,b)|\le1$ since $g\le c$. With the individual choice
$\mathcal A=1$.

Take $\xi>0$ arbitrarily small in terms of $\eta$ and $\varepsilon$.
Use smooth dyadic partitions in $x,y$, with a typical piece supported
on $x\asymp M$, $y\asymp N$ and bounded logarithmic derivatives of
all fixed orders for the cutoffs. We can restrict to
\begin{equation}\label{eq:ranges}
 M,N\le K^{1+\xi}q_{\ast},\qquad
 C=\frac{4\pi\sqrt{vMN}}{c}\gg K.
\end{equation}
Here the lower cutoff for $C$ is a sufficiently small absolute
multiple of $K$. To prove the truncation, put $T=Kq_{\ast}$ and
$H_{M,N}=\sqrt{vMN}/K$. Before Poisson summation each dyadic
piece, summed absolutely over all moduli, costs at most
\[
 \ll_B \sqrt{MN}(1+H_{M,N})
      (1+M/T)^{-B}(1+N/T)^{-B}.
\]
Indeed the lattice sums of $x^{-1/2},y^{-1/2}$ are
$O(\sqrt M),O(\sqrt N)$, including intervals containing no integer.
The Bessel sum has the bound just proved. The two weights have
scales $Kq_i$ and $Kq_j$, both at most $T$, and $u\ge1$.
Thus the same majorant covers either choice of period.
The same estimate holds for the zero integrals, since
$|P_c(0,0)|\le1$ and the identical bounds hold for the integrals
of $x^{-1/2},y^{-1/2}$. For $j=1/2,1$ one has
$\sum_M M^j(1+M/T)^{-B}\ll_B T^j$ if $B>1$, by geometric
summation over positive dyadic scales. If either scale exceeds
$K^\xi T$, extracting $K^{-\xi B/2}$ and summing with exponent
$B/2$ gives $O_A(K^{-A})$ for $B$ sufficiently large, since
$T,v$ are polynomially bounded. On the other boxes, removing
the moduli with $C$ below the cutoff contributes an extra
$2^{-\nu}$ in the same bound. Indeed all those moduli exceed
$C_0\sqrt{vxy}/K$ throughout the box on taking the cutoff small
enough. Summing again gives $O_A(K^{-A})$.
On retained pieces $MN\gg K^2c^2/v$, so each
of $M,N$ is at least a fixed positive power of $K$. There are
$O(\log^2 K)$ pairs of scales, and $c\ll K^\xi\sqrt Z$.

For a retained dyadic piece of $I_c(a,b)$ apply the angular formula
for $J_\nu$ and set $x=M w\exp z$, $y=N w\exp(-z)$. Up to an absolute
constant this gives
\begin{equation}\label{eq:phase}
 \sqrt{MN}\int_{-\pi}^{\pi}\iint W(w,z)
 \exp\!\left(i\{w(C\sin t-A\exp z-B\exp(-z))-\nu t\}\right)
 \,dw\,dz\,dt ,
\end{equation}
where $A=2\pi aM/(cq_{\ast})$, $B=2\pi bN/(cq_{\ast})$, $w\asymp1$, $|z|\ll1$.
The amplitude is smooth, compactly supported in these last two
variables, with all fixed derivatives bounded uniformly. The Jacobian
divided by $\sqrt{xy}$ is $2\sqrt{MN}$. The key scale inequalities are
\begin{equation}\label{eq:freqsize}
 C\ll K^{1+\xi}\sqrt Z\ll K^{3/2},\qquad
 \min\left(\frac{M}{cq_{\ast}},\frac{N}{cq_{\ast}}\right)
 \gg \frac{K^{1-\xi}c}{Z}\ge K^{\eta-\xi}.
\end{equation}
When $\max(|A|,|B|)$ exceeds a sufficiently large constant times $C$,
integrate in $\log x$ or $\log y$ in the original angular expression,
choosing the larger frequency. The first phase derivative is bounded
below in modulus by a constant times that frequency, and all its
higher derivatives are bounded by constant multiples of it.
In a dyadic shell $\max(|A|,|B|)\asymp R$ above this cutoff,
$J$ integrations by parts give $O_J(\sqrt{MN}R^{-J})$ per pair.
By \eqref{eq:freqsize} the two frequency spacings exceed one for
large $K$, so at most $O((1+R)^2)$ pairs occur. Since $R\gg K$
and $\sqrt{MN}$ and the number of retained moduli and boxes are
polynomially bounded in $K$, summing first over the shells and
then over the boxes and moduli gives arbitrary power saving by
taking $J$ sufficiently large. This leaves only polynomially many
pairs. All subsequent integrations by parts are made to sufficiently
high fixed order before summing over them.

Assume $(a,b)\ne(0,0)$. If $A,B$ have opposite signs, one is zero,
or their absolute values are outside a sufficiently wide fixed
ratio interval, the $z$ derivative has size $\gg\max(|A|,|B|)$.
The lower bound in \eqref{eq:freqsize} gives arbitrary power saving
by repeated integrations by parts.

\section{The oscillatory main term after two Poisson summations}
\label{sec:saddle}

An absolute estimate near the stationary point loses cancellation
between different Hecke indices. We retain the phase there. The key step is a
Fourier inversion in the radial variable, which remains uniform even
when the stationary angle approaches $\pm\pi/2$.

\begin{lemma}\label{lem:saddle}
Fix $\eta>0$. With either choice of $q_{\ast}$ and the
weights, coefficient, integral and $\mathcal A$ of
Section~\ref{sec:nonzero}, let $uv=r$,
$q_{\ast}^2r\le K^{1-\eta}$, $Z=q_{\ast}^2v$ and $\nu=K-1$.
For $a,b\in\mathbb Z$ with $0<ab<Z$ and $c\mid Z-ab$, $c>0$, put
\[
 x=ab,\qquad y=Z-ab=cd,\qquad
 F(x,y)=\arctan\sqrt{x/y},\qquad \sigma=\operatorname{sgn}(a),
\]
\[
 M_*=\frac{\nu cq_{\ast}}{4\pi\sqrt y}\sqrt{\frac ba},
 \qquad N_*=\frac{\nu cq_{\ast}}{4\pi\sqrt y}\sqrt{\frac ab}.
\]
With the dyadic interpretation of Section~\ref{sec:nonzero}, one has
\begin{align*}
 &\sum_{c\ge1}\sum_{(a,b)\ne(0,0)}P_c(a,b)I_c(a,b)\\
 &\quad=\frac1{\sqrt{2\pi\nu}}
 \sum_{\substack{a,b\in\mathbb Z\\0<ab<Z}}
 \sum_{c\mid Z-ab}
 \frac{cq_{\ast} P_c(a,b)}{(xy)^{1/4}}\,
 e^{-i\sigma(\nu F(x,y)+\pi/4)}
 \mathcal V_{q_i}(uM_*)\mathcal V_{q_j}(N_*)\\
 &\qquad{}+O_{\eta,\varepsilon}
 \left(\mathcal A K^{-3/2+\varepsilon} Z\right).
\end{align*}
In particular the error for a square with its own period is
$O_{\eta,\varepsilon}(K^{-3/2+\varepsilon} Z)$. The identity
excludes all exterior factors, including $2\pi i^{-K}$.
\end{lemma}

\begin{proof}
Take $0<\xi<\min(\eta/10,1/20)$ in Section~\ref{sec:nonzero}.
By \eqref{eq:ranges}--\eqref{eq:freqsize} we may restrict to
$C\gg K$, $C\ll K^{3/2-\eta/2+\xi}$, $AB>0$ and
$|A|\asymp|B|\ll C$, up to negligible errors.
Only polynomially many tuples remain. Write $U=\sqrt{AB}$,
$z_0=\tfrac12\log(B/A)$, and change the two positive integration
variables to $Mw e^z,Nw e^{-z}$. The angular representation
$J_\nu(\lambda)=(2\pi)^{-1}\int_{-\pi}^{\pi}
e^{i(\lambda\sin t-\nu t)}\,dt$ gives the box integral exactly as
\[
 \frac{\sqrt{MN}}{\pi}
 \int_{-\pi}^{\pi}\iint W(w,z)
 e^{i\{w(C\sin t-2\sigma U\cosh(z-z_0))-\nu t\}}
 \,dw\,dz\,dt .
\]
Here $W$ is $\mathcal V_{q_i}(uMw e^z)\mathcal V_{q_j}(Nw e^{-z})$ times the two dyadic
cutoffs. Its support has $w$ in a fixed compact subinterval of
$(0,\infty)$ and $|z|\ll1$, and its derivatives of each fixed
order are bounded uniformly. The prefactor uses the Jacobian
divided by the square root of the product of the two variables,
which is $2\sqrt{MN}$.

To integrate in $z$ set $h=2\sinh((z-z_0)/2)$ and absorb $dz/dh$
into an amplitude $H(w,h)$. After extracting $e^{-2i\sigma wU}$
the remaining integral is
\[
 W_1(w)=\int_{\mathbb R}H(w,h)e^{-i\sigma Uw h^2}\,dh
 =e^{-i\sigma\pi/4}\sqrt{\frac{\pi}{Uw}}\,W(w,z_0)
      +O_{C^j}(U^{-3/2})
\]
for each fixed $j$, where the error includes its first $j$
derivatives in $w$. Indeed if
$H(w,h)=\int\widehat H(w,s)e^{ish}\,ds$, Fourier inversion of
the Gaussian gives, after removing the displayed constant and
square root, $\int\widehat H(w,s)e^{i\sigma s^2/(4Uw)}\,ds$.
This identity follows first with positive Gaussian damping and
then by dominated convergence. Replacing the last exponential
by one costs $O_j(U^{-1})$ in $C^j$ by rapid decay of
$\widehat H$ and its $w$ derivatives. Also $H(w,0)=W(w,z_0)$.
Here $U\gg K^{\eta-\xi}$, so the stated estimates apply.

Insert a smooth cutoff
$\kappa(C\cos t/\nu)$ supported in a compact subinterval of
$(0,\infty)$. Choose it to be one on an interval containing
the reciprocals of the $w$-support in its interior, with a fixed
margin. Thus on the support of $1-\kappa(C\cos t/\nu)$ the
angular phase $\phi(t)=Cw\sin t-\nu t$ satisfies
$|\phi'(t)|\gg K$. Put $B_*=1+C/K$. For each fixed $j\ge0$,
\[
 \partial_t^j(1-\kappa(C\cos t/\nu))\ll_j B_*^j,\qquad
 \partial_t^j(1/\phi'(t))\ll_j K^{-1}B_*^j
\]
on this support. The second estimate follows by differentiating
the reciprocal, since all positive derivatives of $\phi'$ are
$O(C)$. Each integration by parts replaces the amplitude $a$ by
$-\partial_t(a/(i\phi'))$, with the quotient extended by zero
near the zeros of $\phi'$. After $j$ steps the product rule
gives $O_j((B_*/K)^j)$ for the angular amplitude.
The boundary terms cancel by periodicity, since $\nu$ is integral.
As $B_*/K\ll K^{-1/2}$, the complementary integral is negligible
even after summing over the retained tuples.

Write
\[
 s=C\sin t-2\sigma U,\qquad
 \mathcal W(s)=\int W_1(w)e^{iws}\,dw
 \ll_j U^{-1/2}(1+|s|)^{-j}.
\]
Thus $|s|\le K^\xi$ suffices with arbitrary power accuracy.
If this region meets the cutoff then
\[
 \Delta^2:=C^2-4U^2=(C\cos t)^2+O(C K^\xi+K^{2\xi})
       \asymp K^2,\qquad
 \Delta^2=\frac{16\pi^2 MN}{c^2q_{\ast}^2}(Z-ab).
\]
Indeed $CK^\xi\ll K^{3/2-\eta/2+2\xi}=o(K^2)$.
Take $\Delta>0$. In particular $x,y>0$, and $P_c(a,b)\ne0$ requires
$c\mid y$. Throughout $|s|\le K^\xi$ we now have
\[
 C^2-(s+2\sigma U)^2
   =\Delta^2+O(CK^\xi+K^{2\xi})\asymp K^2.
\]
Consequently the entire short interval lies in the domain of the
positive-cosine inverse $t(s)=\arcsin((s+2\sigma U)/C)$.
There $C\cos t(s)\asymp K$ and
$t''(s)=(s+2\sigma U)/(C^2-(s+2\sigma U)^2)^{3/2}\ll C/K^3$.
Since $t(0)=\sigma F(x,y)$, Taylor's formula gives
\[
 t(s)=\sigma F(x,y)+s/\Delta+O(Cs^2/K^3),\qquad
 t'(s)=1/\Delta+O(C|s|/K^3).
\]
Likewise the cutoff differs from $\kappa(\Delta/\nu)$ by
$O(C|s|/K^2)$. After this substitution the angular integral,
including the integrations in $w,z$ but omitting $\sqrt{MN}/\pi$,
therefore equals
\[
 \frac{2\pi}{\Delta}\,e^{-i\sigma\nu F(x,y)}W_1(\nu/\Delta)
 +O\left(\frac{U^{-1/2}}K\frac C{K^2}\right)
 +O_L(K^{-L})
\]
for any fixed $L>0$. In fact the integrated error is bounded
using $\int (|s|+s^2)|\mathcal W(s)|\,ds\ll U^{-1/2}$.
The main integral extends to the real line by rapid decay,
giving $2\pi W_1(\nu/\Delta)$ by Fourier inversion. Its cutoff
$\kappa(\Delta/\nu)$ can be dropped because it is one on the support
of $W_1(\nu/\Delta)$.

We have the identities
\[
 \frac{\sqrt{MN}}{\Delta}=\frac{cq_{\ast}}{4\pi\sqrt y},\qquad
 \frac{U}{\Delta}=\frac12\sqrt{x/y},\qquad
 M(\nu/\Delta)e^{z_0}=M_*,\qquad N(\nu/\Delta)e^{-z_0}=N_* .
\]
Substitution gives the stated main integrand with $W(\nu/\Delta,z_0)$
in place of $\mathcal V_{q_i}(uM_*)\mathcal V_{q_j}(N_*)$, since
\[
 \frac{\sqrt{MN}}{\pi}\frac{2\pi}{\Delta}
 \sqrt{\frac{\pi \Delta}{U\nu}}
 =\frac{cq_{\ast}}{\sqrt{2\pi\nu}(xy)^{1/4}} .
\]
Before multiplication by $P_c(a,b)$,
the error on this box, apart from negligible terms, is
\[
 \ll\frac{cq_{\ast}}{\sqrt K(xy)^{1/4}}
          \left(\frac1U+\frac C{K^2}\right)
 \ll\frac{cq_{\ast}}{\sqrt K(xy)^{1/4}}\frac{\sqrt Z}{K}.
\]
For the last inequality use $x,y\ge1$ and
$C=\Delta\sqrt{Z/y}$. Conversely if $(M_*,N_*)$ is in a dyadic box,
the stationary point $w=\nu/\Delta$, $z=z_0$, $t=\sigma F(x,y)$
lies in the corresponding ranges. In particular $C\gg K$,
$|A|\asymp|B|\ll C$ and the cosine cutoff is one there.
The initial thresholds can be chosen with a fixed margin for
all these implications. Thus summation of the dyadic cutoffs
recovers $\mathcal V_{q_i}(uM_*)\mathcal V_{q_j}(N_*)$ on every
candidate tuple. If a scale exceeds $K^{1+\xi}q_{\ast}$,
the corresponding argument of the weight is at least a fixed
multiple of $K^\xi$ times its own scale $Kq_i$ or $Kq_j$.
Its rapid decay then gives arbitrary power saving. The candidate
tuples are polynomially many since $0<ab<Z$ and $c\mid Z-ab$.

Finally for $g=(c,q_{\ast})$ the necessary divisibilities $g\mid a,b$
and the bound $|cq_{\ast} P_c(a,b)|\le\mathcal A g$ give
\[
 \sum_{\substack{0<ab<Z\\ c\mid Z-ab}}
   \frac{|cq_{\ast}P_c(a,b)|}{(ab(Z-ab))^{1/4}}
 \ll_\varepsilon \mathcal A K^\varepsilon\sqrt Z.
\]
Indeed, for each $g\mid q_{\ast}$ put $n=ab/g^2$, $T=Z/g^2$. The
summand is at most $\mathcal A(n(T-n))^{-1/4}$ and each $n$ occurs at most
$2\tau(n)\tau(Z-g^2n)$ times. Sum using
$\sum_{1\le n<T}(n(T-n))^{-1/4}\ll\sqrt T$.
This proves the total error claimed, absorbing the dyadic
logarithms by decreasing the auxiliary exponent.
\end{proof}

The two remaining weights are separable by their defining Mellin
integrals. Indeed with $a_0=|a|$, $b_0=|b|$ one has
\[
 M_*=\frac{\nu q_{\ast}}{4\pi}\sqrt{\frac{b_0 c}{a_0 d}},\qquad
 N_*=\frac{\nu q_{\ast}}{4\pi}\sqrt{\frac{a_0 c}{b_0 d}}.
\]
For Mellin variables $s,t$ in that order, substitution in
$\mathcal V_{q_i}(uM_*)\mathcal V_{q_j}(N_*)$ gives the factors
\[
 \left(\frac{2q_i}{\nu q_{\ast}}\right)^s
 \left(\frac{2q_j}{\nu q_{\ast}}\right)^t
 u^{-s}(a_0/b_0)^{(s-t)/2}(d/c)^{(s+t)/2}.
\]
The first two powers are independent of the factorizations. With
$q_{\ast}=q_i=q_j$ their product is $(2/\nu)^{s+t}$.
Take both lines at $1/\log K$. The remaining powers of
$a_0,b_0,c,d,u$ are bounded in modulus since all sizes are
polynomial in $K$. The first two powers together with their gamma
ratios are bounded by the positive-line gamma integral estimate
and $q_i,q_j\le q_{\ast}$. Integrating the Gaussian with
$1/|st|$ on these lines costs $O((1+\log\log K)^2)$.

\section{Separating the arithmetic coefficients}\label{sec:localB}

The factors at primes dividing $q$ must be separated before the
oscillatory estimate is applied. The cost of this separation is
important when the conductor grows. We keep the restriction
$Q\mid x+y$ from Lemma~\ref{lem:trilinear} throughout the argument.

\begin{lemma}\label{lem:separation}
Consider a square with its own period $cq$ in
Lemma~\ref{lem:saddle}, so $q_i=q_j=q_\ast=q$ and $P_c$ is
given by \eqref{eq:P}. For a nonzero term let
\[
 g=(c,q),\qquad q_0=q/g,\qquad c=gC,\quad a=gA,\quad b=gB.
\]
Then $d=gD'$ for an integer $D'>0$, and
\begin{equation}\label{eq:scaled}
 AB+CD'=q_0^2v,\qquad (C,q_0)=1,\qquad (B,C)=1 .
\end{equation}
With $q,g$ fixed, on the domain \eqref{eq:scaled} we can write
\begin{equation}\label{eq:separate}
 cqP_c(a,b)=\sum_j \rho_j\,U_j(A,B)\,V_j(C,D')\,W_j(v),
 \qquad \sum_j|\rho_j|\ll_\varepsilon g q^\varepsilon,
\end{equation}
where each of the three functions in a term has modulus at most one.
The formula also holds when the left side vanishes on this domain.
\end{lemma}

\begin{proof}
By \eqref{eq:congr} the variables $A,B$ are integers. Formula
\eqref{eq:P} gives
\begin{equation}\label{eq:localh}
 \frac{cqP_c(a,b)}{\chi(-1)}
 =\sum_{\substack{h\bmod gC\\(h,gC)=1\\
             C\mid q_0vh+A,\ C\mid q_0\overline h+B}}
 \chi\left(\frac{q_0vh+A}{C}\right)
 \chi\left(\frac{q_0\overline h+B}{C}\right).
\end{equation}
Here $\overline h$ is inverse to $h$ modulo $gC$.
Since $(q_0,C)=1$, the second congruence requires $(B,C)=1$
and fixes a unit class modulo $C$. Multiplying the two congruences
gives $C\mid q_0^2v-AB$. Thus $d=(q^2v-ab)/c=gD'$
as asserted. Conversely the first congruence follows from the
second on \eqref{eq:scaled}.

Write $\chi=\prod_{p\mid q}\chi_p$ for the primitive local quadratic
characters, extended by zero on nonunits. The lifts of the fixed
class modulo $C$ to units modulo $gC$ are independent at the primes
dividing $g$. Indeed if $p^\alpha\Vert q$, $p^j\Vert g$ and
$p^m\Vert C$, the quotients in \eqref{eq:localh} modulo $p^\alpha$
are determined by $h,\overline h$ modulo $p^{m+j}$ since
$p^{\alpha-j}\mid q_0$. At a prime with $m=0$ this means an
unrestricted unit modulo $p^j$, with a single choice if $j=0$.
The Chinese remainder theorem now expresses \eqref{eq:localh} as
a product of local sums. We exhibit a separated expansion for each.

When $p\mid C$ and $p\mid q$, necessarily $j=\alpha$ and
$p\nmid q_0B$. Put
$s=(q_0vh+A)/C$ and $t=(q_0\overline h+B)/C$.
Locally, inversion takes the allowed lifts of $h$ bijectively
onto the lifts of its inverse class. Writing such an inverse as
$\overline h_0+p^m z$ with $z\bmod p^\alpha$ makes $t$ an
affine function of $z$ of unit slope $q_0/(C/p^m)$ modulo
$p^\alpha$. In particular $t$ runs once over all residues.
Also
\[
 (Cs-A)(Ct-B)=q_0^2v h\overline h\equiv q_0^2 v\pmod{gC}.
\]
Subtract $AB$, divide by $C$ and use \eqref{eq:scaled} to obtain
\begin{equation}\label{eq:lift}
 s(Ct-B)\equiv D'+At\pmod g.
\end{equation}

We first consider odd $p\mid q$, for which $\alpha=1$.

\smallskip\noindent\emph{Primes $p\nmid g$.}
Here $p\mid q_0$, $p\nmid C$. The local factor is simply
$\chi_p(AB)$ because the denominator contributes a square.

\smallskip\noindent\emph{Primes $p\mid g$ with $p\nmid C$.}
Writing $\xi=\chi_p$ temporarily, the local sum is
\[
 \sum_{h\in\mathbb F_p^\times}
    \xi\big((q_0 v h+A)(q_0 h^{-1}+B)\big).
\]
When $p\mid v$ it equals $-\xi(AB)$, by summing over $h^{-1}$.
For $p\nmid v$, if both $A,B$ vanish modulo $p$ it equals
$(p-1)\xi(v)$, and if exactly one vanishes it equals $-\xi(v)$.
These are separated expressions with the corresponding indicator
functions. For $p\nmid ABv$, substitute $z=Bh/q_0$ to obtain
\[
 \xi(v)\,T\left(\frac{AB}{q_0^2v}\right),\qquad
 T(t)=\sum_{z\in\mathbb F_p^\times}\xi(1+z)\xi(1+t/z).
\]
For multiplicative characters $\lambda$ of $\mathbb F_p^\times$,
orthogonality gives
\[
 T(t)=\sum_\lambda b_\lambda\lambda(t),\quad
 b_\lambda=\frac{1}{p-1}
 \left(\sum_{z\ne0}\xi(1+z)\overline{\lambda(z)}\right)^2,\quad
 \sum_\lambda|b_\lambda|=p-2 .
\]
The last equality is Parseval's identity. This costs $O(p)$ in
the sum of absolute coefficients even after including all the
exceptional residue classes.

\smallskip\noindent\emph{Primes $p\mid g$ with $p\mid C$.}
By \eqref{eq:lift}, $s\equiv-(D'+At)B^{-1}\pmod p$.
Since $t$ runs over all residues, the local factor is
\[
 \chi_p(-B)\sum_{t\bmod p}\chi_p(t(D'+At))
 =\chi_p(-AB)\big(p\mathbf1_{p\mid D'}-1\big).
\]
To see this, discard $t=0$ and sum $\chi_p(A+D'/t)$.
This also proves the formula for $p\mid A$.

\smallskip\noindent\emph{The prime $2$.}
Here $2^\alpha\Vert q$ with $\alpha=2$ or $3$. For $C$ odd,
the quotients depend only on $A,B,C,v\bmod 2^\alpha$ and the
unit lift modulo $2^j$ as above. For $C$ even we have $j=\alpha$,
$q_0,B$ odd, and $t$ runs modulo $2^\alpha$ once by the lift
calculation above. By \eqref{eq:lift} the factor is
\[
 \sum_{t\bmod 2^\alpha}
  \chi_2\big(t(D'+At)(Ct-B)\big).
\]
Indeed $Ct-B$ is odd and the quadratic character takes the
same value on a unit and its inverse. In either case
decomposition by residue classes modulo $8$ has bounded absolute
cost, since there are at most eight local lifts.

For each prime the cases involving $C$ are selected by indicators
on $(C,D')$. Multiplying the expansions costs at most
$C_*^{\omega(q)}g$ for an absolute $C_*$, where $\omega(q)$
counts distinct prime factors. This is $\ll_\varepsilon gq^\varepsilon$,
since $C_*\le p^\varepsilon$ outside a fixed finite set of primes.
The empty product covers $q=1$.
\end{proof}

\section{The sum over the Hecke index}\label{sec:sumB}

\begin{proof}[Proof of Theorem~\ref{thm:aggregate} for general $q$]
The first moment has been evaluated in Section~\ref{sec:PoissonB}.
For the second it suffices by duality to bound
$\sum_{r\le R}\beta_r E_q(r)/\sqrt r$ for arbitrary $|\beta_r|\le1$.
By \eqref{eq:secondstart} and the evaluation of the diagonal and
zero frequency, we have to sum the expression of
Lemma~\ref{lem:saddle} with weights
\[
 8\pi i^{-K}\frac{\chi(u)}u\,\frac{\beta_{uv}}{\sqrt v},
 \qquad uv\le R .
\]
All errors from the saddle evaluation together contribute
\[
 \ll_{\eta,\varepsilon}K^{-3/2+\varepsilon}q^2
       \sum_{u\le R}\frac1u\sum_{v\le R/u}\sqrt v
 \ll K^{-3/2+\varepsilon}q^2 R^{3/2}.
\]
After division by the bound in \eqref{eq:agg}, the ratio of
the two scales is $K^{-7/6}q^{4/3}R\le K^{-1/2}$.

In the main term fix $u$, $g\mid q$ and the common sign of $a,b$.
Use the Mellin integrals following Lemma~\ref{lem:saddle} and
\eqref{eq:separate}. The condition $(C,q_0)=1$ goes into $V_j$.
Enforce $(B,C)=1$ by $\sum_{e\mid(B,C)}\mu(e)$. In doing this
we use the separated expression as an extension off the coprime
domain, where the M\"obius sum is zero. Since $(e,q_0)=1$,
\eqref{eq:scaled} implies $e\mid v$. Put
\[
 B=eB',\quad C=eC',\quad v=ew,\quad Q=q_0^2,\quad
 x'=AB',\qquad y'=C'D' .
\]
Then $x',y'>0$, and
\begin{equation}\label{eq:newxy}
 x'+y'=Qw,\quad w\le R/(ue),\quad
 F(x,y)=F(x',y'),\qquad
 \frac1{\sqrt v(xy)^{1/4}}
   =\frac1{ge}\frac1{\sqrt w(x'y')^{1/4}} .
\end{equation}
In particular $g^{-1}$ cancels the factor $g$ in
\eqref{eq:separate}. With all of $u,g,e$, the sign, the Mellin
variables and the summand of \eqref{eq:separate} fixed, group
the factorizations of $x'$ and $y'$ separately. The coefficients
of $x'$ and $y'$ are $O_\varepsilon(K^\varepsilon)$ by the divisor
bound. The remaining coefficient $\beta_{uew} W_j(ew)$, together
with the cutoff on $w$, depends only on $x'+y'$ on this lattice.

On a dyadic box $x'\asymp U$, $y'\asymp V$, interchange the
variables if necessary so that $U\le V$. We may take
\[
 V\le QR/(ue)\le K^{2/3}Q^{1/3}
\]
because $Q^{2/3}\le q^{4/3}$. The coefficient $w^{-1/2}$
costs at most $(Q/V)^{1/2}$. Lemma~\ref{lem:trilinear} therefore
bounds the sum on the box, with $1/(ge)$ in \eqref{eq:newxy}
still outside, by
\[
 \ll_\varepsilon K^{1/6+\varepsilon}(Q/V)^{1/2}
                Q^{-2/3}\sqrt{UV}
 =K^{1/6+\varepsilon}Q^{-1/6}\sqrt U
 \le K^{1/6+\varepsilon}Q^{1/3}\sqrt{\frac{R}{ue}} .
\]
Summing the dyadic estimates, integrating the Mellin weights, and
restoring all prefactors gives
\[
 \ll_{\eta,\varepsilon}
 K^{-1/3+\varepsilon}\sqrt R
 \sum_{g\mid q}(q/g)^{2/3}
 \sum_{u,e\ge1}(ue)^{-3/2}
 \ll_{\eta,\varepsilon} K^{-1/3+\varepsilon}q^{2/3}\sqrt R .
\]
Here and below one takes smaller auxiliary exponents first to
absorb the divisor functions and powers of logarithms.
This proves \eqref{eq:agg}.
\end{proof}

\section{The common period for a pair of twists}\label{sec:commonperiod}
\begin{proof}[Proof of Lemma~\ref{lem:mixedA}]
We prove both cases together, using the trace calculation of
Section~\ref{sec:PoissonB}, the two-weight estimate of
Lemma~\ref{lem:saddle} and the lattice estimate of
Lemma~\ref{lem:trilinear}. For $i\ne j$ order the indices so
that $q_i>q_j$, which is
possible because $D_1,D_2$ have the same sign.
Denote the weight in \eqref{eq:afe} with conductor $q_k$ by
$\mathcal V_{q_k}$. Applying that equation twice, then using the Hecke
relation on the first factor as in \eqref{eq:secondstart}, gives
\[
 4\sum_{uv=r}\frac{\chi_i(u)}{\sqrt u}
 \sum_{m,n\ge1}
 \frac{\chi_i(m)\chi_j(n)}{\sqrt{mn}}\,
 \mathcal V_{q_i}(um)\mathcal V_{q_j}(n)\Delta_K(vm,n).
\]
For $i\ne j$, the diagonal $n=vm$ involves
\[
 \sum_{m\ge1}\frac{\psi(m)}m \mathcal V_{q_i}(um)\mathcal V_{q_j}(vm)
       =L(1,\psi)+O_{q_{\ast}}\big((u+v)/K\big).
\]
Indeed the derivative of $(\mathcal V_{q_i}(ux)\mathcal V_{q_j}(vx)-1)/x$ has
$L^1(0,\infty)$ norm $O_{q_{\ast}}(\max(u,v)/K)$, by splitting at
$K/\max(u,v)$ and using the bounds following \eqref{eq:afe} with
exponent two at zero. Partial summation with the bounded partial
sums of $\psi$ proves the formula. The diagonal therefore gives
$\mathcal D_{ij}(r)$ with total weighted error
$O_{q_{\ast},\varepsilon}(K^{-1}R^{1+\varepsilon})$ in \eqref{eq:mixedA}.

\smallskip\noindent\emph{The common period.}
For the off-diagonal use Poisson summation with period $cq_{\ast}$ in
both variables. For $k=i,j$ put $h_k=q_{\ast}/q_k$, and define a
$q_{\ast}$-periodic function
\[
 B_k(s)=\begin{cases}\chi_k(s/h_k),& h_k\mid s,\\0,&h_k\nmid s.\end{cases}
\]
The normalized complete sum for each variable is
\[
 G_{k,c}(t)=\frac1{cq_{\ast}}\sum_{m\bmod cq_{\ast}}\chi_k(m)\mathrm e_{cq_{\ast}}(tm)
  =\begin{cases}
    \dfrac{\tau(\chi_k)}{q_k}\,B_k(t/c),&c\mid t,\\
    0,&c\nmid t.
   \end{cases}
\]
This follows by summing over $m$ in a fixed class modulo $q_k$,
then applying the primitive Gauss sum formula, with value one
when $q_k=1$. Thus in \eqref{eq:P} the coefficient is
\[
 P_c(a,b)=\frac1c\sum_{h\bmod c}^{*}
 G_{i,c}(q_{\ast}vh+a)G_{j,c}(q_{\ast}\bar h+b).
\]
For $i\ne j$ the zero frequency vanishes. In fact
$G_{j,c}(q_{\ast}\bar h)\ne0$ requires $c\mid q_j$ and
$(q_j\bar h/c,q_j)=1$, so $c=q_j$. A nonzero first factor
would require $c\mid q_ivh$ and $(q_ivh/c,q_i)=1$, hence
$q_i\mid c$ by looking at each prime dividing $q_i$.
This contradicts $q_i>q_j$, even when $v$ shares primes with
the conductors. For $i=j$ the average at frequency zero over
$cq_{\ast}$ simply repeats the average over $cq_i$ in each variable.
Thus Section~\ref{sec:PoissonB} with the individual conductor
$q_i$ evaluates the diagonal and zero frequency together.
In particular the only possible zero-frequency modulus is $c=q_i$.

\smallskip\noindent\emph{The oscillatory term.}
If $g=(c,q_{\ast})$ and $P_c(a,b)\ne0$, then
\[
 g\mid a,b,\qquad c\mid q_{\ast}^2v-ab,\qquad
 |cq_{\ast} P_c(a,b)|\le\frac{q_{\ast}}{\sqrt{q_iq_j}}g\le q_{\ast}g.
\]
The two divisibility assertions follow from the congruences
$q_{\ast}vh+a\equiv q_{\ast}\bar h+b\equiv0\bmod c$. The second congruence
leaves at most $g$ choices of $h$ and
$|G_{k,c}|\le q_k^{-1/2}$. Since
$q_{\ast}^2r\le q_{\ast}^{2/3}K^{2/3}\le K^{3/4}$ eventually,
Lemma~\ref{lem:saddle} applies with $\eta=1/4$, $Z=q_{\ast}^2v$
and weights $\mathcal V_{q_i}(uM_*)\mathcal V_{q_j}(N_*)$.
Its error is $O_{q_{\ast},\varepsilon}(K^{-3/2+\varepsilon}v)$.
The factor $q_{\ast}/\sqrt{q_iq_j}$ in the complete sums and the
number of residue classes used next are allowed to depend on
the fixed pair.

\smallskip\noindent\emph{Separation for fixed conductors.}
Write $c=gC$, $q_{\ast}=gq_0$, $a=gA$, $b=gB$. The congruence
$q_0\bar h+B\equiv0\bmod C$ requires $(B,C)=1$ and determines a
unit class modulo $C$ since $(q_0,C)=1$. The other congruence is
then equivalent to $C\mid q_0^2v-AB$. In the saddle range this gives
\[
 AB+CD'=q_0^2v,\qquad D'>0,\qquad d=(q_{\ast}^2v-ab)/c=gD'.
\]
On this domain put $s=(q_0vh+A)/C$ and $t=(q_0\bar h+B)/C$.
We have
\[
 cq_{\ast}P_c(a,b)=\frac{q_{\ast}\,\tau(\chi_i)\tau(\chi_j)}{q_iq_j}
      \sum_{h} B_i(s)B_j(t),
\]
where $h$ ranges over unit lifts of the prescribed class to
modulus $gC$ and $\bar h$ is its inverse there.
The multiset of pairs $(s,t)\bmod q_{\ast}$ depends only on
$A,B,C,D',v\bmod q_{\ast}$ once $g$ is fixed. To see this let
$p^\alpha\Vert q_{\ast}$, $p^{\beta}\Vert g$. If $p\nmid C$, divide by the
unit $C$ modulo $p^\alpha$ and let $h$ run over units modulo
$p^{\beta}$. The quotients are well defined because $p^{\alpha-\beta}\mid q_0$,
with a single choice when $\beta=0$. If $p^m\Vert C$ with $m\ge1$,
we have $\beta=\alpha$ and $p\nmid q_0B$. The inverse lifts run
locally through $\bar h_0+p^m z$ modulo $p^{m+\alpha}$,
$z\bmod p^\alpha$, so $t$ runs through all residues modulo
$p^\alpha$ with unit slope $q_0/(C/p^m)$. Further,
\[
 s(Ct-B)\equiv D'+At\pmod g
\]
by expanding $(Cs-A)(Ct-B)=q_0^2v h\bar h$ and dividing the
resulting congruence modulo $gC$ by $C$. Here $Ct-B$ is a unit
modulo $p^\alpha$, which determines $s$ from $t$. The Chinese
remainder theorem combines the independent local choices. This
also covers the prime $2$ and all common factors of the conductors.

Expansion by the finitely many residue classes now writes
$cq_{\ast}P_c(a,b)$ on the coprime domain as a sum of $O_{q_{\ast}}(1)$ products
of bounded functions of $(A,B)$, $(C,D')$ and $v$, respectively.
Choose this same separated expression as an extension to the
domain without $(B,C)=1$. The factor $\mathbf 1_{(C,q_0)=1}$
can be included in the second function.

\smallskip\noindent\emph{Summation.}
Take arbitrary $|\beta_r|\le1$ and sum with weights $\beta_r/\sqrt r$.
The saddle errors in Lemma~\ref{lem:saddle} contribute
\[
 \ll_{q_{\ast},\varepsilon} K^{-3/2+\varepsilon}
       \sum_{uv\le R}\frac{\sqrt v}{u}
 \ll_{q_{\ast},\varepsilon} K^{-3/2+\varepsilon}R^{3/2}.
\]
In the leading term the outer weights are a constant of size
$O(K^{-1/2})$ times $\chi_i(u)\beta_{uv}/(u\sqrt v)$.
Fix $u,g$ and the sign of $a,b$. Separate the two Mellin
integrals as after Lemma~\ref{lem:saddle}, at a cost
$O_{q_{\ast}}((1+\log\log K)^2)$, and apply the residue expansion above.
Enforce $(B,C)=1$ by $\sum_{e\mid(B,C)}\mu(e)$.
As $(e,q_0)=1$, necessarily $e\mid v$. Set
\[
 B=eB',\qquad C=eC',\qquad v=ew,\qquad
 x'=AB',\qquad y'=C'D',\qquad Q=q_0^2 .
\]
Then $x',y'>0$, $x'+y'=Qw$, $w\le R/(ue)$, and
\[
 F(ab,q_{\ast}^2v-ab)=F(x',y'),\qquad
 \frac1{\sqrt v\{ab(q_{\ast}^2v-ab)\}^{1/4}}
   =\frac1{ge\sqrt w(x'y')^{1/4}} .
\]
For fixed $e$ the sums over factorizations of $x'$ and $y'$
give separate coefficients bounded by $O_{q_{\ast},\varepsilon}(K^\varepsilon)$
by the divisor bound. All remaining dependence on $w$, including
$\beta_{uew}$ and the cutoff, is a function of $x'+y'$.
On dyadic intervals with lower endpoints $U\le V$, interchanging
the variables if needed, $V\le QR/(ue)\le K^{2/3}Q^{1/3}$.
Absorb $w^{-1/2}$ at cost $(Q/V)^{1/2}$.
Lemma~\ref{lem:trilinear} gives the bound
\[
 \ll_{q_{\ast},\varepsilon} K^{1/6+\varepsilon}
       (Q/V)^{1/2}Q^{-2/3}\sqrt{UV}
 \ll_{q_{\ast},\varepsilon} K^{1/6+\varepsilon}\sqrt{R/(ue)}
\]
before the factor $1/(ge)$ and the outer weights. Restoring them
and absorbing logarithms into $\varepsilon$, the total is
\[
 \ll_{q_{\ast},\varepsilon} K^{-1/3+\varepsilon}\sqrt R
      \sum_{g\mid q_{\ast}}\frac1g\sum_{u,e\ge1}(ue)^{-3/2}.
\]
The previous diagonal and saddle errors divided by
$K^{-1/3}\sqrt R$ are respectively
$O_{q_{\ast},\varepsilon}(K^{-2/3+\varepsilon}\sqrt R)$ and
$O_{q_{\ast},\varepsilon}(K^{-7/6+\varepsilon}R)$, both admissible.
Choosing the phases $\beta_r$ to give the absolute values proves
\eqref{eq:mixedA}.
\end{proof}

\clearpage\part{Mollification and simultaneous nonvanishing}
\section{Mollification with prescribed local data}\label{sec:mollifier}

Iwaniec and Sarnak \cite[pp.~162--163, (2.22)--(2.25)]{IS}
use a twisted Hecke sum to mollify a central value
and optimize its coefficients by minimizing a quadratic form
with a prescribed first moment. They trace the use of mollifiers
to Bohr and Landau's study of the zeros of the zeta function and
to Selberg's work on the critical line. Kowalski, Michel
and VanderKam \cite[\S2, (8)--(9)]{KMV} use a polynomial weight on
squarefree indices, following Conrey's work on derivatives of
Riemann's $\xi$-function.
Balkanova and Frolenkov \cite[\S8.1, (8.1)--(8.3)]{BF} take a
quadratic polynomial in the weight aspect. We diagonalize on
squarefree indices, keeping the primes of the conductor and the
fixed test primes separate. This allows us to remove the harmonic
weights without diminishing the proportion.

Fix \(0\le\delta<1/2\), \(q\le C_0' K^\delta\), and
\[
 0<\theta<\frac{1-2\delta}{3},\qquad X=K^\theta.
\]
In this section $Q$ denotes a squarefree product of primes.
For a fixed finite set $P$, possibly empty, use the notation
$\mathbf t_f$ and $\langle\,\cdot\,\rangle_P$ of
Corollary~\ref{cor:local}. Define \(Q=\operatorname{rad}(q\prod_{p\in P}p)\),
\(c_Q=\varphi(Q)/Q\) and
\[
 \mathcal S=\{m\le X:\ \mu^2(m)=1,\ (m,Q)=1\},\qquad
 H_Q(y)=\sum_{\substack{n\le y\\(n,Q)=1}}
 \frac{\mu^2(n)}{\varphi(n)},\qquad H=H_Q(X).
\]
Here \(\mu\) without a subscript denotes the M\"obius function.
All estimates below are uniform in the permitted discriminants.

\subsection{The coefficients}
For \(L_2=1+\log\log(3Q)\) we have
\begin{equation}\label{eq:MH}
 H_Q(y)=c_Q\log y+O(L_2^2)\quad(y\ge1),\qquad c_Q\gg L_2^{-1}.
\end{equation}
Indeed the summand is the Dirichlet convolution of \(n\mapsto 1/n\)
with the function \(g_Q\) of Euler factors
\[
 (1-p^{-1-s})(1+p^{-s}/(p-1))\quad(p\nmid Q),\qquad
 1-p^{-1-s}\quad(p\mid Q).
\]
At \(s=0\) their product is \(c_Q\), and
\(\sum_n |g_Q(n)|(1+\log n)\ll L_2^2\).
For the latter bound, primes outside \(Q\) contribute convergent
sums even with a logarithm. At the remaining primes use
\(\prod_{p\mid Q}(1-1/p)^{-1}\ll L_2\) and
\(\sum_{p\mid Q}(\log p)/p\ll L_2\), obtained from Mertens' estimates
by splitting at \(\log(3Q)\). For $p>\log(3Q)$ the contribution
to the log-weighted sum is bounded by
$\sum_{p\mid Q}\log p/\log(3Q)\le1$, which also bounds the
tail for the logarithm of the product up to an absolute constant.
Summing the convolution proves
\eqref{eq:MH}, with the tail \(n>y\) in the coefficient of \(\log y\)
bounded using \(\log y\le\log n\).

For squarefree \(m\) let \(\alpha(m)=\tau(m)/m\) and
\(\beta(m)=\varphi(m)/m^2\). Choose real \(x_m\) by
\[
 z_d=\sum_{dt\in\mathcal S}\alpha(t)x_{dt}
     =\mu(d)d/\varphi(d)\quad(d\in\mathcal S).
\]
Inverting on multiples gives
\[
 x_m=\sum_{mt\in\mathcal S}\mu(t)\alpha(t)z_{mt}
     =\frac{\mu(m)m}{\varphi(m)}
        \sum_{mt\in\mathcal S}\frac{\tau(t)}{\varphi(t)}
     \ll \frac{m}{\varphi(m)}\log^2(2X).
\]
The bound follows from \(\prod_{p\le X}(1+2/(p-1))\ll\log^2(2X)\).
In particular \(x_m\ll_\epsilon K^\epsilon\) for every \(\epsilon>0\).
Two identities used below are
\begin{equation}\label{eq:Mident}
 \sum_{m\in\mathcal S}\frac{x_m}{m}
 =\sum_{d\in\mathcal S}\frac{\mu(d)z_d}{d}=H,\qquad
 \sum_{d\in\mathcal S}\beta(d)z_d^2=H.
\end{equation}
The first follows by expanding \(z_d\) and using
\(\sum_{d\mid m}\mu(d)\tau(m/d)=1\).

Put \(a_p=\chi(p)/\sqrt p\) and set
\[
 M(f)=\sum_{m\in\mathcal S}
       \frac{x_m\chi(m)\lambda_f(m)}{\sqrt m},\qquad
 T_P(\mathbf t)=\prod_{p\in P}(1-a_pt_p+a_p^2),\qquad
 \mathcal M(f)=T_P(\mathbf t_f)M(f).
\]
The bound $|\lambda_f(p)|\le2$ makes $T_P(\mathbf t_f)$ uniformly
bounded for fixed $P$.
The Petersson formula for \(m,n\le X\) gives
\begin{equation}\label{eq:Mnorm}
 \mathbb E_K[\mathcal M^2]\ll_P \sum_{m\in\mathcal S}x_m^2/m+o(1)
 \ll_P \log^5(2X).
\end{equation}
Indeed the Bessel series off the diagonal is smaller than every
negative power of \(K\) since \(4\pi\sqrt{mn}\ll K^\theta\), and
\(\prod_{p\le X}(1+p/(p-1)^2)\ll\log(2X)\).

\subsection{Evaluation of the two moments}
For every fixed real polynomial \(B\) in the coordinates at \(P\),
we claim
\begin{align}
 \mathbb E_K[B(\mathbf t_f)\mathcal M(f)L_f]
   &=2\langle B\rangle_P H+o(H),\label{eq:Mone}\\
 \mathbb E_K[B(\mathbf t_f)\mathcal M(f)^2L_f^2]
   &=4c_Q H\big(\langle B\rangle_P(\log(Kq)+\log X)
                  +o(\log K)\big).\label{eq:Mtwo}
\end{align}
All Hecke indices in the second moment are at most $R=C_{B,P}X^2$
for a fixed $C_{B,P}\ge1$. The strict inequality on $\theta$ gives
$q^{4/3}R\le K^{2/3}$ and $q^2 R\le K^{1-\eta}$ for some
$\eta>0$, since $2\delta+2(1-2\delta)/3<1$.
Expand $BT_P^2$ into the fixed Hecke basis at $P$. Its coefficients
are bounded uniformly, as each $a_p$ ranges over a fixed finite set.
Every resulting index has the form $r=s mn/b^2$, where $s$ is
bounded and supported at $P$, $b\mid(m,n)$, and $m,n\in\mathcal S$.
For fixed $s$ and $r$, the number of choices of $m/b,n/b$ is
at most $\tau(r/s)$ when $s\mid r$. Moreover
\[
 \frac1{\sqrt{mn}}=\frac{\sqrt s}{b\sqrt r}.
\]
Summing $1/b$ over $b\le X$ shows that the total absolute
coefficient at $r$ is $O_{\varepsilon,B,P}(K^\varepsilon/\sqrt r)$.
Thus Theorem~\ref{thm:aggregate} bounds the total second moment error by
\begin{equation}\label{eq:cost}
 \ll_{\varepsilon,B,P,\theta,\delta,C_0'}
       K^{-1/3+\varepsilon} q^{2/3} X=o(1)
\end{equation}
for $\varepsilon$ small enough. The same proof applies to any
replacement coefficients satisfying $x_m\ll_\varepsilon K^\varepsilon$.
The first moment error is $o(1)$ by \eqref{eq:first}.

For the Chebyshev polynomials $U_j$ of the second kind write
$\mathcal U_j(t)=U_j(t/2)$, so
$\mathcal U_j(2\cos v)=\sin((j+1)v)/\sin v$ by continuity.
Then $\mathcal U_j(\lambda_f(p))=\lambda_f(p^j)$ and the
$\mathcal U_j$ are orthonormal for $\mu_{\rm ST}$.
For \(R(t)=(1-at+a^2)^{-1}\)
and \(|a|<1\),
\[
 \int U_j(t/2)R(t)\,d\mu_{\rm ST}(t)=a^j,\qquad
 (1-a^2)\int U_j(t/2)R(t)^2\,d\mu_{\rm ST}(t)=(j+1)a^j.
\]
The generating series for \(U_j\) proves the first identity.
Differentiating \(aR(t)\) with respect to \(a\) proves the second.
These are precisely the local factors of
\(\chi(r)/\sqrt r\) and \(\chi(r)\tau(r)/\sqrt r\), also when
\(p\mid q\) and \(a=a_p=0\). Thus \(BT_P\) contributes
\(\langle B\rangle_P\) to the first moment. Together with
\eqref{eq:Mident} this proves \eqref{eq:Mone}.
In the second moment \(BT_P^2\) contributes
\(\langle B\rangle_P\prod_{p\in P}(1-a_p^2)\), changing the prefactor
\(4c_q\) to \(4c_Q\) times \(\langle B\rangle_P\).
This computation temporarily omits the part of \(-\tfrac12\log r\)
supported at \(P\). That part applies a bounded linear functional to
the fixed-degree polynomial \(BT_P^2\) and multiplies the quadratic
form without logarithms, evaluated below as \(H\). Its contribution
is \(O_{B,P}(c_QH)\), since \(c_q/c_Q\) is bounded in terms of \(P\).

It remains to evaluate the quadratic form from the primes outside
\(P\). For \(m,n\in\mathcal S\) its matrix entry is
\[
 \frac{1}{mn}\sum_{b\mid(m,n)} b\,\tau(mn/b^2)
       \left(C_q-\tfrac12\log(mn/b^2)\right).
\]
Here the signs cancel since \(\chi(mn)\chi(mn/b^2)=1\).
Extend \(x_m\) by zero to all divisors of the product of the primes
\(p\le X\) outside \(Q\). The transformation \(x\mapsto z\) is the
tensor product of the matrices \(V_p\) below, with exponents indexed
by \(0,1\). The extension is compatible with the same zero extension
of \(z\), since \(\mathcal S\) is closed under taking divisors.
The coefficient of \(C_q\) is the tensor product of \(A_p\).
The logarithmic term subtracts, for each \(p\), this tensor product
with \(A_p\) replaced by \(D_p\log p\), where
\[
 V_p=\begin{pmatrix}1&2/p\\0&1\end{pmatrix},\quad
 A_p=\begin{pmatrix}1&2/p\\2/p&(p+3)/p^2\end{pmatrix},\quad
 D_p=\begin{pmatrix}0&1/p\\1/p&3/p^2\end{pmatrix}.
\]
Direct multiplication gives
\[
 (V_p^{-1})^{t}A_pV_p^{-1}=\operatorname{diag}(1,\beta(p)),\qquad
 (V_p^{-1})^{t}D_pV_p^{-1}
      =\begin{pmatrix}0&1/p\\1/p&-1/p^2\end{pmatrix}.
\]
Hence the coefficient of \(C_q\) is \(H\) by \eqref{eq:Mident}.
Since \(z_{pd}=-p z_d/(p-1)\) whenever \(pd\in\mathcal S\),
the remaining term, including its sign, is
\[
 \sum_{\substack{p\le X\\p\nmid Q}}\log p
 \left(\frac{2}{p-1}+\frac{1}{(p-1)^2}\right)
 \sum_{pd\in\mathcal S}\frac{1}{\varphi(d)}
 =c_Q\log^2 X+O(L_2^2\log(2X)).
\]
Indeed the inner sum is \(H_Q(X/p)+O(\log(2X)/(p-1))\) by omitting
multiples of \(p\), using \(H_1(y)\ll\log(2y)\).
Now use \eqref{eq:MH} and partial summation of
\(\sum_{p\le y}(\log p)/p=\log y+O(1)\). More explicitly, the
leading sum before multiplication by $c_Q$ is
\[
 2\sum_{p\le X}\frac{\log p}{p}\log\frac Xp
 =2\int_1^X\sum_{p\le t}\frac{\log p}{p}\,\frac{dt}t
 =\log^2 X+O(\log(2X)).
\]
The excluded primes cost \(O(L_2\log(2X))\).
Since \(C_q=\log(Kq)+O(L_2)\) and
$L_2^2=o(c_Q\log X)$ uniformly by \eqref{eq:MH}, this proves
\eqref{eq:Mtwo}.

\subsection{The size threshold and the local inequality}

The global bound \eqref{eq:Mnorm} is too large for the threshold
$(\log K)^{-1/2-\epsilon_0}$. We
first estimate a smoothed mollifier on a set of harmonic mass
$1-o(1)$. We then control the cost of smoothing in the second
moment that includes the central value.

For a real $w\in C_c^\infty(\mathbb R)$ vanishing on $[1,\infty)$, set
\[
 z_d[w]=z_d\,w\left(\frac{\log d}{\log X}\right),\qquad
 x_m[w]=\sum_{mt\in\mathcal S}\mu(t)\alpha(t)z_{mt}[w].
\]
Write $M_w$ and $\mathcal M_w=T_P M_w$ for the mollifiers formed
with $x_m[w]$ in place of $x_m$. Inversion gives
$|x_m[w]|\le\|w\|_\infty |x_m|$, since all summands for the
original $x_m$ have the sign of $\mu(m)$.

\begin{lemma}\label{lem:btypical}
For every fixed $\epsilon>0$ and every such fixed $w$, uniformly
in the permitted twists,
\[
 \mathbb E_K\!\left[\mathbf 1_{\{|\mathcal M_w|>
             (\log K)^{3/2+\epsilon}\}}\right]=o(1).
\]
\end{lemma}

\begin{proof}
Set $R=\log\log K$, $Y=K^{1/R^4}$, $J=\lceil R^2\rceil$ and
\[
 S=\sum_{\substack{p\le Y\\p\nmid Q}} a_p\lambda_f(p),
 \qquad F_J(s)=(1+s/J)^J .
\]
For large $K$ we have $Y<X$. Write $\mathbb E_{\rm ST}$ for
expectation on replacing the $\lambda_f(p)$ by independent
coordinates $t_p$ of law $\mu_{\rm ST}$, with prime powers
evaluated by the Hecke recurrence. We have
\[
 \mathbb E_K[M_w^2F_J(S)^2]
 =\mathbb E_{\rm ST}[M_w^2F_J(S)^2]+o(1).
\]
Indeed, all indices after Hecke multiplication are at most
$X^2Y^{2J}=K^{2\theta+o(1)}$, so the Petersson formula against
index one gives arbitrary power saving off the diagonal.
The sum of the absolute Hecke coefficients is at most
\[
 \left(\sum_{m\in\mathcal S}
       \frac{|x_m[w]|\tau(m)}{\sqrt m}\right)^2
 \left(1+\frac2J\sum_{p\le Y}p^{-1/2}\right)^{2J}
 =K^{O(1)} .
\]
This follows by taking absolute values before multiplication
and using the fact that $\lambda(n)=\tau(n)$ satisfies the Hecke
relations with nonnegative coefficients. The last factor is
$K^{o(1)}$, since $\sum_{p\le Y}p^{-1/2}\ll\sqrt Y$ and
$J\log Y\ll(\log K)/R^2$. The identity coefficient
equals the independent expectation by Chebyshev orthogonality.

In the independent model use Fourier inversion in the convention
$w(t)=\int_{\mathbb R}\widehat w(u)e^{iut}\,du$. We obtain
\[
 M_w=\int_{\mathbb R}\widehat w(u)
 \prod_{\substack{p\le X\\p\nmid Q}}
 \left(1+e^{iu\log p/\log X}
       \frac{2-\chi(p)\sqrt p\,t_p}{p-1}\right)\,du .
\]
In fact the factor multiplying the exponential is
$z_p(a_pt_p-2/p)$. On expansion, integration removes all
products of index $d>X$ and multiplies the others by
$w(\log d/\log X)$, giving precisely the inversion formula
for $x_m[w]$. Only the original short polynomial was used
in the Petersson formula.

For $p\nmid Q$, $|z|=1$ and $h\in\{0,2,-2\}$, the local integral is
\[
 \int e^{ha_pt}
 \left|1+z\frac{2-\chi(p)\sqrt p\,t}{p-1}\right|^2
 d\mu_{\rm ST}(t)
 =1+\frac{1+h^2/2+(4-2h)\Re z}{p}+O(p^{-3/2}).
\]
Expand through order $1/p$ using the mean zero, variance one
and bounded support of the local law. For $h=2$ the coefficient
of $1/p$ is exactly $3$, independently of $z$. For $h=0,-2$
it is at most $5,11$, respectively. Moreover,
\[
 F_J(s)^2\le e^{2s}+e^{-4J-2s}\qquad(s\in\mathbb R).
\]
For $s\ge-J$ use $1+s/J\le e^{s/J}$, and otherwise use
$(t-1)e^{-t}\le e^{-2}$ for $t=-s/J\ge1$. Applying
Cauchy--Schwarz with respect to $|\widehat w(u)|\,du$, then
independence and Mertens' estimate, gives
\begin{align*}
 \mathbb E_K[M_w^2F_J(S)^2]
 &\ll_w(\log Y)^3(\log X/\log Y)^5+
             e^{-4J}(\log X)^{11}+o(1)\\
 &\ll_w(\log K)^3 R^8 .
\end{align*}
The factor with exponent $5$ comes from $Y<p\le X$.
Also $\mathbb E_K S^2\ll R$ by Petersson and Mertens.
By Markov's inequality, outside a set of harmonic mass $o(1)$,
\[
 |S|\le R^{2/3},\qquad
 |M_w F_J(S)|\le(\log K)^{3/2}R^5.
\]
On this range $\log F_J(S)=S+O(S^2/J)=S+o(1)$.
Since $T_P$ is bounded in terms of $P$, the resulting bound
$|\mathcal M_w|\ll_P(\log K)^{3/2}R^5\exp(R^{2/3})$
proves the lemma.
\end{proof}

We record also a consequence at a finer scale. For any positive
$b=b(K)\to\infty$ the same proof gives
\begin{equation}\label{fine}
 |\mathcal M_w|\le(\log K)^{3/2}\exp(b\sqrt{\log\log K}/2)
\end{equation}
outside harmonic mass $o(1)$. Indeed use $|S|\le
\min(R^{2/3},b\sqrt R/4)$, available by the second moment. All
estimates hold if $\log X/\log K$ varies over a compact subinterval
of $(0,(1-2\delta)/3)$, by the same strict margins.

Fix $0<\kappa<1/2$ and choose such a $w$ with $0\le w\le1$
and $w=1$ on $[0,1-\kappa]$. We claim
\begin{equation}\label{eq:bsmoothing}
 H^{-2}\mathbb E_K[(\mathcal M-\mathcal M_w)^2 L_f^2]
 \ll_{P,\delta,\theta}\kappa+o(1),
\end{equation}
where the implied constant is independent of $\kappa$.
The transformed coefficients of the difference are bounded by
$|z_d|$ and supported on $X^{1-\kappa}<d\le X$.
By \eqref{eq:MH} the sum of $1/\varphi(d)$ over $d\in\mathcal S$
in this range is $H_\partial=\kappa H+o(H)$.
The calculation of \eqref{eq:Mtwo} applies with the difference
coefficients, since the same absolute bounds on the $x_m$ hold
in the off-diagonal estimate. In the main term the diagonal
matrix gives at most $H_\partial$ before multiplication by
$4c_Q C_q$. A logarithm at a prime in $P$ costs $O_P(c_Q H_\partial)$.
For a logarithm at $p\nmid Q$ the two indices agree away from $p$
and at least one contains $p$. Write the larger index as $n=pd$.
The three possible nonzero matrix entries, after inserting the
$z$-coefficients and the diagonal factors away from $p$, have
absolute values at most
\[
 \frac{1}{\varphi(d)(p-1)},\qquad
 \frac{1}{\varphi(d)(p-1)},\qquad
 \frac{1}{\varphi(d)(p-1)^2},
\]
each bounded by $1/\varphi(n)$. Summing $\log p$ over $p\mid n$
costs at most $\log X$. Thus the moment in \eqref{eq:bsmoothing}
before division by $H^2$ is
$O_P(c_Q(|C_q|+1+\log X)H_\partial)+o(1)$.
Since $H\sim c_Q\log X$ and $C_q\ll\log K$, this proves
\eqref{eq:bsmoothing}.

Let $\mathcal A=\{f\in\mathcal B_K:
 |L_f|\ge(\log K)^{-1/2-\epsilon_0}\}$.
On $\mathcal A^c$, outside the exceptional set of
Lemma~\ref{lem:btypical} with $\epsilon=\epsilon_0/2$, we have
\[
 H^{-1}|\mathcal M_w L_f|
 \ll_\theta c_Q^{-1}(\log K)^{-\epsilon_0/2}=o(1).
\]
By \eqref{eq:Mtwo} with $B=1$ and \eqref{eq:bsmoothing},
$\mathbb E_K[\mathcal M_w^2 L_f^2]\ll H^2$, so the exceptional
set contributes $o(H)$ to the absolute first moment by
Cauchy--Schwarz. Replacing $\mathcal M_w$ by $\mathcal M$
costs at most $O(\sqrt\kappa H)+o(H)$ by \eqref{eq:bsmoothing}.
Taking the upper limit in $K$ after division by $H$, then letting
$\kappa\downarrow0$, proves
\[
 \mathbb E_K[\mathbf 1_{\mathcal A^c}
             |B(\mathbf t_f)\mathcal M L_f|]=o(H)
\]
for every fixed polynomial $B$, which is bounded on $[-2,2]^P$.
For \(B\ge0\) with \(\langle B\rangle_P>0\), a second application
of Cauchy--Schwarz on \(\mathcal A\), followed by
\eqref{eq:Mone}--\eqref{eq:Mtwo}, yields
\[
 \mathbb E_K[\mathbf 1_{\mathcal A} B(\mathbf t_f)]
 \ \ge\ \langle B\rangle_P
   \frac{\log X}{\log(Kq)+\log X}+o(1).
\]
A nonnegative continuous \(B\) on the compact cube is a uniform
limit of squares of polynomials, by approximating \(\sqrt B\).
Since \(\mathbb E_K[1]=1+o(1)\), we may first take a lower limit
in \(K\), then pass to continuous tests, and finally let
\(\theta\) increase to \((1-2\delta)/3\). Thus
\begin{equation}\label{eq:Mlocal}
 \liminf_{K\to\infty}\mathbb E_K[\mathbf 1_{\mathcal A} B(\mathbf t_f)]
 \ \ge\ \frac{1-2\delta}{4+\delta}\langle B\rangle_P .
\end{equation}
The lower limit holds along every admissible sequence of twists.

Replacing the threshold by $b_h(K)$ gives the same result.
In the preceding proof use \eqref{fine} with $b=h(K)$ in place
of Lemma~\ref{lem:btypical}. The bound on the failed contribution
after division by $H$ is then $O_\theta(c_Q^{-1}
e^{-h(K)\sqrt{\log\log K}/2})=o(1)$ off the exceptional set,
for the smoothed mollifier. The exceptional set and the removal of
smoothing cost the same as before.
\section{Comparison with ordinary counting}\label{sec:natural}
Kowalski and Michel \cite[\S3.3, Proposition~2]{KM99} remove
harmonic weights in prime level by approximating a symmetric-square
value by a short Dirichlet polynomial. See also Iwaniec and Sarnak
\cite[p.~165, before Theorem~7]{IS} and, in a single weight,
Balkanova and Frolenkov \cite[\S8.6]{BF}. Here we approximate
the change of measure in mean square by a finite Euler product.
Keeping its primes fixed until after the weight limit lets us
apply the same argument to every event considered below.

Put
\[
 W(f)=\frac{L(1,\operatorname{sym}^2 f)}{\zeta(2)} .
\]
To check the normalization, unfold the level-one Eisenstein
series $\sum_{\gamma\in\Gamma_\infty\backslash\mathrm{SL}_2(\mathbb Z)}
(\Im\gamma z)^s$ against $y^K|f(z)|^2$ with hyperbolic measure.
Here $\Gamma_\infty$ is the full stabilizer of infinity, including
$-I$. For $\Re s>1$ this gives
\[
 \frac{\Gamma(K+s-1)}{(4\pi)^{K+s-1}}
 \sum_{n\ge1}\frac{\lambda_f(n)^2}{n^s}
 =
 \frac{\Gamma(K+s-1)}{(4\pi)^{K+s-1}}
 \frac{\zeta(s)L(s,\operatorname{sym}^2 f)}{\zeta(2s)}
\]
by the Hecke recurrence. The Eisenstein series has residue $3/\pi$
at $s=1$, from the coefficient
$\sqrt\pi\,\Gamma(s-\tfrac12)\zeta(2s-1)/
(\Gamma(s)\zeta(2s))$ of $y^{1-s}$ in its constant term.
Taking residues, justified by cuspidality, yields
\[
 \frac3\pi\langle f,f\rangle
 =\frac{\Gamma(K)}{(4\pi)^K}W(f),\qquad
 \omega_f W(f)=\frac{12}{K-1}.
\]
The second identity also follows from \cite[(2.12)]{BF}, with
$2k=K$. Thus $\omega_f=2\pi^2/((K-1)L(1,\operatorname{sym}^2 f))$,
exactly the weight of Lau and Wu \cite[before Proposition~6.1]{MLW}.
The uniformly convergent expansion
\[
 w_p(t)=\sum_{j\ge0}p^{-j}\mathcal U_{2j}(t)
\]
follows by taking the even part of the generating series, using
$|\mathcal U_{2j}(t)|\le 2j+1$. It shows that \(\langle W_P\rangle_P=1\)
and \(\langle W_P^2\rangle_P=\prod_{p\in P}(1-p^{-2})^{-1}\).

\begin{lemma}\label{lem:Mlocalize}
For each fixed \(P\),
\[
 \lim_{K\to\infty}\mathbb E_K[(W(f)-W_P(\mathbf t_f))^2]
 =\zeta(2)-\prod_{p\in P}(1-p^{-2})^{-1}.
\]
\end{lemma}
\begin{proof}
The Petersson formula at fixed indices gives convergence of harmonic
averages to product Sato--Tate integrals for polynomials, hence for
continuous functions by uniform approximation and Deligne's bound.
In particular \(\mathbb E_K[W_P^2]\to\langle W_P^2\rangle_P\).
By the Eichler--Selberg trace formula, for each fixed \(n\),
\[
 \mathbb E_K[W(f)\lambda_f(n^2)]
 =\frac{12}{K-1}\sum_{f\in\mathcal B_K}\lambda_f(n^2)
 =\frac1n+O_n(K^{-1}).
\]
Here is the specialization. For $m=n^2$, $K>2$ even, write
$\mathcal H$ for the extended Kronecker--Hurwitz class numbers
of Popa and Zagier \cite[p.~107]{PZ}. Their Corollary~1 and
the identity following its proof \cite[p.~110]{PZ} give
\[
 2\operatorname{tr}(T_m\mid S_K)+\sigma_{K-1}(m)
 =-\sum_{t\in\mathbb Z} p_{K-2}(t,m)\mathcal H(4m-t^2),
 \qquad
 \sum_{j\ge0}p_j(t,m)z^j=(1-tz+mz^2)^{-1}.
\]
Here $\sigma_{K-1}(m)=\sum_{d\mid m}d^{K-1}$. At $t=\pm 2n$
the polynomial is $(K-1)n^{K-2}$, so $\mathcal H(0)=-1/12$
gives $(K-1)n^{K-2}/6$ from the two endpoints together.
For $|t|<2n$ the two roots of $X^2-tX+m$ are distinct and
have modulus $n$. Their divided difference of $X^{K-1}$ bounds
each polynomial by $O_n(n^{K-2})$. There are only finitely many
such $t$ for fixed $n$.

In the exterior range only $t^2-4m=h^2$ with $h>0$ can contribute,
and $\mathcal H(-h^2)=-h/2$. Factoring $(|t|-h)(|t|+h)=4m$
gives $|t|=d+d'$, $h=d'-d$ with $dd'=m$, $d<d'$.
For these two signs the combined contribution is
$(d')^{K-1}-d^{K-1}$ by the same divided difference.
The exterior contribution less $\sigma_{K-1}(m)$ is thus
$-2\sum_{d\mid m,\,d<n}d^{K-1}-n^{K-1}=O_n(n^{K-1})$.
The eigenvalue of $T_m$ is $a_f(m)$, so halving and dividing by
$n^{K-1}$ gives
$\sum_f\lambda_f(n^2)=(K-1)/(12n)+O_n(1)$ as claimed.
For $n=1$ the exterior sum is empty and the same calculation
gives $d_K=(K-1)/12+O(1)$.

Each term in the expansion of $W_P$ is
$\lambda_f(n^2)/n$ for an integer $n$ supported at $P$.
Thus
\(\mathbb E_K[W W_P]\to\prod_{p\in P}(1-p^{-2})^{-1}\), by the
uniform expansion above and bounded total mass
\(\mathbb E_K[W]=12\#\mathcal B_K/(K-1)\).
Finally Lau and Wu \cite[Proposition 6.1]{MLW}, with any fixed
$0<\eta<1/31$ and \(m=2,z=2\),
give \(\lim\mathbb E_K[W^2]=\zeta(2)\). Their full-family
conclusion applies because the exponent is positive, and their
allowed size of the exponent tends to infinity. At level
one every normalized Hecke eigenform is a newform.
Indeed, with $t=2\cos\alpha$, their measure
$(2/\pi)\sin^2\alpha\,d\alpha$ becomes $d\mu_{\rm ST}(t)$.
Multiplication of the symmetric square local factor at $1$ by
$1-p^{-2}$ gives
\[
 \frac{1-p^{-2}}
 {(1-p^{-1})(1-e^{2i\alpha}/p)(1-e^{-2i\alpha}/p)}=w_p(t).
\]
Dividing their product for the second moment by $\zeta(2)^2$
therefore gives the absolutely convergent product
$\prod_p\int w_p^2\,d\mu_{\rm ST}=\prod_p(1-p^{-2})^{-1}=\zeta(2)$.
Expanding the square proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:density} and Corollary~\ref{cor:local}]
For a fixed finite set \(P_0\) and a nonnegative continuous test
\(G\) at its primes, take \(P\supseteq P_0\) and apply
\eqref{eq:Mlocal} to \(B=G W_P\). The integral on the right is
\(\langle G W_{P_0}\rangle_{P_0}\), independent of \(P\). On the
left replacing \(W_P\) by \(W\) costs at most
\[
 \|G\|_\infty\,
 \mathbb E_K[1]^{1/2}\mathbb E_K[(W-W_P)^2]^{1/2}.
\]
By Lemma~\ref{lem:Mlocalize} this tends to zero upon first taking
the upper limit in \(K\) and then exhausting the primes by \(P\).
Since \(12\#\mathcal B_K/(K-1)\to1\), this proves
\[
 \liminf_{K\to\infty}
 \frac{1}{\#\mathcal B_K}
 \sum_{f\in\mathcal A}G((\lambda_f(p))_{p\in P_0})
 \ \ge\ \frac{1-2\delta}{4+\delta}
          \langle G W_{P_0}\rangle_{P_0}.
\]
Taking $G=1$ gives the claimed natural proportion, while
\eqref{eq:Mlocal} gives the harmonic bound.

For the full family the harmonic limit for continuous tests is
$\langle G\rangle_{P_0}$ by Petersson and approximation.
The same replacement of $W_P$ by $W$ with the event omitted
gives the natural limit $\langle G W_{P_0}\rangle_{P_0}$.
Both limiting measures are absolutely continuous, so every box
has boundary of measure zero. Approximation from below by
continuous functions gives the two bounds for box indicators.
For the full family, approximation also from above gives
convergence to the respective box measures. When all the
intervals have nonempty interior, these measures are positive.
Division by the corresponding full-family masses proves the
relative lower bounds within the box.
\end{proof}

We use this transfer also for arbitrary events independent of $P$.
For each fixed nonnegative continuous test $G$ at $P_0$, first
insert $G W_P$ with $P\supseteq P_0$ fixed. The absolute cost of
replacing $W_P$ by $W$ tends to zero in the iterated limit above,
uniformly in the event. The argument applies to upper bounds as
well as lower bounds.
\section{Mollifying both central values}\label{sec:moll}

The mixed moment preceding Theorem~9 of Iwaniec and Sarnak
\cite[p.~166]{IS} pairs each central value with its own mollifier.
Here we evaluate a mixed moment in a single weight with local
tests. The projection onto primes and semiprimes in
Section~\ref{sec:projection} will supply the additional variance
estimate needed for the intersection bound.

Fix $0<\theta<1/3$ and $X=K^\theta$. Fix a finite set $P$
containing all primes dividing $q_1q_2$ and set $Q=\prod_{p\in P}p$.
In Sections~\ref{sec:moll}--\ref{sec:logA}, $Q$ denotes this
squarefree integer. We use the
mollifier of Section~\ref{sec:mollifier} for each character, at the
length allowed by Lemma~\ref{lem:mixedA}. Explicitly, put
\[
 \mathcal S=\{d\le X:\mu^2(d)=1,\ (d,Q)=1\},\qquad
 H_Q(y)=\sum_{\substack{d\le y\\(d,Q)=1}}
                 \frac{\mu^2(d)}{\varphi(d)},\qquad H=H_Q(X).
\]

For this fixed $Q$, \eqref{eq:MH} says $H_Q(y)=c_Q\log y+O_Q(1)$
for $y\ge1$, and $H_Q(y)=0$ below one.

For $d,m\in\mathcal S$ put
\[
 z_d=\frac{\mu(d)d}{\varphi(d)},\qquad
 x_m=\sum_{mt\in\mathcal S}\frac{\mu(t)\tau(t)}t z_{mt}
   =\frac{\mu(m)m}{\varphi(m)}
     \sum_{mt\in\mathcal S}\frac{\tau(t)}{\varphi(t)} .
\]
On the squarefree support $z_d=\sum_{dt\in\mathcal S}\tau(t)x_{dt}/t$
by inversion. The product $\prod_{p\le X}(1+2/(p-1))\ll\log^2(2X)$
gives $|x_m|\ll(m/\varphi(m))\log^2(2X)\ll_\varepsilon K^\varepsilon$.
For $a_{i,p}=\chi_i(p)/\sqrt p$ define
\[
 R_{i,p}(t)=(1-a_{i,p}t+a_{i,p}^2)^{-1},\qquad
 T_{i,P}=\prod_{p\in P}R_{i,p}(\lambda_f(p))^{-1},
\]
\[
 M_i=\sum_{m\in\mathcal S}\frac{x_m\chi_i(m)\lambda_f(m)}{\sqrt m},
 \qquad \mathcal M_i=T_{i,P}M_i,\qquad V_i=\frac{\mathcal M_i L_i}{2H}.
\]
We use $V_i$ for the normalized mollified value and
$\mathcal V_{q_i}$ for the weight in \eqref{eq:afe}.
For $p\notin P$ put
\[
 d_{i,p}(t)=\frac{2-\chi_i(p)\sqrt p\,t}{p-1}.
\]
The useful polynomial identity
\begin{equation}\label{eq:localinv}
 M_i=\sum_{d\in\mathcal S}\prod_{p\mid d}d_{i,p}(\lambda_f(p)),
 \qquad
 1+d_{i,p}(t)=(1-1/p)^{-1}R_{i,p}(t)^{-1}
\end{equation}
follows by expanding $d_{i,p}=z_p(a_{i,p}t-2/p)$.
In the coefficient of the index $m$, the primes of $d/m$
contribute exactly the inversion formula for $x_m$.

\begin{proposition}\label{prop:V}
For any fixed real polynomial $B$ in the coordinates at $P$,
\begin{align}
 \mathbb E_K[B V_i]&=\langle B\rangle_P+o(1),\nonumber\\
 \mathbb E_K[B V_i V_j]&=\langle B\rangle_P
           (1+\mathbf1_{i=j}/\theta)+o(1).\label{eq:Vmom}
\end{align}
\end{proposition}

\begin{proof}
We first justify the use of the main terms in the trace formulas.
For $r\le K^{1-\eta}$ and each fixed conductor,
\begin{equation}\label{eq:firstpair}
 \mathbb E_K[\lambda_f(r)L_i]
    =\frac{2\chi_i(r)}{\sqrt r}+O_{\eta,A,q_i}(K^{-A})
\end{equation}
for all $A>0$, by Section~\ref{sec:PoissonB} with a smaller
$\eta$ if necessary. Thus the error in the first moment is negligible.
For the second moment, expand $BT_{i,P}T_{j,P}$ in the basis of
Hecke polynomials at $P$. This gives finitely many indices $s$
supported there. By the Hecke relations the resulting index is
$r=smn/b^2$ with $m,n\in\mathcal S$ and $b\mid(m,n)$.
The sum of absolute coefficients at $r$ before normalization
is $O_{B,P,\varepsilon}(K^\varepsilon/\sqrt r)$. Indeed
$(mn)^{-1/2}=\sqrt s/(b\sqrt r)$, and for fixed $s,b$
there are at most $\tau(r/s)$ choices for $(m/b,n/b)$ when $s\mid r$.
Sum $1/b$ for $b\le X$ and apply the divisor bound. This argument
also holds for replacement coefficients satisfying the same bound
on $x_m$. The largest index is $O_{B,P}(X^2)$, so the entire error
by \eqref{eq:mixedA} is $O(K^{-1/3+\varepsilon}X)=o(1)$.

\smallskip\noindent\emph{Local moment functionals.}
Recall the polynomials $\mathcal U_n$ of
Section~\ref{sec:mollifier}, with
$\sum_{n\ge0}a^n \mathcal U_n(t)=(1-at+a^2)^{-1}$. Hence, relative to
$\mu_{\rm ST}$, the densities for the first and second main
terms at $p$ are respectively
\[
 R_{i,p},\qquad
 \rho_{ij,p}=(1-a_{i,p}a_{j,p})R_{i,p}R_{j,p}.
\]
In fact the integral of $\mathcal U_n$ against the second law is
$\sum_{r+s=n}a_{i,p}^r a_{j,p}^s$, by taking the divided difference
of $a/(1-at+a^2)$, or its derivative if the arguments coincide.
For a trivial twist paired with a quadratic twist, the two
unramified densities, distinguished by the value of the quadratic
character, are the measures of Ramakrishnan and Rogawski
\cite[p.~702]{RR} and occur in the level-aspect equidistribution
theorem of Sugiyama and Tsuzuki \cite[Theorem~1.1]{ST}.
For $i=j$ the functional with density $\rho_{ii,p}$ gives the local factor of $C_{q_i}$ in
$\mathcal D_{ii}$. To obtain the part of the logarithm at $p$,
replace $C_{q_i}$ by $-\log p$ and the functional at $p$ by
\[
 \mathcal D_{i,p}(\mathcal U_n)=\tfrac12 n(n+1)a_{i,p}^n .
\]
Use separate variables at the different primes throughout.

The factors $T_{i,P}$ cancel the corresponding $R_{i,p}$
at $P$. In the first moment they leave $\langle B\rangle_P$.
The local first moment of $d_{i,p}$ outside $P$ is $1/(p-1)$,
and so \eqref{eq:localinv} gives $H$. Together with the factor
$2$ of \eqref{eq:first} this proves the first assertion.

\smallskip\noindent\emph{The two equal twists.}
At $P$ the factor $c_{q_i}$ becomes
$c_{q_i}\prod_{p\in P}(1-a_{i,p}^2)=c_Q$. Outside $P$
the ordinary and logarithmic functionals on the products of two
elements of $(1,d_{i,p})$ have matrices
\begin{equation}\label{eq:ordinary}
 \begin{pmatrix}1&0\\0&1/(p-1)\end{pmatrix},\qquad
 \begin{pmatrix}0&-1/(p-1)\\-1/(p-1)&-1/(p-1)^2\end{pmatrix}.
\end{equation}
This uses $t^2=1+\mathcal U_2(t)$. Thus the ordinary quadratic form is $H$,
and logarithms at $P$ cost $O_{P,B}(H)$. Outside $P$
the logarithmic contribution, including its sign and before
multiplication by $4c_Q\langle B\rangle_P$, is
\[
 \sum_{\substack{p\le X\\p\nmid Q}}\log p
   \left(\frac2{p-1}+\frac1{(p-1)^2}\right)
   \sum_{pd\in\mathcal S}\frac1{\varphi(d)}
   =c_Q\log^2 X+O_P(\log(2X)).
\]
Indeed the inner sum is $H_Q(X/p)+O(\log(2X)/(p-1))$ after
excluding the multiples of $p$. Use \eqref{eq:MH} and partial
summation of $\sum_{p\le y}(\log p)/p=\log y+O(1)$.
In detail, the leading sum is
$2c_Q\sum_{p\le X}(\log p)\log(X/p)/p$ up to $O_P(\log(2X))$.
Its evaluation follows by integrating the preceding prime estimate
against $dy/y$ from $1$ to $X$.
Since $C_{q_i}=\log K+O_{q_i}(1)$, division by $4H^2$ gives
the claimed square moment.

\smallskip\noindent\emph{The two distinct twists.}
Write $L_\psi=L(1,\psi)>0$ for the nonprincipal real character
$\psi=\chi_1\chi_2$. Positivity follows from
Dirichlet nonvanishing and the positive Euler product on the real
axis to the right of one. The factors at $P$ contribute
$\langle B\rangle_P\prod_{p\in P}(1-\psi(p)/p)$.
At $p\notin P$ put $e=\psi(p)$. Integrating the choices
of $1,d_{1,p}$ and $1,d_{2,p}$ against $\rho_{12,p}$ gives
a multiplicative function $F$ of two squarefree indices prime
to $Q$. Its values are
\[
 F(1,1)=1,\qquad F(p,1)=F(1,p)=\frac{1-e}{p-1},\qquad
 F(p,p)=\frac{(p-2)e+1}{(p-1)^2}.
\]
Indeed the expectations of $t$ and $t^2$ are $a_{1,p}+a_{2,p}$
and $1+a_{1,p}^2+a_{1,p}a_{2,p}+a_{2,p}^2$. It remains to sum
$F(h,g)$ over $h,g\le X$. We include the summation argument
in detail since cancellation is essential here.
The Dirichlet series of $F$ for $\Re s,\Re w>0$ is
\[
 \sum_{h,g\ge1}\frac{F(h,g)}{h^s g^w}
 =\frac{\zeta(1+s)\zeta(1+w)L(1+s+w,\psi)}
 {L(1+s,\psi)L(1+w,\psi)}\,G(s,w).
\]
Matching terms of order $1/p$ gives absolute convergence of the
Dirichlet series for $G$ when $\Re s,\Re w\ge-1/10$, since the
sum of the absolute nonconstant terms at $p\notin P$ is then
$O(p^{-2+4/10})$. At zero the local factor of the left side is
$(1-e/p)/(1-1/p)^2$ outside $P$. Hence
\[
 G(0,0)=c_Q^2\prod_{p\in P}(1-\psi(p)/p)^{-1}.
\]

For $y\ge1$ set
\[
 \mathcal H_\psi(y)=\sum_{ab\le y}\frac{\mu(a)\psi(a)}{ab}
 =\frac{\log y}{L_\psi}+b_0+O_\psi(\log^{-2}(2y))
\]
with a constant $b_0$. Green and Tao \cite[Example~3, (1.3)
and \S5]{GT} prove the uniform estimate they attribute to
Davenport (their reference~6). Multiplying their average by
$\lfloor y\rfloor$ and reversing the sign of the phase gives
$\sum_{a\le y}\mu(a)\mathrm e(a\alpha)
\ll_A y\log^{-A}(2y)$ uniformly in real $\alpha$, where $\mathrm e(t)=e^{2\pi i t}$. Finite Fourier
expansion of $\psi$ therefore gives
$\sum_{a\le y}\mu(a)\psi(a)\ll_{A,\psi}y\log^{-A}(2y)$
for any $A>0$. The range $a>\sqrt y$ in $\mathcal H_\psi$ contributes
$O_\psi(\log^{-2}(2y))$ by summing over $a$ first for each
$b\le\sqrt y$ and using partial summation. In the remaining range
replace the harmonic sum by $\log(y/a)+\gamma_{\rm E}+O(a/y)$.
Extending the resulting sums in $a$ to infinity by the same
estimate proves the formula, using $L_\psi\ne0$.

For $1\le R,S\le X$ the rectangular sum for the quotient preceding
$G$ is
\[
 \sum_{c\le\min(R,S)}\frac{\psi(c)}c \mathcal H_\psi(R/c)\mathcal H_\psi(S/c)
 =\frac{\log R\log S}{L_\psi}+O_\psi(\log(2X)).
\]
Each error in $\mathcal H_\psi$ contributes at most the stated order since
$\sum_{c\le R}c^{-1}\log^{-2}(2R/c)\ll1$. In the polynomial
terms, bounded partial sums of $\psi$ give convergence of
$\sum_c\psi(c)(\log c)^j/c$ for $0\le j\le2$. Extending the
polynomial sums to infinity costs $O_\psi(\log(2X))$, as the
tail for $j=0$ is $O_\psi(1/\min(R,S))$.
Convolution with the absolutely convergent series of $G$, including
its first two logarithmic moments, now gives
\[
 \sum_{h,g\le X}F(h,g)
 =G(0,0)\frac{\log^2 X}{L_\psi}+O_P(\log(2X)).
\]
Multiplying by $4L_\psi$ and the contribution from $P$ gives
$4\langle B\rangle_P c_Q^2\log^2 X+O_{P,B}(\log(2X))$.
Division by $4H^2$ and \eqref{eq:MH} prove \eqref{eq:Vmom} for the two distinct twists.
\end{proof}

\section{An intersection inequality}\label{sec:intersection}

We record the argument in a form that applies inside a fixed
rectangle of short prime sums as well as on the whole family.

\begin{lemma}\label{lem:overlap}
Let $\mathbb E$ denote probability expectations that may depend on
$K$. Suppose real random variables $V_1,V_2,T$ satisfy
\[
 \mathbb E V_i^2=O(1),\quad \mathbb E V_1V_2=1+o(1),\quad
 \|V_1+V_2-T\|_2^2=2/\theta-2c+o(1),\quad
 \|T\|_3\le 10+o(1).
\]
If $0<\theta^{-1}-c<2$, then
\begin{equation}\label{eq:overlap}
 \lim_{a\downarrow0}\liminf_{K\to\infty}
 \mathbb P(\min(|V_1|,|V_2|)\ge a)
 \ \ge\ \left(\frac{2-\sqrt{2/\theta-2c}}{10}\right)^6.
\end{equation}
\end{lemma}
\begin{proof}
Write $E_a=\{\min(|V_1|,|V_2|)\ge a\}$. On $E_a^c$ the absolute
product is bounded by $a(|V_1|+|V_2|)$. Thus
\[
 \|\mathbf1_{E_a}(V_1+V_2)\|_2^2
 \ge 4\mathbb E[\mathbf1_{E_a}V_1V_2]\ge4-O(a)+o(1)
\]
using $(x+y)^2\ge4xy$ for real $x,y$. By the triangle inequality
and H\"older,
\[
 \|\mathbf1_{E_a}(V_1+V_2)\|_2
 \le\|V_1+V_2-T\|_2+\|T\|_3\,\mathbb P(E_a)^{1/6}.
\]
For each sufficiently small fixed $a>0$, take a subsequence along which
$\mathbb P(E_a)$ tends to its lower limit. The left side has lower
limit at least $\sqrt{4-O(a)}$. Now let $a\downarrow0$ to get
\eqref{eq:overlap}. The events increase in this last limit.
No sign assumption on the mollifiers is needed.
\end{proof}

We will use $\theta=3333/10000$ and verify the numerical
inequality when applying this lemma in Section~\ref{sec:plain}.

\section{Hecke polynomials detecting part of the variance}
\label{sec:projection}

Our test polynomial includes primes and products of two distinct
primes. The prime terms alone capture less than one unit of the
variance of each $V_i$. Three sets of semiprimes bring the total
above one. The supports are chosen so that a third moment bound
for the test follows from even moments of its individual prime sums.
We reserve $\mathcal U_n$ for the one-variable Chebyshev
polynomials. The $U_i$ below are polynomials in many Hecke
eigenvalues, one for each twist.

\begin{lemma}\label{lem:projection}
Fix $0<\theta<1/3$ and $X=K^\theta$. There are real Hecke
polynomials $U_i$, $i=1,2$, and an absolute constant $c>1.025$
such that for each fixed real polynomial $B$ in the coordinates at $P$,
\begin{align}
 \mathbb E_K[B U_i]&=o(1),\label{eq:projzero}\\
 \mathbb E_K[B U_i U_j]
   &=\mathbf1_{i=j}\,c\langle B\rangle_P+o(1),\label{eq:projsecond}\\
 \mathbb E_K[B V_i U_j]
   &=\mathbf1_{i=j}\,c\langle B\rangle_P+o(1).\label{eq:projcross}
\end{align}
For $B\ge0$ on the local cube with $\langle B\rangle_P=1$,
the polynomial $T=2+U_1+U_2$ satisfies
\begin{equation}\label{eq:projhigh}
 \big(\mathbb E_K[B |T|^3]\big)^{1/3}\le 10+o(1).
\end{equation}
The bounds are independent of $P,B$ and of the
two fixed discriminants. The error terms may depend on the fixed data.
\end{lemma}

\begin{proof}
Write $Q=\prod_{p\in P}p$ and $t(p)=\log p/\log X$.
All primes occurring in $U_i$ lie outside $P$.
We first calculate the coefficient detected by an individual
$\lambda_f(n)$ for $n$ squarefree, prime to $Q$, and $n\le X^2$.
In the first moment with $L_i$ the largest Hecke index after
multiplication by the mollifier and a fixed polynomial at $P$
is $O_{P,B}(X^3)$. Since $3\theta<1$, the first moment formula
with an arbitrary power saving applies for each fixed conductor.

In fact, put $a=\chi_i(p)/\sqrt p$ for $p\in P$. The local
functional sending $\lambda_f(p^j)$ to $a^j$ is integration
against $(1-at+a^2)^{-1}d\mu_{\rm ST}(t)$, by the Chebyshev
generating series. The local factors of the mollifier cancel
these denominators. For $m\in\mathcal S$ the Hecke product
$\lambda_f(m)\lambda_f(n)$ contributes the indices $mn/b^2$
with $b\mid(m,n)$. As $m,n$ are prime to $q_i$, the first
moment and the factor $\chi_i(m)$ from the mollifier leave
the common sign $\chi_i(n)$. Thus for every $A>0$,
\begin{equation}\label{eq:projformula}
 \mathbb E_K[B V_i\lambda_f(n)]
  =\langle B\rangle_P\frac{\chi_i(n)}{\sqrt n}\,b_X(n)
           +O_{A,P,B,\theta,D_1,D_2}(K^{-A}),\qquad
 b_X(n)=\frac1H\sum_{m\in\mathcal S}\frac{x_m}{m}
                      \sum_{b\mid(m,n)} b .
\end{equation}
The coefficients $x_m\ll_\varepsilon K^\varepsilon$ allow us
to absorb their absolute sum by starting with a larger power saving.

For $b\mid n$, the inner coefficient after reversing the order
of summation is
\[
 \sum_{be\in\mathcal S}\frac{x_{be}}e
 =\sum_{bh\in\mathcal S}\frac{\mu(h)}h z_{bh}
 =\frac{\mu(b)b}{\varphi(b)} H_{bQ}(X/b),
\]
where $H_{bQ}(y)=0$ for $y<1$. For the first equality insert
$x_{be}=\sum_{bet\in\mathcal S}\mu(t)\tau(t)z_{bet}/t$
and use $\sum_{t\mid h}\mu(t)\tau(t)=\mu(h)$ for squarefree
$h$. The second uses $z_d=\mu(d)d/\varphi(d)$.
Consequently
\[
 b_X(n)=\frac1H\sum_{b\mid n}\frac{\mu(b)b}{\varphi(b)}
                                    H_{bQ}(X/b).
\]
We apply \eqref{eq:MH} with the original fixed $Q$.
If $n$ has at most two prime factors, all $\ge X^\alpha$ for
some fixed $\alpha>0$, then for $b\mid n$ and $1\le y\le X$,
\[
 0\le H_Q(y)-H_{bQ}(y)
 \le\sum_{p\mid b}\frac{H_1(y/p)}{p-1}
 \ll X^{-\alpha}\log(2X).
\]
Here the sums with $y/p<1$ vanish. It follows uniformly for
these indices that
\begin{align*}
 b_X(p)&=b_1(t(p))+o(1),
    &b_1(t)&=\min(t,1),\\
 b_X(pr)&=b_2(t(p),t(r))+o(1)\qquad(p\ne r),
    &b_2(t,u)&=1-(1-t)_+-(1-u)_++(1-t-u)_+ .
\end{align*}
We use $z_+=\max(z,0)$.

\smallskip\noindent\emph{Choice of supports.}
Set
\[
 I=[1/100,3/2],\quad I_0=[1/100,1/2],\quad
 I_1=(1/2,1],\quad I_2=(1,3/2].
\]
Use the union of the following three regions,
\[
 \mathcal R_1=\{(t,u)\in I_1^2:t<u\},\qquad
 \mathcal R_2=I_0\times I_2,\qquad
 \mathcal R_3=(1/4,1/2]\times(3/4,1],
\]
\[
 \mathcal R=\mathcal R_1\cup\mathcal R_2\cup\mathcal R_3 .
\]
All regions satisfy $t+u\le2$. We have $b_2(t,u)=t+u-1$
on $\mathcal R_1$ and $\mathcal R_3$, and $b_2(t,u)=t$ on $\mathcal R_2$. Define
\begin{equation}\label{eq:projectionpolys}
 U_i=
 \sum_{t(p)\in I}\frac{\chi_i(p)b_1(t(p))}{\sqrt p}\lambda_f(p)
 +\sum_{(t(p),t(r))\in\mathcal R}
   \frac{\chi_i(pr)b_2(t(p),t(r))}{\sqrt{pr}}\lambda_f(pr).
\end{equation}
The same supports are used for $i=1,2$. Every prime is at least
$X^{1/100}$, so the exclusions at $P$ are automatic for
sufficiently large $K$. Each pair has $p<r$.

Write
\begin{align}
 c&=\int_I b_1(t)^2\,\frac{dt}{t}
   +\iint_{\mathcal R} b_2(t,u)^2\,\frac{dt\,du}{tu} \nonumber\\
  &=\frac{1-10^{-4}}2+\log(3/2)
   +\frac12\left((\log 2)^2-\frac54\log 2+\frac12\right)
   +\frac{1/4-10^{-4}}2\log(3/2)+c_3>1.025 ,
   \label{eq:projvariance}
\end{align}
where integrating $(t+u-1)^2/(tu)$ over $\mathcal R_3$ gives
\[
 c_3=\tfrac18-\tfrac{13}{32}\log(4/3)-\tfrac9{32}\log2
                      +\log2\log(4/3).
\]
For $\mathcal R_1$ use symmetry and integrate $(t+u-1)^2/(tu)$
over $I_1^2$, then divide by two. For $\mathcal R_2$ the integral
factors. For the numerical inequality it suffices to use
$0.69314<\log 2<0.69315$ and $0.40546<\log(3/2)<0.40547$.
Use also $\log(4/3)=\log 2-\log(3/2)$. These intervals follow by retaining six terms of
$2\sum_{j\ge0}x^{2j+1}/(2j+1)$ at $x=1/3,1/5$ and bounding
the tails by $2x^{13}/(13(1-x^2))$.

For any bounded piecewise smooth $h$ on a fixed subinterval $J$ of $I$,
the prime number theorem in fixed arithmetic progressions gives
\[
 \sum_{t(p)\in J}\frac{\chi_i(p)\chi_j(p)}p h(t(p))
 \ \longrightarrow\
 \mathbf1_{i=j}\int_J h(t)\,\frac{dt}t .
\]
Indeed $\chi_1\chi_2$ is nonprincipal since the primitive
characters are distinct. Partial summation gives the formula.
On $\mathcal R_1$ we can again use symmetry, since $b_2^2$ is
symmetric and the removed diagonal costs
$O(\sum_{p>\sqrt X}p^{-2})=o(1)$. The remaining integrands are
finite sums of products of one-variable functions. Thus the
corresponding double prime sums have the required limits as well.
By \eqref{eq:projformula} this proves \eqref{eq:projcross},
since the sum of $1/n$ on the supports is bounded uniformly
in $K$, and the accumulated power-saving errors are negligible.

For \eqref{eq:projzero} and \eqref{eq:projsecond}, use Petersson
at index one after Hecke multiplication. All resulting indices
are $O_{P,B}(X^4)$ and hence $\le K^{2-\eta}$ for some fixed
$\eta>0$. At such indices $\mathbb E_K[\lambda_f(m)]$
is $\mathbf1_{m=1}$ up to arbitrary power saving, by the
small-argument bound for the Bessel series. The absolute sum
of the coefficients is polynomial in $K$ by the divisor bound.
The constant coefficient factors at $P$ and its complement,
and the constant term of $\lambda_f(n)\lambda_f(m)$ is
$\mathbf1_{n=m}$. The same prime sums now give
\eqref{eq:projzero} and \eqref{eq:projsecond}.

\smallskip\noindent\emph{The third moment.}
For any fixed subinterval $J\subseteq I=[1/100,3/2]$
and any fixed bounded piecewise smooth real function $h$
on $J$, put
\[
 R_i(J,h)=\sum_{t(p)\in J}
      \frac{\chi_i(p) h(t(p))}{\sqrt p}\lambda_f(p),\qquad
 \sigma(J,h)^2=\int_J h(t)^2\,\frac{dt}t .
\]
For each integer $a\ge1$ with $2a\sup J\le6$ we have
\begin{equation}\label{eq:projprimehigh}
 \mathbb E_K[B R_i(J,h)^{2a}]
  =\langle B\rangle_P(2a-1)!!\,\sigma(J,h)^{2a}+o(1).
\end{equation}
Indeed the indices are $O_{P,B}(X^6)$, and $6\theta<2$.
Thus Petersson again extracts the constant coefficient with
negligible error. This coefficient is $\langle B\rangle_P$
times the corresponding moment of a sum of independent
Sato--Tate variables. Since these have mean zero, variance one
and bounded support, the pairings of $2a$ positions give the
displayed main term. The terms with a higher multiplicity and
the repeated primes in the unrestricted pairing sums cost
$o(1)$, by $\sum_{t(p)\in J}p^{-1}=O(1)$ and
$\sum_{p\ge X^{1/100}}p^{-3/2}=o(1)$.

Now suppose $B\ge0$, $\langle B\rangle_P=1$. Write
$\|F\|_s=(\mathbb E_K[B |F|^s])^{1/s}$, so $\|1\|_s=1+o(1)$
for fixed $s>0$. By the fourth moment estimate the prime part
of $U_i$ has third norm at most
\[
 3^{1/4}\left(\frac{1-10^{-4}}2+\log(3/2)\right)^{1/2}
       +o(1)<1.26+o(1).
\]
Let $h_0(t)=t$, $h_1(t)=t-1/2$. The sum on $\mathcal R_1$ equals
\[
 R_i(I_1,h_1)R_i(I_1,1)
   -\sum_{t(p)\in I_1}\frac{h_1(t(p))}{p}\lambda_f(p)^2 .
\]
Indeed the two orders of each distinct pair together give
$t(p)+t(r)-1$, and the diagonal has been removed.
H\"older's inequality with the two sixth moments bounds the
third norm of the product by
\[
 15^{1/3}\sqrt{\big(\tfrac14\log 2-\tfrac18\big)\log 2}
       +o(1)<0.46+o(1).
\]
Deligne's bound gives an absolute bound for the diagonal of
$4\int_{1/2}^1(t-1/2)\,dt/t+o(1)=2-2\log 2+o(1)<0.62+o(1)$.
The sum on $\mathcal R_2$ equals $R_i(I_0,h_0)R_i(I_2,1)$.
Using the twelfth and fourth moments, its third norm is at most
\[
 (11!!)^{1/12} 3^{1/4}
 \sqrt{\frac{1/4-10^{-4}}2\log(3/2)}
      +o(1)<0.65+o(1).
\]
On $\mathcal R_3$ write $t+u-1=(t-1/4)+(u-3/4)$.
The two resulting products of prime sums have total third norm at most
\[
 15^{1/3}\tfrac12\sqrt{\log2\log(4/3)}+o(1)<0.56+o(1)
\]
by the sixth moments and the bound $1/4$ for each difference.
In particular if $U_i=P_i+D_i^*$ denotes the decomposition into
primes and semiprimes, then
$\|P_i\|_4\le1.26+o(1)$ and $\|D_i^*\|_3\le2.29+o(1)$.
This gives \eqref{eq:projhigh} with room to spare.
\end{proof}

\begin{remark}\label{rem:projlocal}
The estimates for the pure Hecke polynomials can also be localized
at small primes. For example, let $\mathbf S_K$ be a fixed-dimensional
vector of polynomials in the prime coordinates at $p\le Y$ outside
$P$, with $Y=K^{o(1)}$. Suppose every fixed polynomial in this vector
has Hecke indices and absolute coefficient sum $K^{o(1)}$, and that
its joint moments under independent Sato--Tate coordinates converge
to those of a Gaussian vector with law $\gamma_*$. For every fixed
polynomial $G$ we may insert $G(\mathbf S_K)$ in
\eqref{eq:projzero}, \eqref{eq:projsecond} and
\eqref{eq:projprimehigh}, multiplying the main terms by $\int G\,d\gamma_*$.
The indices are still $O(X^6K^{o(1)})$ and the small primes are
disjoint from the supports in \eqref{eq:projectionpolys}, so the
constant coefficients factor. For a fixed nonnegative polynomial $B$
of mean one, the measures
weighted by $B R_i(J,h)^{2a}$ are positive. The moment convergence
just proved gives weak convergence of their images under $\mathbf S_K$
to the corresponding multiple of $\gamma_*$, by determinacy of the
Gaussian moments. The same applies to the weight $B$. Thus
\eqref{eq:projhigh} holds with the measure restricted to any fixed
$\gamma_*$-continuity rectangle of positive mass and divided by its
Gaussian mass. All the even moments used for that estimate have the
same limits under this normalization.
\end{remark}

\section{Positive density for a prescribed pair}\label{sec:plain}
We first prove nonvanishing without any estimates for logarithms.
Take $\theta=3333/10000$. To check that the same length works
in all three applications, note that
\[
 \tfrac13-\theta=\tfrac1{30000},\qquad
 1-3\theta=\tfrac1{10000},\qquad
 2-6\theta=\tfrac1{5000}.
\]
The first margin absorbs the error in the mollified second moment.
The second permits the first moment with a semiprime inserted.
The third permits all the even moments of the prime sums.
These margins also allow factors of $K^{o(1)}$ in Section~\ref{sec:AGauss}.

Take a fixed nonnegative test polynomial $B$ of Sato--Tate mean one at $P$. Use the probability
measure with expectation $\mathbb E_K[B\,\cdot\,]/\mathbb E_K B$.
The denominator tends to one. By Proposition~\ref{prop:V} and
Lemma~\ref{lem:projection} we have
\begin{equation}\label{eq:three}
 \mathbb E(V_1+V_2)^2=4+2/\theta+o(1),\qquad
 \mathbb E[T(V_1+V_2)]=\mathbb E T^2+o(1)=4+2c+o(1).
\end{equation}
Here $T=2+U_1+U_2$. Thus $\|V_1+V_2-T\|_2^2=2/\theta-2c+o(1)$.
The logarithm bounds in \eqref{eq:projvariance} give
$1.025<c<1.027$. Hence $2-\sqrt{2/\theta-2c}>0.012$.
Use the proof of Lemma~\ref{lem:overlap} with a separate
H\"older inequality for each component of the projection. For
an event $E$ of probability $p$ we have
\begin{equation}\label{smallproject}
 \|\mathbf1_E T\|_2
 \le 2\sqrt p+2.52p^{1/4}+4.58p^{1/6}+o(1).
\end{equation}
Here we used the fourth norms of the prime parts and the third
norms of the semiprime parts in Lemma~\ref{lem:projection}.
For $p\le10^{-16}$ this upper bound is less than $0.011$ for
large $K$, since $10^{-16/6}<0.00216$. In contrast, taking
$E=E_a$ as in Lemma~\ref{lem:overlap}, the lower limit of the
left side exceeds $0.012$ for sufficiently small fixed $a$.
This proves the asserted numerical lower bound.
The event $\min(|V_1|,|V_2|)\ge a$ for $a>0$ implies joint
nonvanishing. Consequently
\[
 \liminf_{K\to\infty}
 \mathbb E_K[B\mathbf1_{\{L_1L_2\ne0\}}]\ge10^{-16}\langle B\rangle_P
\]
by homogeneity. A continuous nonnegative test of zero
Sato--Tate mean vanishes identically by full support.
The transfer to ordinary counting is given in
Section~\ref{sec:natural}.

In fact this already yields the same lower bound with each
$|L_i|$ at least $(\log K)^{-3/2-\varepsilon_0}$. Indeed
$\mathbb E_K\mathcal M_i^2\ll_P\log^5(2X)$ by the boundedness of
$T_{i,P}$ and Petersson at $m,n\le X$. The diagonal bound follows
from $|x_m|\ll (m/\varphi(m))\log^2(2X)$ and
$\prod_{p\le X}(1+p/(p-1)^2)\ll\log(2X)$.
On $\{|V_i|\ge a,\ |L_i|<(\log K)^{-3/2-\varepsilon_0}\}$
one has $|\mathcal M_i|\ge2aH(\log K)^{3/2+\varepsilon_0}$.
This event has mass $o(1)$ for fixed $a>0$ by the square bound.
The next sections establish the stronger size assertions.

\section{Joint Gaussian limits for the two short prime sums}\label{sec:AGauss}

In his adaptation of Selberg's method to the untwisted weight
family, Hough \cite[Proposition~3.1 and (18)]{Hough} proves a
Gaussian law for a short prime sum by moments. In their proof
under GRH, Bui, Evans, Lester and Pratt \cite[pp.~2484--2485]{BELP}
reduce a weighted joint distribution problem to rectangles for two
prime sums. They vary the character and fix the forms. Here the
same form varies in both sums. For all sufficiently large $K$,
the primes in these sums lie below those used to detect the variance.
The mixed quadratic form of Section~\ref{sec:moll} requires extra
care because its coefficients can have either sign.

Write $B_0=\log\log K$, $Y=K^{\exp(-B_0^{1/4})}$ and
\[
 a_{i,p}=\frac{\chi_i(p)}{\sqrt p},\qquad
 S_i=\sum_{\substack{p\le Y\\p\nmid Q}}a_{i,p}\lambda_f(p),
 \qquad Z_i=\frac{S_i}{\sqrt{B_0}},\qquad Z=(Z_1,Z_2).
\]
Thus $Z$ records only the short prime sums, while $G_1,G_2$
in Theorem~\ref{thm:joint} use the central logarithms. We retain
$\gamma_2=\gamma\otimes\gamma$ from Section~\ref{intro}.

\begin{lemma}\label{lem:AGauss}
Fix $0<\theta<1/3$, both discriminants, the finite prime set $P$
containing the prime divisors of $q_1q_2$, and a polynomial $B$
nonnegative on $[-2,2]^P$. Let $F$ be one of $1,V_i,V_iV_j$
for $i,j\in\{1,2\}$. Put $v(F)=1$ except that
$v(V_i^2)=1+1/\theta$. For each fixed real polynomial $R$
in two variables we have
\begin{equation}\label{eq:AGlimit}
 \mathbb E_K[B F R(Z)]
   =\langle B\rangle_P v(F)\int R\,d\gamma_2+o(1).
\end{equation}
For each fixed rectangle $\mathcal I=I_1\times I_2$ of intervals,
allowing infinite endpoints, we also have
\begin{equation}\label{eq:AGevent}
 \mathbb E_K[B F\mathbf 1_{\{Z\in\mathcal I\}}]
   =\langle B\rangle_P v(F)\gamma_2(\mathcal I)+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Let $t_p$ be independent variables of law $\mu_{\rm ST}$, and
write $\mathbb E_*$ for expectation in this model. Give $S_i,Z_i$
a superscript $*$ when $\lambda_f(p)$ is replaced by $t_p$.
The covariance of $S_i^*,S_j^*$ is
\[
 \sum_{\substack{p\le Y\\p\nmid Q}}\frac{\chi_i(p)\chi_j(p)}p
 =\begin{cases}
 B_0+O_P(1+B_0^{1/4}),&i=j,\\
 O_{P,D_1,D_2}(1),&i\ne j.
 \end{cases}
\]
This follows by Mertens' theorem and the prime number theorem
with its classical error in fixed arithmetic progressions, since
$\psi=\chi_1\chi_2$ is nonprincipal. For a fixed linear combination
of $S_1^*,S_2^*$, single occurrences of a prime in a moment
vanish and each group of multiplicity $m\ge3$ costs
$O_m(\sum_p p^{-m/2})$ with the linear combination fixed.
Only pairings remain after normalization. Dropping the distinctness
of paired primes changes their normalized contribution by $o(1)$
since $\sum_p p^{-2}<\infty$. Thus the moments of $Z^*$ converge
to those of $\gamma_2$, by comparing coefficients of the linear
combination. For $F=1$ the Petersson formula extracts the
independent expectation up to negligible error since the indices
for a fixed moment of degree $j$ are $O_{P,B}(Y^j)=K^{o(1)}$.

We compare the main terms for the other $F$ with and without
a monomial $S_1^{j_1}S_2^{j_2}$, $j=j_1+j_2$ fixed. The claim
is that insertion multiplies the main term by
$\mathbb E_*[(S_1^*)^{j_1}(S_2^*)^{j_2}]$, up to an additive
$o(1)$ after the normalization in $F$, even before division by
$B_0^{j/2}$. To apply the moment formulas, all Hecke indices
are $O_{P,B}(X^2Y^j)\le K^{2/3-\eta}$ for some fixed $\eta>0$.
Before inserting the monomial, the sum of absolute coefficients
at an index $r$ is $O_\varepsilon(K^\varepsilon/\sqrt r)$ by
the mollifier calculation. This remains true on insertion.
Indeed the monomial has Hecke coefficient sum in absolute value
$\le(2\sum_{p\le Y}p^{-1/2})^j=K^{o(1)}$ and indices $n\le Y^j$.
For each $n$ a resulting index $r=mn/b^2$, $b\mid(m,n)$,
determines $m$ given $b\mid n$, and $m^{-1/2}\le\sqrt{n/r}$.
Hence the summed second moment error is
$O_\varepsilon(K^{-1/3+\varepsilon}XY^{j/2})=o(1)$ for small
enough $\varepsilon$. The first moment error is smaller than
any fixed negative power.

\smallskip\noindent\emph{Local factors.}
Write $\mathcal U_n(t)$ for the Hecke polynomial taking value
$\lambda_f(p^n)$ at $t=\lambda_f(p)$, and
$R_{i,p}(t)=(1-a_{i,p}t+a_{i,p}^2)^{-1}$. In the first moment
the local functional integrates against $R_{i,p}\,d\mu_{\rm ST}$.
In the second moment for $i,j$ its density is
\[
 (1-a_{i,p}a_{j,p})R_{i,p}R_{j,p}.
\]
For $i=j$ this is the functional for the term with $C_{q_i}$.
For the logarithmic term at $p$ replace that functional by
$\mathcal D_{i,p}(\mathcal U_n)=n(n+1)a_{i,p}^n/2$ and replace
$C_{q_i}$ by $-\log p$. These identities follow from the
Hecke generating series and the second moment formulas.
At $p\nmid Q$ put
\[
 d_{i,p}(t)=\frac{2-\chi_i(p)\sqrt p\,t}{p-1}.
\]
The part of the mollifier outside $P$ is
$\sum_{d\in\mathcal S}\prod_{p\mid d}d_{i,p}(\lambda_f(p))$
by inversion of $z_d$. In particular
\[
 1+d_{i,p}=(1-1/p)^{-1}R_{i,p}^{-1}.
\]
With one or two copies, summing both choices at $p$ in each
copy cancels the local density up to a constant, except when
the logarithm itself occurs at $p$.

Fix one term of the expanded monomial. Its distinct primes form
a set $A$ with multiplicities $m_p$, where $\sum m_p=j$.
Write $D_A=\prod_{p\in A}p$, $u_A=\prod_{p\in A}p^{-\lceil m_p/2\rceil}$.
For the term at $p\in A$, the monomial contributes
$\pm p^{-m_p/2}t^{m_p}$. With either choice of $1$ or $d_{i,p}$
in each copy, every local functional above costs
$O_j(p^{-\lceil m_p/2\rceil})$ in absolute value. If $m_p$ is
odd, either some $d_{i,p}$ supplies $O(p^{-1/2})$ or the odd
Hecke indices in $t^{m_p}$ supply this saving. The same bound
applies to the product of the uninserted local term and the
independent moment. At $P$ all factors are bounded for fixed
$B,P$ and play no role in this comparison.

\smallskip\noindent\emph{One twist.}
For the first moment the local value of $d_{i,p}$ is $1/(p-1)$.
In the square moment the ordinary and logarithmic matrices on
$1,d_{i,p}$, respectively, are
\[
 \begin{pmatrix}1&0\\0&1/(p-1)\end{pmatrix},\qquad
 \begin{pmatrix}0&-1/(p-1)\\-1/(p-1)&-1/(p-1)^2\end{pmatrix},
\]
by $t^2=1+\mathcal U_2(t)$. Fix the parts of the mollifier indices
prime to $D_A$. If all these parts are $\le X/D_A$, the
choices at $A$ are unrestricted, so the local cancellation
above gives exact agreement for both comparisons, apart from
a logarithm at a prime in $A$. The remaining case has at least
one outside part in $(X/Y^j,X]$. Put
\[
 H_\partial=H_Q(X)-H_Q(X/Y^j)
   \ll_{Q,j}1+\log Y .
\]
There are at most $2^{2j}$ choices at $A$ per tuple of outside
parts. The first moment comparison error before division by $2H$
is $O(u_AH_\partial)$. For the square without logarithms the
outside indices must coincide, giving $O(u_AH_\partial\log K)$
before division by $4H^2$, including $C_{q_i}$. A logarithm at
$P$ costs $O(u_A H_\partial)$. For a logarithm at
$p\notin A\cup P$ the two outside indices agree away from $p$
and at least one contains $p$. The larger $n$ is in the same
boundary interval. Each of the three possible entries together
with the diagonal terms away from $p$ costs at most
$1/\varphi(n)$. Summing $\log p$ over $p\mid n$ costs at most
$\log X$. Finally, for a logarithm at $p\in A$ bound both full
expressions using coincidence of the outside indices, at a total
cost $O(u_A H\log Y)$ since $\sum_{p\in A}\log p\le j\log Y$.
Since $H\asymp_P\log X$, each normalized comparison error is
\begin{equation}\label{eq:AGerr}
 \ll_{j,B,P,D_1,D_2,\theta} u_A(1+\log Y)/\log X .
\end{equation}

\smallskip\noindent\emph{Two distinct twists.}
For fixed choices $d_i\mid D_A$ in the two mollifiers, the
outside parts have cutoffs $R_i=X/d_i$, both at least one
for large $K$. Write
\[
 M_i^{(A)}(R_i)=
 \sum_{\substack{d\in\mathcal S,\ d\le R_i\\(d,D_A)=1}}
          \prod_{p\mid d}d_{i,p}(t_p).
\]
Over $p\le X$ outside $P\cup A$, let $\rho_{ij}$ be the product of
the local densities $(1-a_{i,p}a_{j,p})R_{i,p}R_{j,p}$
relative to the independent Sato--Tate laws. We have
\[
 \frac{\rho_{12}}{\sqrt{\rho_{11}\rho_{22}}}
  =\prod_{\substack{p\le X\\p\notin P\cup A}}
                 \frac{1-\psi(p)/p}{1-1/p}
  \ll_{P,\psi}\log(2X).
\]
Indeed all factors are at least one, and the bound with $A$
empty follows by Mertens' theorem and convergence of
$\sum_p\psi(p)/p$. By the ordinary diagonal matrices above,
\[
 \mathbb E_*\!\left[\rho_{ii}|M_i^{(A)}(R_i)|^2\right]\le H,\qquad
 \mathbb E_*\!\left[\rho_{ii}
    |M_i^{(A)}(X)-M_i^{(A)}(R_i)|^2\right]\le H_\partial.
\]
Replace $R_1,R_2$ successively by $X$ in the integral of the
product of the two outside polynomials against $\rho_{12}$.
By Cauchy--Schwarz this costs $O(\log(2X)\sqrt{HH_\partial})$
in total. This comparison applies to both the inserted term
and its independent counterpart. With the cutoffs replaced,
the choices at $A$ are unrestricted, so summing the local
terms gives exact agreement. The at most $4^j$ choices, their
local bounds and division by $4H^2$ give a normalized error
\[
 \ll_{j,B,P,D_1,D_2,\theta} u_A\sqrt{(1+\log Y)/\log X}.
\]

Finally the sum of the $u_A$ over the expanded monomial,
with multiplicities, is $O_j((1+B_0)^j)$ by grouping the
positions according to equal primes and using Mertens' theorem.
Since $\log Y/\log X=\theta^{-1}\exp(-B_0^{1/4})$, this makes
the total error tend to zero in both comparisons.
The comparison so far used the actual uninserted main terms.
Divide by $B_0^{j/2}$ first, so that the independent moments
are bounded. The uninserted main terms after normalization are
$\langle B\rangle_P v(F)+o(1)$, which now proves \eqref{eq:AGlimit}.

For \eqref{eq:AGevent} first use the positive measures with densities
$B$ times $1$, $V_i^2$, $(1+V_i)^2$ and $(V_1+V_2)^2$.
Their moments converge by linearity to those of nonnegative
multiples of $\gamma_2$. When the limiting mass is positive
normalize and apply the one-dimensional method of moments to
each linear combination, followed by the Cram\'er--Wold theorem.
Indeed, the second moments give tightness, and the higher even
moments give uniform integrability of each fixed power. Each
subsequential limit therefore has the Gaussian moments in each
linear projection, which determine that projection. Zero limiting
mass is immediate by positivity. Rectangles, including those with
infinite endpoints, have Gaussian-null boundary. Recover the
signed cases from the limits for squares by polarization, using
$2FG=(F+G)^2-F^2-G^2$.
\end{proof}

\subsection{Conditioning the intersection argument}
We need the same identities for the auxiliary polynomial $T$.
Let $\mathcal I$ be a fixed rectangle of positive $\gamma_2$-mass.

Fix a polynomial $B$ in the coordinates at $P$, nonnegative
on $[-2,2]^P$ and satisfying $\langle B\rangle_P=1$.
By \eqref{eq:AGevent} the mass
$m_{\mathcal I,B}=\mathbb E_K[B\mathbf1_{\{Z\in\mathcal I\}}]$
is $\gamma_2(\mathcal I)+o(1)$, hence positive for large $K$.
Use the probability expectation
\[
 \mathbb E_{\mathcal I,B} F
 =\frac{\mathbb E_K[B\mathbf1_{\{Z\in\mathcal I\}}F]}
 {m_{\mathcal I,B}}.
\]

\begin{lemma}\label{lem:cond}
For this fixed polynomial $B$ and rectangle $\mathcal I$, the
conclusions of Lemma~\ref{lem:projection} with $\langle B\rangle_P=1$
hold under $\mathbb E_{\mathcal I,B}$ in place of
$\mathbb E_K[B\,\cdot\,]$.
\end{lemma}

\begin{proof}
For $U_i,U_iU_j$ and the even moments in \eqref{eq:projprimehigh}
the polynomial moment comparison is exactly that of
Remark~\ref{rem:projlocal}. Indeed $Y<X^{1/100}$ eventually,
and $X^6Y^j<K^{2-\eta}$ for fixed $j$ and some $\eta>0$.
The third norm bound follows under the conditional measure by
the same argument. We verify the remaining polynomial comparison,
for $V_i U_k$.

Insert $S_1^{j_1}S_2^{j_2}$ and keep $j,A,D_A,u_A$ as in
Lemma~\ref{lem:AGauss}. Fix an index $n$ in \eqref{eq:projectionpolys}.
The Hecke first moment applies with an arbitrary power saving,
since the largest index is $O_{B,P}(X^3Y^j)<K^{1-\eta'}$
for a fixed $\eta'>0$. All coefficient sums grow at most
polynomially. The primes of $n$ are disjoint from $A$ and $P$.
At each $p\mid n$, whether the mollifier contains $d_{i,p}$ or
the constant $1$, the local first moment after insertion of $t_p$
is $O(1/\sqrt p)$, by $a_{i,p}=O(1/\sqrt p)$ and
$\|d_{i,p}\|_\infty\ll p^{-1/2}$. Fix the part $b\mid n$
of the squarefree mollifier index. The corresponding product
therefore costs $O(n^{-1/2})$.

The remaining cutoff is $X/b$. When $b>X$ there is no contribution.
For the other $b$, apply the first-moment comparison in
Lemma~\ref{lem:AGauss} with that cutoff and with primes dividing
$n$ removed. Unrestricted choices at $A$ give exact cancellation.
The boundary sum is bounded by
\[
 H_Q(X/b)-H_Q(X/(bY^j))\ll_{P,j}1+\log Y ,
\]
also when $X/(bY^j)<1$, by \eqref{eq:MH}.
There are at most four choices for $b$. Thus the error for
the fixed term and index after division by $2H$ is
$O(u_A(1+\log Y)/(H\sqrt n))$.
The coefficients in $U_k$ are $O(n^{-1/2})$ and the sum of $1/n$
on its support is bounded. Summing over the monomials as in
Lemma~\ref{lem:AGauss} gives $o(1)$.
This proves the moment comparison for $V_i U_k$.
To pass to rectangles for all signed products use the
positive squares of $1,U_i,V_i$ and their pairwise sums,
as in \eqref{eq:AGevent}. Dividing by the normalizing mass
proves the lemma.
\end{proof}

The local tests in both lemmas may also be taken continuous and
nonnegative. Approximate $\sqrt B$ uniformly by real polynomials
and square them. For rectangle integrals the error is bounded by
the uniform test error times the unweighted absolute moment.
These moments are bounded by Proposition~\ref{prop:V},
Lemma~\ref{lem:projection} and Cauchy--Schwarz, including for the
signed products. For polynomial moments in $Z$ use the same
inequality with the square of the inserted polynomial and the
positive square weights of Lemma~\ref{lem:AGauss}.
When conditioning, normalize each test to have mean one and
use the strictly positive limiting mass of the rectangle.
For a test of mean zero both unnormalized formulas are trivial by
full support.

Return to $\theta=3333/10000$ as in Section~\ref{sec:plain}.
By Lemmas~\ref{lem:AGauss} and~\ref{lem:cond},
\eqref{eq:three} holds inside $\mathcal I$, as do the
other hypotheses of Lemma~\ref{lem:overlap}. The same fourth
and third norm bounds used in \eqref{smallproject} hold by
Remark~\ref{rem:projlocal}, so the improved numerical bound applies.
Returning to
the unnormalized measure by multiplying by $m_{\mathcal I,B}$
and then rescaling $B$, we conclude for every fixed nonnegative
polynomial $B$ (trivially also for $B=0$) that
\begin{equation}\label{eq:AGjoint}
 \lim_{a\downarrow0}\liminf_{K\to\infty}
 \mathbb E_K[B\mathbf1_{\{Z\in\mathcal I,\ \min(|V_1|,|V_2|)\ge a\}}]
 \ \ge\ 10^{-16}\langle B\rangle_P\gamma_2(\mathcal I).
\end{equation}

\section{Comparison with both central logarithms}\label{sec:logA}

For each $i$ we show that for fixed $\xi,a>0$,
\begin{align}
 \mathbb E_K\mathbf1_{\{G_i>Z_i+\xi\}}&=o(1),\label{eq:loghi}\\
 \mathbb E_K\mathbf1_{\{G_i<Z_i-\xi,\ |V_i|\ge a\}}&=o(1).
 \label{eq:loglo}
\end{align}
We give the proof to track how the comparison interacts with
the small positive proportion. We use the smoothing argument of
Section~\ref{sec:mollifier}.

\subsection{An upper bound outside a small exceptional set}
For quadratic twists of an elliptic curve, Radziwi\l\l{} and
Soundararajan \cite[\S4, (11)--(12)]{RS1} control the upper tail
by inserting a truncated exponential of the negative prime sum
in the first moment. We use a binomial polynomial for this step
and evaluate the resulting average by \eqref{eq:first}.

Put $J=2\lceil B_0^2\rceil$ and $F_J(s)=(1+s/J)^J$. For all real $s$,
\begin{equation}\label{eq:F}
 0\le F_J(s)\le e^s+e^{-2J-s},\qquad
 F_J(s)^2\le e^{2s}+e^{-4J-2s}.
\end{equation}
For $s\ge-J$ use $1+s/J\le e^{s/J}$. For $s<-J$ use
$(v-1)e^{-v}\le e^{-2}$ for $v=-s/J>1$.
The first moment \eqref{eq:first} evaluates
$\mathbb E_K[L_i F_J(-S_i)]$ as twice the expectation of
$F_J(-S_i^*)$ under the product of the laws $R_{i,p}d\mu_{\rm ST}$
for $p\le Y$, $p\notin P$, up to $O(K^{-1})$.
Indeed $Y^J=K^{o(1)}$, and the sum of absolute coefficients in
the Hecke expansion is at most
$(1+2\sum_{p\le Y}p^{-1/2}/J)^J=K^{o(1)}$ by the Hecke recurrence.
Taylor expansion, using the mean zero and variance one of $t$, gives
\[
 \int e^{-a_{i,p}t}R_{i,p}(t)d\mu_{\rm ST}(t)
  =1-\frac1{2p}+O(p^{-3/2}),\qquad
 \int e^{a_{i,p}t}R_{i,p}(t)d\mu_{\rm ST}(t)=1+O(1/p).
\]
Mertens' theorem and \eqref{eq:F} give
$\mathbb E_K[L_i F_J(-S_i)]\ll_P\exp(-B_0/2+O_P(B_0^{1/4}))$.
Here $L_i\ge0$ by the Kohnen--Zagier formula
\cite[Theorem~1]{KZ}, valid for the chosen sign at level one.
Off a set of mass $o(1)$, $|S_i|\le B_0^{2/3}$ by its second
moment. On this range $\log F_J(\pm S_i)=\pm S_i+O(S_i^2/J)
=\pm S_i+o(1)$. Markov's inequality gives \eqref{eq:loghi}.

\subsection{The mollifier on most forms}
Let $0<\kappa<1/2$. Take a real $w\in C_c^\infty(\mathbb R)$,
$0\le w\le1$, equal to one on $[0,1-\kappa]$ and vanishing
for $t\ge1$. In \eqref{eq:localinv} multiply the term indexed
by $d$ by $w(\log d/\log X)$ and denote the resulting quantities by
$M_{i,w},\mathcal M_{i,w},V_{i,w}$. We have
\begin{equation}\label{eq:smoothA}
 \mathbb E_K[(V_i-V_{i,w})^2]\ll_{P,\theta,D_i}\kappa+o(1)
\end{equation}
with implied constant independent of $\kappa$.
Indeed inversion gives $|x_m[w]|\le|x_m|$ since the terms for
a fixed $m$ in the original inversion all have the sign of $\mu(m)$.
The same holds for the difference. The summed error estimate
of Proposition~\ref{prop:V} thus applies. In \eqref{eq:ordinary}
the difference is supported on $X^{1-\kappa}<d\le X$,
where the sum of $1/\varphi(d)$ is $\kappa H+O_P(1)$.
A logarithm away from $P$ forces a larger index $n$ there,
and its matrix entry with all other diagonal factors has
absolute value at most $1/\varphi(n)$. Sum $\log p$ over $p\mid n$
at cost $\log X$. Thus before division by $4H^2$ the main term
is $O_P((|C_{q_i}|+1+\log X)(\kappa H+O_P(1)))$,
proving \eqref{eq:smoothA}.

We next show, outside a set of harmonic mass $o(1)$ for fixed $w$,
\begin{equation}\label{eq:typA}
 |\mathcal M_{i,w}|\le(\log K)^{3/2}\exp(-S_i+o(\sqrt{B_0})).
\end{equation}
First apply Petersson to transfer $M_{i,w}^2F_J(S_i)^2$
to independent Sato--Tate coordinates with error $o(1)$.
The indices are at most $X^2Y^{2J}\le K^{2-\eta}$, and the
sum of absolute coefficients is bounded by
\[
 \left(\sum_{m\in\mathcal S}|x_m|\tau(m)m^{-1/2}\right)^2
 \left(1+2\sum_{p\le Y}p^{-1/2}/J\right)^{2J}=K^{O(1)}.
\]
Here the Hecke multiplication law has nonnegative structure
constants and is satisfied also by $\lambda(n)=\tau(n)$.
In the independent model Fourier inversion, with normalization
absorbed in $\widehat w$, gives
\[
 M_{i,w}^*=\int_{\mathbb R}\widehat w(u)
  \prod_{\substack{p\le X\\p\notin P}}
      (1+e^{iu\log p/\log X}d_{i,p}(t_p))\,du.
\]
Indeed the integral removes every index $d>X$ upon expansion.
For $|z|=1$ and $h=0,2,-2$ the local integral satisfies
\[
 \int e^{h a_{i,p}t}|1+z d_{i,p}(t)|^2\,d\mu_{\rm ST}(t)
 =1+\frac{1+h^2/2+(4-2h)\Re z}{p}+O(p^{-3/2}).
\]
This follows by multiplication through order $1/p$.
The coefficient is $3$ for $h=2$ and at most $5,11$ for $h=0,-2$,
respectively. Apply Cauchy--Schwarz in $|\widehat w(u)|\,du$,
use \eqref{eq:F} and multiply the local bounds. We get
\begin{align*}
 \mathbb E_K[M_{i,w}^2F_J(S_i)^2]
 &\ll_w(\log Y)^3(\log X/\log Y)^5+e^{-4J}(\log X)^{11}+o(1)\\
 &\ll_w(\log K)^3\exp(2B_0^{1/4}).
\end{align*}
Consequently $|M_{i,w}F_J(S_i)|\le(\log K)^{3/2}\exp(B_0^{1/3})$
off a set of mass $o(1)$. The bound for $\log F_J(S_i)$ above
and the bounded factor $T_{i,P}$ prove \eqref{eq:typA}.

If $G_i<Z_i-\xi$, then $|L_i|\le\exp(-B_0/2+S_i-\xi\sqrt{B_0})$.
By \eqref{eq:typA} and $H\asymp_P\log K$, we have $|V_{i,w}|=o(1)$
on this event outside a set of mass $o(1)$. For fixed $a>0$,
\eqref{eq:smoothA} therefore bounds the upper limit of the
mass in \eqref{eq:loglo} by $O(\kappa/a^2)$. We have taken
$K\to\infty$ for each fixed smoothing. With $a,\xi$ still fixed,
let $\kappa$ decrease to zero to prove \eqref{eq:loglo}.

\subsection{The harmonic lower bound}
For nonempty $\mathcal I$ take a bounded open rectangle
$\mathcal J$ of positive Gaussian mass with closure inside
$\mathcal I$. Choose $\xi>0$ smaller than the gap to each
finite boundary face of $\mathcal I$, with arbitrary $\xi>0$
for the full plane. For fixed $a>0$ the event on the left of
\eqref{eq:AGjoint} with $\mathcal J$ implies
$(G_1,G_2)\in\mathcal I$ except on a set of mass $o(1)$,
by \eqref{eq:loghi}--\eqref{eq:loglo} for each twist.
The fixed polynomial $B$ is bounded. Take the lower limit in $K$,
then let $a\downarrow0$ and exhaust $\mathcal I$ by such rectangles.
This gives the harmonic version of \eqref{eq:window}. The empty
rectangle is immediate. Any fixed test set $P_0$ is allowed by
enlarging it to $P$ containing the conductor primes. A continuous
nonnegative test is a uniform limit of squares of polynomials
by approximating its square root. Hold each approximant fixed
while taking the lower limit. The uniform error is multiplied by
at most $\mathbb E_K1=1+o(1)$ on the left and by at most one
on the right. This proves the assertion for all the stated tests.

\begin{proof}[Completion of Theorems~\ref{thm:pair} and~\ref{thm:joint}]
Fix the continuous nonnegative test $B$ on $P_0$. For each
finite $P\supseteq P_0$ containing the conductor primes apply
the harmonic version of \eqref{eq:window} afresh, now with the
continuous test $BW_P$. Its integral on the right is
$\langle BW_{P_0}\rangle_{P_0}$ by the mean-one identity for
each new prime. The event on the left depends only on the
central values, independently of the choice of $P$.
Replacing $W_P$ by $W$ costs at most
\[
 \|B\|_\infty(\mathbb E_K1)^{1/2}
       \mathbb E_K[(W-W_P)^2]^{1/2}.
\]
By Lemma~\ref{lem:Mlocalize} the upper limit of this error
tends to zero as $P$ exhausts all primes. Since
$\omega_f W(f)=12/(K-1)$ and $12d_K/(K-1)\to1$, this proves
\eqref{eq:window} for uniform counting. The identical argument
with the event omitted proves the asserted full-family limit.
For the nonvanishing event alone, the transfer applies directly to
the bound in Section~\ref{sec:plain} without using central logarithms.

For the size comparison in the introduction, if $|L_i|\ge u>0$
is required with $u$ fixed, then
$G_i\ge\sqrt{B_0}/2+(\log u)/\sqrt{B_0}$ with a right side
tending to infinity.
By \eqref{eq:loghi} and $\mathbb E_K Z_i^2=O(1)$ its harmonic
mass tends to zero. Cauchy--Schwarz with the bounded second moment
of $W$ gives the same conclusion in uniform probability.
Finally take $B=1$ and $\mathcal I=(-A,A)^2$, $A>0$. For fixed
$A$ both values on this event strictly exceed
$(\log K)^{-1/2}\exp(-A\sqrt{B_0})$ in absolute value. This
eventually implies the threshold with any $h(K)\to\infty$ in
place of $A$. Take the lower limit in $K$ and then let $A\to\infty$.
In particular $h(K)=\varepsilon_0\sqrt{B_0}$ proves the size
assertion of Theorem~\ref{thm:pair} in both measures.
\end{proof}

\section{Gaussian intervals for one varying twist}\label{sec:onegauss}
For a single admissible twist write $B=\log\log K$ in this section.
\[
 Z_f=\frac{\log |L_f|+B/2}{\sqrt B},\qquad
 \rho_\delta=\frac{1-2\delta}{4+\delta},\qquad
 \Phi(x)=\frac{1}{\sqrt{2\pi}}\int_{-\infty}^x e^{-v^2/2}\,dv ,
\]
with $Z_f=-\infty$ at a zero.
For a finite set $P$ let $\nu_P$ be the limiting law of the
coordinates at $P$ in the counting measure under consideration.
Thus $\nu_P(G)=\langle G\rangle_P$ in harmonic counting and
$\nu_P(G)=\langle G W_P\rangle_P$ in natural counting.

\begin{theorem}\label{thm:gaussian}
Let $0\le\delta<1/2$, $q\le C'_0 K^\delta$ and $(-1)^\ell D>0$.
Write $\mathbb E$ for either normalized counting measure.
For fixed real $a<b$ and any fixed nonnegative continuous $G$ on
$[-2,2]^P$, one has, uniformly in the indicated twists,
\begin{align}
 \liminf_{K\to\infty}
 \mathbb E[G(\mathbf t_f)\mathbf 1_{\{a<Z_f<b\}}]
 &\ge \rho_\delta\,\nu_P(G)\big(\Phi(b)-\Phi(a)\big),
 \label{eq:gausslow}\\
 \limsup_{K\to\infty}
 \mathbb E[G(\mathbf t_f)\mathbf 1_{\{Z_f\ge a\}}]
 &\le \nu_P(G)\big(1-\Phi(a)\big).
 \label{eq:gaussup}
\end{align}
In particular, if $h(K)\to\infty$ arbitrarily slowly, then
\begin{equation}\label{eq:sharpersize}
 \liminf_{K\to\infty}
 \mathbb E\!\left[G(\mathbf t_f)
 \mathbf 1_{\{|L_f|\ge(\log K)^{-1/2}\exp(-h(K)\sqrt B)\}}\right]
 \ge \rho_\delta\,\nu_P(G).
\end{equation}
This includes the threshold $(\log K)^{-1/2-\epsilon_0}$ for
every fixed $\epsilon_0>0$.
\end{theorem}

\begin{proof}
We detail the uniformity needed to use the one-variable part of
Section~\ref{sec:AGauss}. Use Section~\ref{sec:mollifier} with
$P$ fixed, $Q=\operatorname{rad}(q\prod_{p\in P}p)$ and
$\theta<(1-2\delta)/3$ positive and fixed. Write
\[
 Y=K^{\exp(-B^{1/4})},\quad
 S=\sum_{\substack{p\le Y\\p\nmid Q}}\frac{\chi(p)}{\sqrt p}\lambda_f(p),
 \quad U=S/\sqrt B,\quad V=\mathcal M L_f/(2H),\quad
 v_K=1+\frac{\log(Kq)}{\log X}.
\]
For every polynomial $G$ at $P$ and fixed $j\ge0$ we have
\begin{equation}\label{gaussunif}
 \mathbb E_K[G U^j V^b]=\langle G\rangle_P\gamma_j
   \begin{cases}1&b=0,1,\\ v_K&b=2\end{cases}+o(1)
\end{equation}
where $\gamma_j$ is the standard Gaussian moment.
Indeed $\sum_{p\mid Q}1/p=O_P(\log(2+B))$ by splitting at $\log(3Q)$,
so the independent variance is $B+O_P(B^{1/4}+\log(2+B))$ and the pairing
argument is unchanged. Inserting $S^j$ costs $K^{o(1)}$ on the
coefficients as in the proof of Lemma~\ref{lem:AGauss}. Thus
\eqref{eq:agg} gives a summed error
$O_\eps(K^{-1/3+\eps}q^{2/3}XY^{j/2})=o(1)$. Both range
conditions hold with a strict power margin. The first moment follows
from \eqref{eq:first}.
For the comparison of main terms all primes in a monomial are
outside $Q$, so the two local matrices in the one-twist calculation
of Lemma~\ref{lem:AGauss} are unchanged. The ordinary square carries
a factor $c_q\le1$ and $C_q\ll\log K$.
Replace the two estimates for the boundary and the denominator there by
\[
 H_\partial\ll_{P,j} 1+\log Y+(1+B)^2,\qquad
 H\gg_{P,\theta}\log X/(1+B)
\]
from \eqref{eq:MH}. A prime dividing $q$ outside $P$ makes no
contribution to a logarithmic term, since neither the mollifier
nor the monomial uses it. Thus the error in \eqref{eq:AGerr} is at most
$O_{G,P,j,\theta}(u_A(1+B)^4(1+\log Y)/\log X)$.
It is still summable with total $o(1)$, even before division by
$B^{j/2}$. The remaining factors give \eqref{gaussunif} by
\eqref{eq:Mone} and \eqref{eq:Mtwo}.

Use the upper comparison in Section~\ref{sec:logA} with this $S$.
Deleting the conductor primes from the product for
$\mathbb E_K[L_f F_J(-S)]$ costs at most $\exp(O_P(\log(2+B)))$.
The proof gives $Z_f\le U+\xi$ outside harmonic mass $o(1)$ for every
fixed $\xi>0$. For the reverse comparison take the smoothing
of \eqref{eq:bsmoothing}. With the present $Y$, the proof of
Lemma~\ref{lem:btypical} bounds
$\mathbb E_K[M_w^2 F_J(S)^2]$ by
$O_w((\log K)^3\exp(2B^{1/4}))$, using $J=2\lceil B^2\rceil$.
Thus off a set of mass $o(1)$,
$|\mathcal M_w|\le(\log K)^{3/2}\exp(-S+o(\sqrt B))$.
On $Z_f<U-\xi$ this gives
$|\mathcal M_w L_f|/(2H)\ll_{P,\theta}(1+B)
\exp(-\xi\sqrt B+o(\sqrt B))$. Cauchy--Schwarz on the exceptional
set and then \eqref{eq:bsmoothing} with $\kappa\downarrow0$ give
$\mathbb E_K[|V|\mathbf1_{\{Z_f<U-\xi\}}]=o(1)$.

Along any subsequence on which $v_K$ converges, the positive squares
argument following \eqref{eq:AGlimit} gives \eqref{gaussunif}
also for the indicator of an interval in place of $U^j$, with
its Gaussian measure in place of $\gamma_j$. This suffices since
$v_K$ stays bounded. For a nonnegative polynomial $G$, the upper
tail follows by using $[a-\xi,\infty)$ and letting $\xi\downarrow0$.
On $I=(a+\xi,b-\xi)$ with $0<2\xi<b-a$, the two comparisons give
\[
 \mathbb E_K[G\mathbf1_{\{U\in I,\ a<Z_f<b\}} V]
  =\langle G\rangle_P\gamma(I)+o(1).
\]
Apply Cauchy--Schwarz using the restricted second moment.
The lower bound is $\langle G\rangle_P\gamma(I)/v_K+o(1)$ for
positive mean, and trivial otherwise. Let $\xi\downarrow0$ and
$\theta\uparrow(1-2\delta)/3$. Approximation and
Section~\ref{sec:natural} give the stated tests and measures.
Finally exhaust the real line by bounded intervals to obtain
\eqref{eq:sharpersize}.
\end{proof}

\clearpage\part{Lists of twists and orders of vanishing}
\section{A fixed list and the span on an intersection}\label{fixedlists}
\begin{theorem}\label{fixedunion}
For any $t$ distinct fixed fundamental discriminants of the same sign,
through admissible weights, let $N_t$ count the twists with
$|L_i|\ge b_h(K)$. In both measures
\[
 \liminf_{K\to\infty}\mathbb P_K(N_t\ge1)\ge\frac{t}{t+3}.
\]
For an arbitrary fixed infinite list of distinct discriminants of one
sign and any $t(K)\to\infty$, the probability of at least $s$ successes
among the first $t(K)$ tends to one for each fixed $s$.
\end{theorem}
\begin{proof}
Use a common fixed $P$ containing all conductor primes, enlarged
to include any test primes. For a nonnegative polynomial test $B$
of mean one, Proposition~\ref{prop:V} applied to every pair gives
first and second harmonic moments $t+o(1)$ and
$t^2+t/\theta+o(1)$ for $\sum_i V_i$ against $B$. The part of
the first moment on $N_t=0$ is $o(1)$ by the argument after
\eqref{eq:Mlocal}, applied to each summand in absolute value.
Cauchy--Schwarz followed by $\theta\uparrow1/3$ gives the result.
For $t=1$ use Theorem~\ref{thm:density} with the improved threshold.
The test can be removed or used as in Section~\ref{sec:natural}.
For the second assertion consider the first $sJ$ entries with
$J$ fixed. If fewer than $s$ successes occur, at least one of the
$s$ disjoint consecutive blocks of size $J$ has no success.
The upper limit is at most $3s/(J+3)$. Now let $J$ grow.
\end{proof}
\begin{theorem}\label{thm:Bsimul}
For two fixed twists as in Theorem~\ref{thm:pair}, restrict to
the forms with $\min(L_i,L_j)\ge b_h(K)$. For every fixed
$0<\alpha<1/3$ and $X=K^\alpha$, the vectors
$(\lambda_f(p))_{X<p\le2X}$ on these forms span a space of
dimension at least $(1-o(1))(\pi(2X)-\pi(X))$.
In particular this argument alone gives
$\gg_{i,j,\varepsilon}K^{1/3-\varepsilon}$ such forms for
each fixed $\varepsilon>0$. Theorem~\ref{thm:joint}
gives the stronger count of order $K$ by exhausting the plane.
\end{theorem}
\begin{proof}
Since $4q_iq_jX^2\le K^{3/4}$ for large $K$, the mixed
estimate \eqref{eq:mixed} of Section~\ref{sec:lists} applies
throughout. Write $\psi=\chi_i\chi_j$, $L_\psi=L(1,\psi)$ and
$R=\pi(2X)-\pi(X)$. Let $v_f$ denote the displayed vector as
a column and put
\[
 M=\frac1{4L_\psi}\mathbb E_K[v_f v_f^t L_i(f)L_j(f)] .
\]
For distinct primes $p,p'$ in the interval apply \eqref{eq:mixed}
with $r=pp'$. On the diagonal use $\lambda_f(p)^2=1+\lambda_f(p^2)$.
Thus $M=I_R+E$ with
\[
 \max_{p,p'}|E_{pp'}|\ll_{i,j,\xi} X^{-1}+K^{-1/2+\xi}X
\]
for every $\xi>0$. Since $R\ll X$, choosing $2\xi<1-3\alpha$
gives $\|E\|_{\rm F}=o(\sqrt R)$.

Let $\Pi$ be the orthogonal projection onto the complement of the
span in the theorem, of rank $h_0$. Only the forms failing the threshold
contribute to $\operatorname{tr}(\Pi M)$. For these,
$|L_iL_j|\le b_h(K)(|L_i|+|L_j|)$, and Deligne's bound gives
$\|\Pi v_f\|^2\le4R$. By Cauchy--Schwarz and \eqref{eq:second}
at $r=1$,
\[
 |\operatorname{tr}(\Pi M)|
 \ll_{i,j} R b_h(K) \sqrt{\log K}=o(R).
\]
It follows that $h_0\le o(R)+\sqrt{h_0}\,\|E\|_{\rm F}=o(R)$.
This proves the dimension assertion. The counting bound follows by
choosing $\max(0,1/3-\varepsilon)<\alpha<1/3$ and using the prime number
theorem.
\end{proof}

\section{Unequal conductors and growing lists}\label{sec:lists}

Let $L_i,\chi_i,q_i$ now refer to a list of distinct admissible
twists and put $b_K=b_h(K)$. Thus $L_i\ge0$.
\begin{theorem}\label{thm:lists}
Fix $0<\delta<1/2$ and $C_0'>0$. For each $K$ choose any $t=t(K)\to\infty$
distinct fundamental discriminants of the admissible sign with
$q_i\le C_0' K^\delta$. Put $N_t(f)=\#\{i:L_i(f)\ge b_K\}$. For
either counting measure, and $0<\alpha<1$,
\[
 \limsup_{K\to\infty}\Pr(N_t\le\alpha t)
 \le \min\left(1,\frac{4(1+\delta)}{1-2\delta}
                     \frac{\alpha}{1-\alpha}\right).
\]
In particular, for every choice $s(K)=o(t)$ of positive integers,
$\Pr(N_t\ge s(K))\to1$.
\end{theorem}

We discard a vanishing fraction of pairs. The proof uses no lower
bound for a possibly exceptional real Dirichlet value.
\subsection{A mixed moment in the product of the conductors}\label{sec:productperiod}

When $r=1$, the leading term agrees in the common range with
that of Lau and Tsang \cite[Theorem~2]{LT}, as in
Section~\ref{sec:Amixed}.
For the list argument we need the Hecke insertion with a range
controlled by the product of the two conductors.
Let $\psi=\chi_1\chi_2$. For $q_1q_2r\le K^{1-\eta}$ we claim
\begin{equation}\label{eq:mixed}
 \mathbb E_K[\lambda_f(r)L_1 L_2]
 =4L(1,\psi)\frac{(\chi_1*\chi_2)(r)}{\sqrt r}
  +O_{\eta,\eps}\big(K^{-1/2+\eps}\sqrt{q_1q_2r}\big),
\end{equation}
where $*$ denotes Dirichlet convolution.
Order the distinct conductors as $q_1>q_2$.
Apply \eqref{eq:afe} twice and the Hecke relation to the
first variable, as in Section~\ref{sec:commonperiod}. Write
$r=uv$. On the diagonal the inner sum is
\[
 \sum_{m\ge1}\frac{\psi(m)}m \mathcal V_{q_1}(um)\mathcal V_{q_2}(vm)
 =L(1,\psi)+O\big((q_2u+q_1v)/K\big).
\]
Here the weights are those of Section~\ref{sec:PoissonB}.
Partial sums of $\psi$ are bounded by $q_1q_2$. The integral of
the absolute derivative of $(\mathcal V_{q_1}(ux)\mathcal V_{q_2}(vx)-1)/x$ is
$O((u/q_1+v/q_2)/K)$ by splitting at
$K\min(q_1/u,q_2/v)$. With the prefactor $4\chi_1(u)\chi_2(v)/\sqrt r$
and the divisor sum, this gives the stated main term and an
admissible error since $q_1/q_2\le K$.

Use periods $cq_1,cq_2$ separately in the two Poisson sums. The zero
frequency forces $c=q_2$ and $q_1\mid c$ as in Section~\ref{sec:commonperiod},
so it is absent. For frequencies $(a,b)$ the complete coefficient is
\[
 \frac1c\sum_{h\bmod c}^*
 G_{c,1}(q_1vh+a)G_{c,2}(q_2\bar h+b),\qquad
 G_{c,i}(s)=\mathbf 1_{c\mid s}
        \frac{\tau(\chi_i)}{q_i}\chi_i(s/c),
\]
with zero understood if $c\nmid s$. Set $Z=q_1q_2v$,
$g_i=(c,q_i)$. The necessary conditions and bound are
\[
 c\mid Z-ab,\qquad g_1\mid a,\quad g_2\mid b,\qquad
 |\text{coefficient}|\le\frac{g_2}{c\sqrt{q_1q_2}},
\]
since the second congruence leaves at most $g_2$ classes for $h$.

We check the oscillatory integral for the two different periods.
Use the dyadic truncation of Section~\ref{sec:nonzero} with
$0<\xi<\min(\eta/10,1/20)$ and the two separate scales
$Kq_1,Kq_2$. On the retained boxes
$M\le K^{1+\xi}q_1$, $N\le K^{1+\xi}q_2$ and
$C=4\pi\sqrt{vMN}/c\gg K$. In particular
\[
 C\ll K^{1+\xi}\sqrt Z,\qquad
 \min\{M/(cq_1),N/(cq_2)\}\gg K^{1-\xi}c/Z.
\]
For the first spacing use $MN\gg K^2c^2/v$ and the upper bound
on $N$, and for the second use the upper bound on $M$.
These estimates are independent of the ratio of the conductors.

The phase \eqref{eq:phase} now has
$A=2\pi aM/(cq_1)$ and $B'=2\pi bN/(cq_2)$ in place of $A,B$.
Since each spacing is $\gg K^{\eta-\xi}$, the integrations by
parts in Section~\ref{sec:nonzero} leave $AB'>0$ and
$|A|\asymp|B'|\ll C$, up to arbitrary power savings.
Write $U_*=\sqrt{AB'}$, $\sigma_*=\operatorname{sgn}(a)$.
As in Lemma~\ref{lem:saddle}, the quadratic integral in $z$
leaves a smooth function of $w$ with every fixed derivative
$O(U_*^{-1/2})$. The angular cutoff retains only
$C\cos t\asymp K$. Indeed $C\ll K^{3/2-\eta/2+\xi}$, so the
discarded part saves arbitrary powers by integration by parts.
The Fourier transform in $w$ costs
$O_j(U_*^{-1/2}(1+|s|)^{-j})$ at $s=C\sin t-2\sigma_*U_*$.
On $|s|\le K^\xi$ we therefore need
\[
 \Delta^2=C^2-4AB'=\frac{16\pi^2 MN}{c^2q_1q_2}(Z-ab)
 =(C\cos t)^2+O(CK^\xi+K^{2\xi})\asymp K^2.
\]
Thus $0<ab<Z$. Since $dt/ds\ll 1/K$ and
$U_*/\Delta=\tfrac12\sqrt{ab/(Z-ab)}$, integration in $s$
gives the absolute bound per box
\[
 \ll\frac{\sqrt{MN}}{K\sqrt{U_*}}
 \ll\frac{c\sqrt{q_1q_2}}{K^{1/2}(ab(Z-ab))^{1/4}} .
\]
The remaining $s$-tail is negligible by taking $j$ large,
since $O(\log^2 K)$ boxes and polynomially many frequencies and
moduli remain.
Fix $g_1,g_2$, put $T=Z/(g_1g_2)$, $n=ab/(g_1g_2)$.
For each $n$ the pairs and moduli number at most
$2\tau(n)\tau(Z-g_1g_2n)$. After multiplying by the complete
coefficient, the sum apart from divisor bounds and $K^{-1/2}$
is at most
\[
 \sqrt{g_2/g_1}\sum_{1\le n<T}(n(T-n))^{-1/4}
 \ll \sqrt{g_2/g_1}\sqrt T=\frac{\sqrt Z}{g_1}.
\]
The sum is empty if $T=1$. Summing the divisors $g_i$, the boxes and
the factorizations $uv=r$ with prefactor $4\chi_1(u)/\sqrt u$ proves
\eqref{eq:mixed}.

\subsection{Controlling the ratios of Dirichlet values}
Write $U=\log X=\theta\log K$ where $0<\theta<1/4-\delta/2$ is fixed.
Say a pair with $i\ne j$ is exceptional if the primitive character $\psi^*$ inducing
$\psi$ has an $L$-zero in $|s-1|\le R/U$,
where $R=\sqrt{\log t}$. Thus $R\to\infty$ and $R/U\to0$.
The log-free density estimate of Thorner and Zaman
\cite[Theorem~1.2 with $n=1$]{TZ} gives
\[
 \sum_{\substack{\chi^*\ {\rm primitive}\\{\rm cond}(\chi^*)\le K}}
 N(1-2R/U,1,\chi^*)\ll \exp(O_\theta(R)).
\]
Here $N(\beta,T,\chi^*)$ counts nontrivial zeros of real part
$>\beta$ and absolute ordinate at most $T$. The conductor cutoff
is valid since $q_iq_j\le (C_0')^2 K^{2\delta}<K$ eventually. For an analytic conductor cutoff
one may use a constant multiple of $K$ in the density estimate. For each fixed $i$ the
map $j\mapsto(\chi_i\chi_j)^*$ is injective by uniqueness of the
primitive inducing character. Hence the number of ordered
exceptional pairs is $O(t\exp(O_\theta(R)))=o(t^2)$.

For any other pair, uniformly for $z,w$ in compact subsets of
$\Re z=\Re w=1$, we claim
\begin{equation}\label{eq:ratio}
 \mathcal R(z,w)=
 \frac{L(1,\psi)L(1+(z+w)/U,\psi)}
      {L(1+z/U,\psi)L(1+w/U,\psi)}=1+o(1).
\end{equation}
To prove it let $\beta=1+R/U$. The Hadamard product of the
completed primitive Dirichlet function gives
\[
 \sum_\rho \Re\frac1{\beta-\rho}\ll
 \log(3K)+\frac U R\ll_\theta U,\qquad
 \sum_\rho\frac1{|\beta-\rho|^2}\ll_\theta \frac{U^2}R .
\]
The first estimate follows by logarithmic differentiation, with
the conductor and gamma terms $O(\log(3K))$ and
$|L'/L(\beta,\psi^*)|\le-\zeta'/\zeta(\beta)$.
For the real primitive character the completed function is
symmetric up to sign around $1/2$, so in the product centered there
the paired factors have no real linear term in the exponential.
The second estimate uses $\beta-\Re\rho\ge R/U$.
For $|s-1|\le R/(2U)$ each $|s-\rho|\ge|\beta-\rho|/4$.
Differentiating once more yields
$|(\log L)''(s,\psi^*)|\ll_\theta U^2/R$ there.
On $\Re s\ge1$ the omitted Euler factors add
$O(\sum_{p\mid q_iq_j}(\log p)^2/p)=O((1+\log\log K)^2)$.
The logarithm of \eqref{eq:ratio} is a mixed difference with
increments $z/U,w/U$. Integrating this second derivative twice
proves the claim, including for imprimitive characters.

We also need a uniform majorant on both whole lines. Compare each
of the three shifted $L$-values with the one having the same real
argument and zero imaginary part. For $b=1,2$ the absolute
difference of their Euler logarithms at $1+(b+iv)/U$ and $1+b/U$
is bounded by
\[
 O(1)+\sum_p\frac{\min(2,|v|\log p/U)}{p^{1+b/U}}
 \ll 1+\log(2+|v|).
\]
To see the last bound, split $\log p$ at $U/(1+|v|)$ and $U$.
Apply Mertens' estimates below $U$ and sum the ranges
$2^jU<\log p\le2^{j+1}U$ with exponential decay above it.
Since $\mathcal R(1,1)$ is bounded, it follows that
\begin{equation}\label{eq:ratiosize}
 |\mathcal R(z,w)|\ll_\theta (1+|z|+|w|)^C
 \quad(\Re z=\Re w=1)
\end{equation}
for an absolute $C$. This use of a second difference is essential.
A first logarithmic derivative of size comparable to $\log K$
would give no asymptotic by itself.

\subsection{The mixed mollified moment away from the exceptional pairs}\label{sec:listsmooth}
Fix $P$ and a real polynomial $G$ on its coordinates. For the $i$th
twist put $Q_i=\operatorname{rad}(q_i\prod_{p\in P}p)$,
$H_i=H_{Q_i}(X)$ and $V_i=\mathcal M_i L_i/(2H_i)$.
Let $V_{i,h}$ denote its version
with a fixed real smooth profile $h$ compactly supported on
$\mathbb R$ and vanishing on a neighborhood of $[1,\infty)$.
For nonexceptional pairs we prove uniformly that
\begin{equation}\label{eq:listcross}
 \mathbb E_K[G V_{i,h}V_{j,h}]
 =\langle G\rangle_P \left(\int_0^1h(u)\,du\right)^2+o(1).
\end{equation}

Expand by the Hecke relation and \eqref{eq:mixed}. The indices
are $O_{G,P}(X^2)$, and the total unnormalized error is
$O(K^{-1/2+\varepsilon}\sqrt{q_iq_j} X^2)=o(1)$ with $\varepsilon$
small. The primes at $P$ contribute
$\langle G\rangle_P\prod_{p\in P}(1-\psi(p)/p)$ by the local
divided difference in Section~\ref{sec:moll}.
For clarity the remaining double sum, before multiplication by
$L(1,\psi)/(H_iH_j)$ and this local factor, is
\[
 \sum_{d,e\ge1}F(d,e)\,h(\log d/U)h(\log e/U).
\]
Here $F$ is multiplicative in the pair and supported on squarefree
indices. Its nonconstant local entries at $p\notin P$ with
$p\nmid q_iq_j$, writing $b=\psi(p)$, are
\[
 F(p,1)=F(1,p)=\frac{1-b}{p-1},\qquad
 F(p,p)=\frac{(p-2)b+1}{(p-1)^2}.
\]
Indeed the matrix before inversion has entries $1,(1+b)/p,(1+b)/p,
(pb+2b+1)/p^2$ in row order. On both indices change variables by
$\left(\begin{smallmatrix}1&-2/p\\0&1\end{smallmatrix}\right)$,
then multiply each exponent-one entry on that index by $-p/(p-1)$.
If $p\mid q_i$ but $p\nmid q_j$ and $p\notin P$, the initial row
$(1,1/p)$ similarly gives just $F(1,p)=1/(p-1)$ besides the constant.
Interchange the indices for the reverse case. At common conductor
primes and at $P$ only the constant remains.

Accordingly, for $\Re s,\Re v>0$,
\[
 \sum_{d,e}\frac{F(d,e)}{d^s e^v}
 =\zeta(1+s)\zeta(1+v)
  \frac{L(1+s+v,\psi)}{L(1+s,\psi)L(1+v,\psi)}
 \,\mathcal G(s,v),
\quad
 \mathcal G(0,0)=c_{Q_i}c_{Q_j}
       \prod_{p\in P}(1-\psi(p)/p)^{-1}.
\]
For $\Re s,\Re v\ge0$ the quotient $\mathcal G(s,v)/\mathcal G(0,0)$
is bounded by a fixed power of $1+B$ with $B=\log\log K$.
On the smaller region $|s|+|v|\le U^{-1/2}$ in this quadrant,
it tends uniformly to $1$. Indeed outside $P$ and the conductor
primes the local factors differ from $1$ by $O(p^{-2})$ with
first derivatives $O((\log p)/p^2)$, by cancellation of terms of
order $1/p$. At primes dividing $q_iq_j$ the local absolute
coefficient sums are $1+O(1/p)$ and their logarithmic moments are
$O((\log p)/p)$. Thus the absolute coefficient sum with weight
$1+\log(de)$ is $O_P((1+B)^C)$ by Mertens' estimates, and the
value at zero is $\gg_P(1+B)^{-2}$. The mean value bound proves
the asserted convergence.

Write $\widehat h(z)=\int_{\mathbb R}h(u)e^{zu}\,du$.
Use inversion on $\Re z=\Re w=1$ with $s=z/U$, $v=w/U$.
Both sums converge absolutely there and $\widehat h$ decays
faster than any power. After taking out the described scalar
factors and using $H_i\sim c_{Q_i}U$, the normalized integral is
\[
 \iint_{(1),(1)}
 \widehat h(z)\widehat h(w)
 \frac{\zeta(1+z/U)\zeta(1+w/U)}{U^2}\,
 \mathcal R(z,w)\,
 \frac{\mathcal G(z/U,w/U)}{\mathcal G(0,0)}
 \frac{dz\,dw}{(2\pi i)^2}.
\]
On compact sets the integrand without the transforms converges
to $1/(zw)$ by \eqref{eq:ratio}. Since $|\zeta(1+z/U)|\ll U$
on this line, \eqref{eq:ratiosize} and rapid decay control the
tails uniformly up to $|z|+|w|=U^{1/2}$. Beyond that point
rapid decay also absorbs the power of $1+B$. The limit is the
square of $\int_0^\infty h(u)\,du$, by inversion and integration
of $e^{-zu}$ over $u\ge0$. This proves \eqref{eq:listcross}.

\subsection{How many successes can a form miss?}
\begin{proof}[Proof of Theorem~\ref{thm:lists}]
For the sharp variables $V_i$,
\[
 \mathbb E_K[G V_i]=\langle G\rangle_P+o(1),\qquad
 \mathbb E_K[G V_i^2]
 =\langle G\rangle_P\left(1+\frac{\log(Kq_i)}{U}\right)+o(1)
\]
uniformly. The comparison \eqref{eq:bsmoothing} and Cauchy--Schwarz
allow passage in \eqref{eq:listcross} to the sharp profile by
taking the weight limit first and the cutoff width to zero next.
Thus $\mathbb E_K[G V_i V_j]=\langle G\rangle_P+o(1)$ uniformly
over nonexceptional pairs. All other pairs, including the diagonal,
are bounded by Cauchy--Schwarz and account for $o(t^2)$ terms.
Consequently $\overline V=t^{-1}\sum_i V_i$ tends to $1$ in
harmonic mean square. Also
\[
 \mathbb E_K\left[\frac1t\sum_i |V_i|\mathbf 1_{\{L_i<b_K\}}\right]
 =o(1).
\]

Indeed this is the uniform estimate for the failed contribution
after \eqref{eq:Mlocal}, since $L_i\ge0$.
Averaging the errors over $i$ avoids the need for one
exceptional set valid for every member of the list.

For any fixed $\xi\in(0,1/3)$, outside harmonic mass $o(1)$ we
therefore have $|\overline V-1|\le\xi$ and the average absolute
failed contribution is at most $\xi$. Among those forms with
$N_t\le\alpha t$, the successful terms sum to at least $(1-2\xi)t$.
Cauchy--Schwarz on these terms gives
\[
 \frac1t\sum_{i=1}^t(V_i-\overline V)^2
 \ \ge\ \frac{(1-2\xi)^2}{\alpha}-(1+\xi)^2 .
\]
Choose $\xi$ small enough that the last lower bound is positive.
For a nonnegative polynomial $G$ the harmonic expectation of the
left side times $G$ is at most
$\langle G\rangle_P(1+\delta)/\theta+o(1)$, by the single
moments and mean square convergence of $\overline V$.
Take $\xi\downarrow0$ after the weight limit, then
$\theta\uparrow1/4-\delta/2$, and use the transfer in Section~\ref{sec:natural}.
Finally $s=o(t)$ permits any fixed $\alpha>0$ eventually. Taking
$\alpha\downarrow0$ proves the last assertion.
\end{proof}

\begin{corollary}\label{cor:Xuniform}
Fix $A>0$. For any $t=t(K)\to\infty$ distinct admissible twists of
conductors at most $(\log K)^A$ and any positive integers $s(K)=o(t)$,
the probability of at least $s(K)$ successes at threshold $b_h(K)$
tends to one in both measures.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:lists} with any fixed $0<\delta<1/2$,
since $(\log K)^A\le K^\delta$ eventually.
\end{proof}

\subsection{Pairs with a small primitive product}\label{moving}
A common ramified part of the two twists can be much larger than
the conductor of their product.

\begin{theorem}\label{movingpair}
Let $D_1,D_2$ be distinct admissible discriminants varying with $K$.
Suppose $q_i=K^{o(1)}$ and the primitive character $\psi^*$ inducing
$\chi_1\chi_2$ has conductor at most $(\log K)^A$ for a fixed $A>0$.
Then Theorems~\ref{thm:pair} and~\ref{thm:joint}, including the
threshold $b_h(K)$, and Corollary~\ref{cor:plus} still hold.
For a list of $t$ distinct admissible twists with $t$ fixed,
under the same assumptions on every pair and
each individual conductor, the lower bound $t/(t+3)$ of
Theorem~\ref{fixedunion} holds as well. In particular all these
conclusions hold uniformly if the individual conductors are at
most $(\log K)^A$, since the primitive product then has conductor
at most $(\log K)^{2A}$.
\end{theorem}
\begin{proof}
Write $L=\log K$, $B_0=\log L$. All $o(1)$ estimates are along every
sequence satisfying the assumptions. We give the changes in the
argument, keeping the finite set $P$ of test primes fixed. It may
meet the conductor primes and need not contain them. Write $B$
for a fixed polynomial test at $P$.

\paragraph{Character sums.}
The primitive product $\psi^*$ is nonprincipal since the
original primitive characters are distinct. For each fixed
$\eta>0$ we have, for $\chi=\psi^*$,
\[
 \sup_{1\le s\le 2}\big(|L(s,\chi)|+|L'(s,\chi)|
                  +|L(s,\chi)|^{-1}\big)\ll_{A,\eta} L^\eta ,
\]
where the arguments $s$ are real. Indeed the first two terms are
$O((1+\log\operatorname{cond}(\chi))^2)$ by splitting at the
conductor and using periodicity. In the finite Fourier expansion
modulo the conductor there are at most $L^A$ coefficients, each
of modulus at most one. Davenport's estimate
\cite[Example~3, (1.3) and \S5]{GT} gives
\[
 \left|\sum_{m\le x}\mu(m)\chi(m)\right|
 \ll_N x\min(1,L^A\log^{-N}(2x)).
\]
Interpolate the minimum by its second argument to the power $3/N$,
where $N>\max(3,3A/\eta)$. Partial summation for $1<s\le2$
now bounds $1/L(s,\chi)$ by a constant times
$L^{3A/N}(1+\int_1^\infty dx/(x\log^3(2x)))$. Pass to $s=1$
by continuity. The implied constant can be ineffective.
For $\psi=\chi_1\chi_2$ the deleted factors change the bounds by at
most a power of $1+B_0$, since the product of the primes involved
is at most $K^2$. This follows from Mertens' estimates by splitting
at $L^2$, since the logarithmic derivative costs at most
$\sum_{p\mid q_1 q_2}(\log p)/(p-1)\ll1+B_0$. Taking the
auxiliary exponent smaller first, we get
$|\log L(1,\psi)|=o(B_0)$ and
$|L'/L(s,\psi)|\ll_{\eta,A}L^\eta$ for every fixed $\eta>0$
on the indicated real segment. On $|s-1|\le C/L$, $\Re s\ge1$,
the bound for $L'$ still follows by periodicity of $\psi^*$ and
the same finite factors. Therefore $L(s,\psi)/L(1,\psi)\to1$
uniformly there for each fixed $C$.

For any fixed positive $\theta<1/3$ set $X=K^\theta$.
For any $Y$ with $\log Y=L^{1+o(1)}$, Euler expansion gives
\[
 \sum_{p\le Y}\frac{\psi(p)}p
   =\log L(1+1/\log Y,\psi)+O(1)
   =\log L(1,\psi)+O(1)=o(B_0).
\]
For the first equality use $\sum_{p\le Y}(\log p)/p\ll\log Y$
and sum the exponentially decaying ranges
$2^j\log Y<\log p\le2^{j+1}\log Y$ above $Y$.
For the second integrate the real logarithmic derivative bound.
We also need cancellation with error $o(1)$ on the shorter ranges
in the projection. Put $t_p=\log p/\log X$. For every integer $j\ge0$,
\[
 \sum_p\frac{\psi(p)}p t_p e^{-(1+j)t_p}
 =-\frac{1}{\log X}\frac{L'}{L}
       (1+(1+j)/\log X,\psi)+O(1/\log X)=o(1),
\]
since the higher prime powers give a bounded sum before division.
Push the signed measures of masses $\psi(p)t_p e^{-t_p}/p$
to $[0,1]$ by $t\mapsto e^{-t}$. Their total variations are bounded
by Mertens' estimates, so polynomial approximation gives weak
convergence to zero. On a compact subinterval of $(0,\infty)$
the unsigned measures before this map are dominated by measures
converging to $e^{-t}\,dt$ by partial summation. Boundary strips
therefore have arbitrarily small limiting mass. Dividing by
$t e^{-t}$ on this compact interval proves
$\sum_p \psi(p)h(t_p)/p=o(1)$ for bounded piecewise smooth $h$
supported there.

\paragraph{Trace and mollified moments.}
With $q_\ast=\operatorname{lcm}(q_1,q_2)$,
the bound of Lemma~\ref{lem:mixedA} now reads
$K^{-1/3+o(1)}\sqrt R$ for $R\le K^{2/3-\eta}$ with fixed
$\eta>0$. Indeed $q_\ast=K^{o(1)}$.
The diagonal error from partial summation loses at most a fixed
power of $q_\ast$ by the derivative estimate for unequal weights
in Section~\ref{sec:productperiod}. In Section~\ref{sec:commonperiod}
the factor
$\mathcal A$ is at most $q_\ast$, the split by five residues uses
at most $q_\ast^5$ classes of coefficient size at most $q_\ast^2$,
and $Q^{1/3}\le q_\ast^{2/3}$ in the last box estimate. The saddle
and Mellin estimates themselves are uniform as stated.
All these losses are absorbed since the length margins are strict.

Use $Q_i,H_i$ and the separate mollifiers of Section~\ref{sec:listsmooth}.
Choose $\delta_0>0$ so small that
$\theta<(1-2\delta_0)/3$. Since $q_i\le K^{\delta_0}$ eventually,
the first and square moments are uniform by
Section~\ref{sec:mollifier},
with $\log(Kq_i)/\log X\to1/\theta$. The mixed smoothing proof of
\eqref{eq:listcross} now works for every pair with this longer $X$.
Indeed the trace error is $K^{-1/3+o(1)}X=o(1)$ before normalization.
The compact convergence of \eqref{eq:ratio} follows directly from
the character estimates above. The proof of \eqref{eq:ratiosize}
uses only boundedness of $\mathcal R(1,1)$ and the Euler product.
All bounds for $\mathcal G$ and the removal of smoothing apply as
before. This proves \eqref{eq:Vmom} with $H_i$ in each denominator.
In particular the fixed-list proof applies pairwise for any fixed $t$.

\paragraph{Projection and conditioning.}
The primes in \eqref{eq:projectionpolys} eventually exceed both
conductors. Use $Q_i$ in the coefficient $b_X$ for twist $i$.
The estimate \eqref{eq:MH}, with $c_{Q_i}^{-1}\ll_P1+B_0$,
gives the same $o(1)$ errors in $b_1,b_2$, uniformly on the supports.
The short-range cancellation just proved replaces the prime number
theorem in fixed progressions in the off-diagonal projection terms.
This also covers the semiprime terms, by the same separation
of the integrands and removal of the diagonal as in
Lemma~\ref{lem:projection}. The diagonal terms, high moments
and numerical gap are unchanged.

In the short sums $S_i$ of Section~\ref{sec:AGauss} sum over
$p\notin P$, using $\chi_i(p)=0$ at every ramified prime.
The covariance off the diagonal is $o(B_0)$ by the estimate at
$Y=K^{\exp(-B_0^{1/4})}$. Each variance is $B_0+o(B_0)$.
The argument by pairings therefore gives the same limiting law.
For primes outside $P$ dividing $q_i$, set $d_{i,p}=0$, so only
the constant choice is allowed and $R_{i,p}=1$. For every
$p\notin P$ the two identities
\[
  1+d_{i,p}=(1-\chi_i(p)^2/p)^{-1}R_{i,p}^{-1},\qquad
  \rho_{ij,p}=(1-\chi_i(p)\chi_j(p)/p)R_{i,p}R_{j,p}
\]
therefore give the same cancellation when the cutoff is unrestricted. For monomials
in either sum let $\mathcal P$ be the set of distinct primes with
multiplicities $m_p$, and put
$u_{\mathcal P}=\prod_{p\in\mathcal P}p^{-\lceil m_p/2\rceil}$.
The local parity estimate with $u_{\mathcal P}$ is
unchanged, also when the monomial uses a prime dividing the other
conductor. In fact the odd local Hecke indices have zero
expectation if both characters vanish, and otherwise contribute
$O_j(p^{-1/2})$ as before. The one-variable errors in
\eqref{eq:AGerr} and
Lemma~\ref{lem:cond} incur at most powers of $1+B_0$ by
\eqref{eq:MH}, just as in \eqref{gaussunif}.

For the signed mixed comparison the density ratio over the outside
primes is now bounded by
\[
 \prod_{p\le X}
 \frac{1-\psi(p)/p}
 {\sqrt{(1-\chi_1(p)^2/p)(1-\chi_2(p)^2/p)}}
 \ll \frac{\log X}{L(1,\psi)} .
\]
Each factor is at least one, and the bound uses the Euler expansion
above with $Y=X$. The denominator $L(1,\psi)$ cancels the scalar
in the mixed main term. Indeed replacing the two outside cutoffs
by $X$ in turn costs, after normalization and for a monomial of
degree $j$, at most a constant times
\[
 \frac{u_{\mathcal P}\log X}{H_1H_2}
 \big(\sqrt{H_{1,\partial}H_2}+\sqrt{H_1H_{2,\partial}}\big),
 \qquad H_{i,\partial}=H_i-H_{Q_i}(X/Y^j).
\]
Here the ordinary square at primes dividing $q_i$ has just the
constant choice on the $i$th side. Thus the error is
\[
 O_{P,j,\theta,B}\left(
 u_{\mathcal P} (1+B_0)^C\sqrt{(1+\log Y)/\log X}\right)
\]
for some fixed $C$, by the same Cauchy--Schwarz argument with
$H_i\gg_{P,\theta}\log X/(1+B_0)$ and
$H_{i,\partial}\ll_{P,j}1+\log Y+(1+B_0)^2$.
Summing over monomials still gives $o(1)$, since
$\sum u_{\mathcal P}\ll_j(1+B_0)^j$ and
$\log Y/\log X=\theta^{-1}e^{-B_0^{1/4}}$.
The insertions in the mixed moment, the projected first moment
and the even moments require indices bounded up to fixed factors
by $X^2Y^j,X^3Y^j,X^6Y^j$, respectively. Each lies in the
required range with a strict power margin for $\theta<1/3$.
Finally the two comparisons of the central logarithms are uniform
by the proof in Section~\ref{sec:onegauss}. The lower comparison
there in absolute first moment implies the exceptional-set version
on $|V_i|\ge a$ for each fixed $a>0$ by division by $a$.
The proofs of \eqref{eq:AGjoint}, the passage to rectangles,
the transfer to ordinary counting and the plus-space argument
therefore apply with the same constant. In particular the final
event involves only the central values and is independent of
$P$ as required in Section~\ref{sec:natural}.
\end{proof}

\subsection{Simultaneously large central values}\label{sec:pairlarge}
Let $D_1,D_2$ be distinct admissible fundamental discriminants and
put $\psi=\chi_1\chi_2$, $L_\psi=L(1,\psi)>0$. For $u,v>0$ write
\[
 \mathcal A_K(u,v)=
 \{f\in\mathcal B_K:L_1(f)\ge u,\ L_2(f)\ge v\}.
\]

\begin{theorem}\label{thm:pairconstant}
Fix $\eta>0$ and $0<\kappa<2$. If $q_1q_2\le K^{1-\eta}$, then
uniformly for $u,v>0$ with $u+v\le(2-\kappa)L_\psi$ and for
every $\varepsilon>0$,
\[
 \#\mathcal A_K(u,v)\gg_{\eta,\kappa,\varepsilon}
                 \frac{K^{1-\varepsilon}}{q_1q_2}.
\]
The implied constant may be ineffective. Taking $\kappa=1$ allows
$u=v=L_\psi/2$. For fixed $D_1,D_2$ and fixed $u,v>0$ with
$u+v<2L_\psi$ the lower bound is
$\gg_{D_1,D_2,u,v,\varepsilon} K^{1-\varepsilon}$.
\end{theorem}

At fixed conductors the mixed moment needed here already follows
from Lau and Tsang \cite[Theorem~2]{LT}. We use \eqref{eq:mixed}
to keep the dependence on $q_1q_2$.

\begin{proof}
For each primitive quadratic twist with $q_i\le K$, including the
trivial character, we use the single-weight cubic bound
\begin{equation}\label{eq:paircubic}
 \sum_{f\in\mathcal B_K} L_i(f)^3
   \ll_\nu (Kq_i)^{1+\nu},\qquad
 \mathbb E_K[L_i^3]\ll_\nu q_i K^\nu
 \quad(\nu>0).
\end{equation}
For odd conductor Young \cite[Theorem~1.1, (1.6)]{Young}
states the first bound. Petrow and Young
\cite[\S13, pp.~37--38]{PY1} treat the terms with a zero
frequency omitted in that argument. We use Petrow and Young
\cite[Theorem~1.5, (1.8)]{PY1} throughout, giving the details
of the specialization in particular when $8\mid q_i$.

In their holomorphic estimate take $\chi=\chi_i$, $q=q_i$ and
$T=K$. The growth hypothesis $T\gg q^\delta$ holds with
$\delta=1$ and $[T,T+1)$ selects precisely the even weight $K$.
The restriction to nonquadratic characters in their Theorem~1.1
arises from the continuous spectrum as explained just before
\cite[Proposition~2.1]{PY1}. It is absent from Theorem~1.5.
The latter is stated for cube-free $q$. The remarks at the end of
\cite[\S1.2]{PY1} and after \cite[Conjecture~8.2]{PY1} explain
the extension of all the cubic bounds to arbitrary $q$.

For precision, \cite[\S4, Lemma~4.2]{PY2} proves the estimates
needed from that conjecture using their Theorem~1.4. Compared
with \cite[Lemma~8.1]{PY1}, the later lemma takes $\sigma>1/2$
for $Z_1$ and lists the hyperplanes $s_j=1$ as possible polar
divisors of $Z_0$. This suffices since in
\cite[\S\S12--13, pp.~34--35, 37]{PY1} the contours for $Z_1$
move only to real part $1/2+\varepsilon$. Those for $Z_0$ stay
at $1+\varepsilon$ or move to $1/2+\varepsilon$ while avoiding
these hyperplanes. No assertion at the boundary or residue
calculation is needed.

The sum in \cite[(1.8)]{PY1} includes Hecke-normalized newforms of levels
$m\mid q_i$ with the prescribed central character, here trivial
since $\chi_i^2$ induces the trivial character. The summand for
$m=1$ therefore includes our full family. Every twisted
representation in this sum is cuspidal of degree two with trivial
central character. Its exterior square has the zeta pole at one.
Thus the central values are nonnegative, also for the partial
$L$-functions, by Lapid and Rallis
\cite[Theorem~1 and the discussion for $n=2$, pp.~891--892]{LR}.
This is the positivity principle used in \cite[\S1.1]{PY1},
which credits Waldspurger and Guo. Discarding the other levels
gives the first bound of \eqref{eq:paircubic}. For the second use
\begin{equation}\label{eq:pairmax}
 \max_{f\in\mathcal B_K}\omega_f\ll(\log K)/K
\end{equation}
from \cite[(1.5)]{LT}, with a smaller exponent in the first bound
and $q_i\le K$.

For every $\nu>0$ we have $L_\psi\gg_\nu K^{-\nu}$. Indeed, in
the Fourier expansion argument of Section~\ref{moving} replace
the bound $(\log K)^A$ by the primitive conductor
$Q=\operatorname{cond}(\psi^*)\le q_1q_2\le K$. For
$N>\max(3,6/\nu)$, Davenport's estimate
\cite[Example~3, (1.3) and \S5]{GT} gives
\[
 \left|\sum_{m\le x}\mu(m)\psi^*(m)\right|
 \ll_N x\min(1,Q\log^{-N}(2x))
\]
and the minimum is at most $Q^{3/N}\log^{-3}(2x)$.
Partial summation first to the right of one and then continuity
give $L(1,\psi^*)^{-1}\ll_\nu K^{\nu/2}$. The deleted Euler
factors cost at most
$\prod_{p\mid q_1q_2}(1-1/p)^{-1}\ll1+\log\log(3K)$ in the
inverse by Mertens' estimates. This proves the asserted lower bound.

On the complement of $\mathcal A=\mathcal A_K(u,v)$ we have
$L_1L_2\le uL_2+vL_1$ by nonnegativity. Since $q_i\le K^{1-\eta}$,
\eqref{eq:first} at $r=1$ gives $\mathbb E_K L_i=2+o(1)$.
The error in \eqref{eq:mixed} at $r=1$ is
$O_\eta(K^{-\eta/4})=o(L_\psi)$ by taking $\nu<\eta/4$.
It follows uniformly that
\[
 \mathbb E_K[\mathbf1_{\mathcal A}L_1L_2]
 \ge 4L_\psi-(2+o(1))(u+v)+o(L_\psi)
 \ge (2\kappa+o(1))L_\psi.
\]
H\"older's inequality and \eqref{eq:paircubic} imply
\[
 \mathbb E_K[\mathbf1_{\mathcal A}]
 \ge \frac{\mathbb E_K[\mathbf1_{\mathcal A}L_1L_2]^3}
           {\mathbb E_K[L_1^3]\mathbb E_K[L_2^3]}
 \gg_{\eta,\kappa,\nu}\frac{K^{-5\nu}}{q_1q_2}.
\]
Use \eqref{eq:pairmax} and take $5\nu<\varepsilon$.
For fixed discriminants and thresholds with the strict inequality,
choose $\kappa>0$ small enough and take, for example, $\eta=1/2$.
\end{proof}

For any fixed $u,v>0$, the proportion in $\mathcal A_K(u,v)$
tends to zero in either counting measure throughout the range of
Theorem~\ref{thm:pairconstant}. Indeed, one conductor is at most
$K^{(1-\eta)/2}$. On this event its normalized logarithm is at least
$\sqrt{B_0}/2+\log(\min(u,v))/\sqrt{B_0}$, which tends to infinity.
Apply \eqref{eq:gaussup} at a fixed cut, then let that cut grow.
Now fix the pair. At the smaller threshold $b_h(K)$,
Theorem~\ref{thm:joint} gives
a positive lower proportion for the pair. The next result gives
a count even at a threshold tending to infinity.

\begin{theorem}\label{thm:pairlarge}
For fixed $D_1,D_2$ let $0<c<1/\sqrt{2}$ and put
\[
 H_K=\exp\!\left(c\sqrt{\frac{\log K}{\log\log K}}\right).
\]
For each $\varepsilon>0$,
\[
 \#\mathcal A_K(H_K,H_K)
 \gg_{D_1,D_2,c,\varepsilon} K^{1-\varepsilon}.
\]
\end{theorem}

We use the squarefree resonator of Soundararajan
\cite[\S2, proof of Theorem~2.1, and \S4]{Sound} and the
comparison of a product with a sum of Heap and Li
\cite[discussion of (1.5)]{HL}. Their Theorem~2 fixes two
primitive cusp forms with trivial central character and finds
a common character of large prime modulus giving simultaneous
large values. In the discussion following their Theorem~4 they
also propose the untwisted value together with a fixed quadratic
twist in the weight aspect. Here we treat two arbitrary distinct
fixed compatible twists and count the forms. We retain only
primes at which the characters agree and are nonzero.
The square of a single Hecke polynomial then increases the mixed
moment by a larger factor than either first moment.

\begin{proof}
Choose $0<a<1/4$ and $0<\delta<1$ so that
$c<(1-\delta)\sqrt{2a}$, possible since $c<1/\sqrt2$.
For $N=K^a$ put
\[
 Y=(1-\delta)\sqrt{2\log N\log\log N},\qquad
 \mathcal P=\{p\text{ prime}:Y^2\le p\le
       \exp((\log Y)^2),\ \psi(p)=1\}.
\]
Let $g$ be multiplicative, supported on squarefree integers with
all prime factors in $\mathcal P$, with $g(1)=1$ and
$g(p)=Y/(\sqrt p\log p)$ for $p\in\mathcal P$. Define
\[
 R(f)=\sum_{n\le N} g(n)\chi_1(n)\lambda_f(n).
\]
In the proof all unqualified sums and products over $p$ are over
$\mathcal P$. The condition $\psi(p)=1$ selects half the reduced
residue classes modulo $\operatorname{lcm}(q_1,q_2)$, since $\psi$
is a nontrivial quadratic character on the group of units.
The prime number theorem in these fixed progressions and partial
summation give
\begin{equation}\label{eq:pairprimes}
 \sum_p\frac{1}{p\log p}\sim\frac{1}{2\log(Y^2)},\qquad
 \sum_p\frac{1}{p(\log p)^2}\ll\frac{1}{(\log Y)^2},\qquad
 \sum_p\frac1p\ll\log\log Y.
\end{equation}
Indeed, in the first sum the corresponding integral is
$\tfrac12(1/\log(Y^2)-1/(\log Y)^2)$. In particular
\begin{equation}\label{eq:pairsize}
 \max_p g(p)\le\frac{1}{\log(Y^2)},\qquad
 \sum_p g(p)^2=o(\log K),\quad
 \sum_{n\le N}g(n)\le
 N^{1/2}\prod_p(1+g(p)^2)^{1/2}=N^{1/2}K^{o(1)}.
\end{equation}

\paragraph{The three weighted moments.}
For $j=1,2$ put
\[
 F_j(p)=1+\frac{2j g(p)}{\sqrt p}
      +g(p)^2\left(1+\frac{2j-1}{p}\right),
 \qquad F_j=\prod_p F_j(p).
\]
We claim that
\begin{align}
 \mathbb E_K[R^2L_i]&=(2+o(1))F_1\qquad (i=1,2),
       \label{eq:pairfirst}\\
 \mathbb E_K[R^2L_1L_2]&=(4L_\psi+o(1))F_2.
       \label{eq:pairmixed}
\end{align}
In the expansion of $R^2$, the Hecke relation replaces
$\lambda_f(m)\lambda_f(n)$ by
$\sum_{d\mid(m,n)}\lambda_f(mn/d^2)$. All indices are at most
$N^2<K^{1/2}$, so $q_1q_2N^2\le K^{3/4}$ eventually.
By \eqref{eq:pairsize} and the divisor bound,
the total error from \eqref{eq:mixed} is
\[
 \ll K^{-1/2+\varepsilon+o(1)}
      N\left(\sum_{n\le N}g(n)\right)^2
 \ll K^{-1/2+2a+\varepsilon+o(1)}=o(1)
\]
for sufficiently small $\varepsilon$. The errors from
\eqref{eq:first} are smaller still.

In each main term remove the overall factor $2$ or $4L_\psi$.
On the support of $g$, both characters agree and take values in
$\{1,-1\}$. Thus $\chi_1(mn)$ cancels the character sign of each
term with index $mn/d^2$. For $j=1$ in the first moment and $j=2$
in the mixed moment, the remaining weights at $p$ for the four
possibilities
$(\operatorname{ord}_p m,\operatorname{ord}_p n)=(0,0),(1,0),(0,1),(1,1)$
are respectively
\[
 1,\qquad jg(p)/\sqrt p,\qquad jg(p)/\sqrt p,\qquad
 g(p)^2\big(1+(2j-1)/p\big).
\]
The last entry comes from $\lambda_f(p)^2=1+\lambda_f(p^2)$.
Without the restrictions $m,n\le N$ these nonnegative weights
sum multiplicatively to $F_j$.

To justify removing the restrictions, divide the four weights at
each $p$ by $F_j(p)$ and take their product probability measure
on pairs $(m,n)$. Then the events $p\mid m$ are independent as
$p$ varies and
\[
 \Pr(p\mid m)=
 \frac{jg(p)/\sqrt p+g(p)^2(1+(2j-1)/p)}{F_j(p)}.
\]
By \eqref{eq:pairprimes} and \eqref{eq:pairsize},
$F_j(p)=1+o(1)$ uniformly and
\begin{align*}
 \mathbb E[\log m]
  &=(1+o(1))Y^2\sum_p\frac{1}{p\log p}
       +O\left(Y\sum_p\frac1p\right)
    =\big((1-\delta)^2+o(1)\big)\log N,\\
 \operatorname{Var}(\log m)
  &\le (\log Y)^2\mathbb E[\log m]=o((\log N)^2).
\end{align*}
Chebyshev's inequality gives $\Pr(m>N)=o(1)$ and by symmetry
$\Pr(n>N)=o(1)$. This proves \eqref{eq:pairfirst} and
\eqref{eq:pairmixed}, since $F_j\ge1$.

\paragraph{The gain in the mixed moment.}
The difference $F_2(p)-F_1(p)$ is
$2g(p)/\sqrt p+2g(p)^2/p$. Since $F_1(p)=1+o(1)$ and
$g(p)/\sqrt p=o(1)$ uniformly,
\[
 \log\frac{F_2}{F_1}
 =(2+o(1))\sum_p\frac{g(p)}{\sqrt p}
 \sim \frac{Y}{\log(Y^2)}
 \sim (1-\delta)\sqrt{2a}\sqrt{\frac{\log K}{\log\log K}} .
\]
Hence $H_KF_1=o(F_2)$. With $\mathcal A=\mathcal A_K(H_K,H_K)$,
the contribution from $\mathcal A^c$ satisfies
\[
 \mathbb E_K[\mathbf 1_{\mathcal A^c} R^2 L_1L_2]
 \le H_K\mathbb E_K[R^2(L_1+L_2)]=o(F_2).
\]
It follows that
\[
 \mathbb E_K[\mathbf 1_{\mathcal A} R^2 L_1L_2]
 =(4L_\psi+o(1))F_2\ge 2L_\psi
\]
for all sufficiently large $K$.

\paragraph{An eighth moment and the count.}
We have
\begin{equation}\label{eq:paireighth}
 \mathbb E_K[R^8]\le K^{o(1)} .
\end{equation}
Indeed, after repeated Hecke multiplication all indices $r$
are at most $N^8=K^{8a}$, with $8a<2$. In this range the
Petersson formula at $(r,1)$ gives
$\mathbb E_K[\lambda_f(r)]=\mathbf 1_{r=1}+O_{a,A}(K^{-A})$
for each $A>0$, by the small-argument bound for $J_{K-1}$
used in Section~\ref{sec:PoissonB}. The sum of the absolute coefficients
is at most $(\sum_{n\le N}g(n)\tau(n))^8\le N^4 K^{o(1)}$
by \eqref{eq:pairsize}. Here the Hecke multiplication coefficients
are nonnegative and the specialization $\lambda(n)=\tau(n)$
respects the Hecke relations. Thus the total trace error is $o(1)$.

For a contribution to the identity coefficient, every prime must
occur an even number of times among the eight indices, so that
the character signs multiply to $1$. Dropping all eight length
restrictions can therefore only increase this coefficient. In the
unrestricted product its local factor is the coefficient of
$\lambda(1)$ in $(1+g(p)\lambda(p))^8$. This is
$1+O(g(p)^2)$ since the linear term has zero identity coefficient
and all higher coefficients are bounded absolutely for these
fixed powers. The product is at most
$\exp(O(\sum_p g(p)^2))=K^{o(1)}$, proving \eqref{eq:paireighth}.

Finally, H\"older's inequality with exponents $3,3,4,12$ yields
\[
 1\ll_{D_1,D_2}
 \mathbb E_K[L_1^3]^{1/3}\mathbb E_K[L_2^3]^{1/3}
 \mathbb E_K[R^8]^{1/4}
 \mathbb E_K[\mathbf 1_{\mathcal A}]^{1/12}.
\]
By \eqref{eq:paircubic} and \eqref{eq:paireighth} the harmonic mass
is $\gg_{D_1,D_2,c,\varepsilon} K^{-\varepsilon}$ for every
$\varepsilon>0$, since the two conductors are fixed.
Then \eqref{eq:pairmax}, with a smaller auxiliary exponent,
gives the required count.
\end{proof}

\section{Central derivatives and the distribution of the order of vanishing}
\label{sec:ranktails}

We now allow both signs. At level one for the untwisted first
derivative in weights $K\equiv2\bmod4$, Liu
\cite[Theorems~1.1 and~2.2]{LiuTh} obtained a positive proportion
in ordinary counting. Jobrack \cite[Theorem~2.3.1]{JobTh} obtained
a harmonic proportion exceeding $0.398$. For related work on
the first derivative see also \cite{Job}.
In the family of weight two and growing prime level,
Kowalski, Michel and VanderKam \cite[Theorem~6.1, (32)]{KMV}
study a linear combination of completed derivatives with a single
mollifier. They use parity and derivative nonvanishing to bound
the frequency of high analytic ranks \cite[Lemma~8.2]{KMV}.
We use a separate mollifier for each derivative. This turns the
optimization into a problem of polynomial evaluation.

Write $T=\log(Kq)$, $\sigma=i^K\chi_D(-1)$ and put
\[
 \mathcal L_f(s)=\left(\frac q{2\pi}\right)^s
 \frac{\Gamma(K/2+s)}{\Gamma(K/2)}
 L(f\otimes\chi_D,K/2+s),\quad
 A_j(f)=T^{-j}\mathcal L_f^{(j)}(0).
\]
Thus $\mathcal L_f(s)=\sigma\mathcal L_f(-s)$. Let
$P_j$ be the Legendre polynomial with $P_j(1)=1$. Define
\[
 a_\delta=\frac{1-2\delta}{3(1+\delta)},\quad
 I_n=\{j:0\le j\le n,\ j\equiv n\pmod2\},\quad
 S_n(a)=\int_0^a\sum_{j\in I_n}(2j+1)P_j(1+x)^2\,dx .
\]

\begin{theorem}\label{thm:ranktails}
Fix $0\le\delta<1/2$, $C_0'>0$ and an integer $n\ge0$.
Let $b(K)\to\infty$ and put $B=\log\log K$. Uniformly for
$q\le C_0' K^\delta$ and $\sigma=(-1)^n$, in both ordinary
and harmonic counting,
\begin{equation}\label{eq:rankprob}
 \Pr\left(\max_{j\in I_n}|A_j(f)|\ge
             (\log K)^{-1/2}e^{-b(K)\sqrt B}\right)
 \ \ge\ \frac{S_n(a_\delta)}{1+S_n(a_\delta)}-o(1).
\end{equation}
For $n=1$ this gives a lower proportion
\begin{equation}\label{eq:explicitderiv}
 1-\left(\frac{3+3\delta}{4+\delta}\right)^3-o(1)
 \quad\text{for}\quad
 |L'(f\otimes\chi_D,K/2)|\ge (\log K)^{1/2}e^{-b(K)\sqrt B}.
\end{equation}
This includes the threshold $(\log K)^{1/2-\epsilon}$ for every
fixed $\epsilon>0$. For every fixed twist of negative root number,
at least $37/64-o(1)$ of the forms have a simple central zero.
\end{theorem}

The maximum in \eqref{eq:rankprob} allows the successful derivative
to depend on $f$. In particular it bounds the order of vanishing.
Write $r_D(f)=\operatorname{ord}_{s=0}\mathcal L_f(s)$ and
$\Lambda_\delta=1+a_\delta+\sqrt{a_\delta(2+a_\delta)}$. Then
\begin{equation}\label{eq:ranktail}
 \limsup_{K\to\infty}\Pr(r_D(f)\ge n+2)
 \ \le\ \frac1{1+S_n(a_\delta)}
 \ \ll_\delta (n+1)\Lambda_\delta^{-2n}
\end{equation}
along every sequence in the theorem. Indeed, at $t\ge1$ the sum
$\sum_{j\in I_n}(2j+1)P_j(t)^2$ is the squared norm of evaluation
at $t$ on the parity subspace of polynomials of degree at most $n$
in $L^2[0,1]$. The sum is the diagonal of the
Christoffel--Darboux kernel restricted to the prescribed parity,
with the norms adjusted to the half interval. Indeed, the product of two Legendre
polynomials of the same parity is even, so its integral on
$[0,1]$ is half that on $[-1,1]$
\cite[(18.2.13) and Table~18.3.1]{DLMF}.
Testing on the Chebyshev polynomial of the first kind gives the lower
bound $\cosh^2(n\operatorname{arccosh} t)$. Integrate over
$a_\delta-a_\delta/(2n+2)\le x\le a_\delta$ with $t=1+x$.
For a fixed twist take $\delta=0$ with $C_0'\ge q$.
For $q=K^{o(1)}$ take the upper limit in weight with each fixed
$\delta>0$ and then let $\delta\downarrow0$. In both cases one
gets $a=1/3$ and a tail bound of order
$(n+1)((4+\sqrt7)/3)^{-2n}$. Here $n$ is fixed before the
weight limit. For different families, exponential moments uniform
in the family parameter were proved by Heath-Brown and Michel
\cite[Theorem~0.1 and Corollary~0.2]{HBM} for weight two and
growing prime level, and by Blomer, Fouvry, Kowalski, Michel,
Mili\'cevi\'c and Sawin \cite[Theorem~1.13]{BFKMMS} for twists
of a fixed form by primitive characters of prime modulus.
\subsection{Mixed moments of completed derivatives}

Fix $0<a<a_\delta$ and take $X=(Kq)^a$. Use the mollifier of
Section~\ref{sec:mollifier} with
\[
 z_d=\frac{\mu(d)d}{\varphi(d)}g(\log d/T)\quad(d\in\mathcal S),
 \quad Jg(x)=\int_x^a g(y)\,dy ,
\]
where $g$ is real and smooth on $[0,a]$. Denote the locally corrected
mollifier by $\mathcal M[g]$, so its profile in the variable
$\log d/\log X$ is $w(t)=g(at)$. For a nonzero real polynomial $R$ of parity
$\sigma$ put $A_R=R(T^{-1}\partial_s)\mathcal L_f(s)|_{s=0}$ and
\[
 m(g,R)=R(1)Jg(0)+R'(1)J^2g(0),\quad
 E(g,R)(x,y)=g(x)R(y)-J^2g(x)R''(y).
\]
All polynomials and profiles are fixed in the moment limits below.
To compare with \cite[(32)]{KMV}, take a polynomial $g$, set
$\Delta=a$, $P(t)=J^2g(a(1-t))$ and use $Q=R$ in their notation.
Then $P(0)=P'(0)=0$, $P'(1)=aJg(0)$ and
$P''(t)=a^2g(a(1-t))$. Their quotient $R_2(P,Q)$ becomes
$\|E(g,R)\|_2^2/m(g,R)^2$ for $m(g,R)\ne0$, with the norm on
$[0,a]\times[0,1]$. Here we need the mixed form for two
independently chosen profiles and polynomials.

\begin{proposition}\label{prop:rankmom}
Let $\mathcal C$ be a polynomial test at a fixed set $P$ of primes. Write
$Y(g,R)=\mathcal M[g]A_R/(2c_Q T)$, with $Q$ and $c_Q$ as in the
mollifier construction. For $R,S$ of parity $\sigma$,
\begin{align*}
 \mathbb E_K[\mathcal C Y(g,R)]&=\langle \mathcal C\rangle_P m(g,R)+o(1),\\
 \mathbb E_K[\mathcal C Y(g,R)Y(G,S)]
 &=\langle \mathcal C\rangle_P\left(m(g,R)m(G,S)
  +\int_0^a\!\int_0^1 E(g,R)E(G,S)\,dy\,dx\right)+o(1).
\end{align*}
The errors are uniform in the indicated discriminants.
\end{proposition}

\begin{proof}
We first record the extension of the two Poisson summations in
Section~\ref{sec:PoissonB}. Write $R(y)=\sum_j r_jy^j$ and set
\[
 H_R(s)=e^{s^2}\sum_j r_jj!T^{-j}
            \sum_{0\le h\le j/2}\frac{(-1)^h s^{2h-j-1}}{h!},
 \quad
 D_K(s)=\left(\frac q{2\pi}\right)^s
              \frac{\Gamma(K/2+s)}{\Gamma(K/2)}.
\]
The principal part of $H_R$ is $\sum_j r_jj!T^{-j}s^{-j-1}$.
The truncated exponential removes all spurious lower derivatives.
Let $V_R(x)$ be the integral of $H_R(s)D_K(s)x^{-s}$ on $(2)$
with measure $ds/(2\pi i)$, and $B_R(x)$ its residue at zero.
Since $H_R(-s)=-\sigma H_R(s)$, contour reflection gives
\[
 A_R=2\sum_{m\ge1}\chi_D(m)\lambda_f(m)m^{-1/2}V_R(m).
\]
As a polynomial in $u$, $B_R(e^{Tu})=R(1-u)+o(1)$ coefficientwise,
by the gamma expansion at $K/2$. For any fixed $b>0$ and any fixed
number of logarithmic derivatives, $V_R(x)-B_R(x)$ is
$O_b((x/(Kq))^b)$ and $V_R(x)$ is $O_b((Kq/x)^b)$ on shifting to
$-b$ and $b$, respectively. The Gaussian controls the vertical
integrals. For $qr\le K^{1-\eta}$ truncate at $K^{1+\xi}q$
with $0<\xi<\eta/10$. The upper-tail bound is the one in
Section~\ref{sec:PoissonB}, and $rn\le K^{2-\eta+\xi}$ on the
remaining terms. Since $r/(Kq)\le K^{-\eta}$, taking $b$ large
gives the first moment with $\lambda_f(r)$ as
$2\chi_D(r)B_R(r)/\sqrt r+O_{\eta,N,R}(K^{-N})$
for every fixed $N$.

For the product $A_RA_S$ assume $q^2r\le K^{1-\eta}$. The
Bessel integral at the zero frequency is exactly
\[
 \int_0^\infty V_S(y)J_{K-1}(4\pi\sqrt{vxy}/q)\frac{dy}{\sqrt y}
 =\frac{\sigma q}{2\pi\sqrt{vx}}\big(B_S(vx)-V_S(vx)\big).
\]
This follows by replacing $s$ by $-s$ after the Bessel Mellin
transform as in Section~\ref{sec:PoissonB}. The arithmetic factor
$i^{-K}\chi_D(-1)=\sigma$ cancels this sign. Euler--Maclaurin
therefore replaces $V_S(vm)$ by $B_S(vm)$ on the diagonal with
arbitrary power accuracy. In detail, the $L^1$ norm of the $k$th
derivative of $V_R(ux)(B_S(vx)-V_S(vx))/x$ is
$O_k((v/(Kq))^k)$ for $k\ge1$. Rescale by $z=vx/(Kq)$, use
arbitrary power decay at zero for the difference, and integrate
$z^{-k-1}(1+|\log z|)^{\deg R+\deg S}$ above one, using
$|\log(u/v)|\ll T$. The coprimality restriction thus costs at most
$O_k(\tau(q)(v/K)^k)$. On the retained dyadic boxes of
Section~\ref{sec:nonzero} all fixed logarithmic derivatives of the weights
are bounded, since their arguments are between fixed powers of $K$.
On discarded boxes, factors at small arguments are bounded by
fixed powers of $1+|\log(M/(Kq))|+|\log(N'/(Kq))|$ for dyadic
scales $M,N'$. In fact, for $a_0=1/2,1$, any fixed $d_0\ge0$
and $b>a_0$,
\[
 \sum_M M^{a_0}(1+|\log(M/(Kq))|)^{d_0}(1+M/(Kq))^{-b}
 \ll_{a_0,b,d_0}(Kq)^{a_0}.
\]
This follows by geometric summation on both sides of $Kq$.
Thus the upper tails still save $K^{-\xi b/2}$ after halving a
sufficiently large exponent $b$, and the small Bessel arguments
save $2^{-(K-1)}$ as before.

More precisely the remainder in the next formula satisfies
\emph{both} the pointwise bound displayed there and the aggregate
bound \eqref{eq:agg} in its full range. For the latter,
Lemma~\ref{lem:saddle} uses bounded derivatives on the retained
boxes and arbitrary decay above the natural scale. The modified
weights have both properties, and the congruences, Gauss factors
and phase are unchanged, also for negative sign. In separating
the weights on $\Re s=1/\log K$, the new terms have factors
$T^{-j}|s|^{2h-j-1}$ with $0\le 2h\le j$. For $|s|\le1$ these
are $O_j(|s|^{-1})$ since $T\ge\log K$, and for $|s|>1$ the
Gaussian ensures integrability. Thus the proof of
Section~\ref{sec:sumB} applies before taking absolute values
in the Hecke index. The residue polynomial below is kept exact
when defining this remainder.
Consequently
\begin{align*}
 \mathbb E_K[\lambda_f(r)A_RA_S]
 &=\frac{4c_qT\chi_D(r)}{\sqrt r}
  \sum_{uv=r} D_{R,S,K}\left(\frac{\log u}T,\frac{\log v}T\right)
  +O_{\eta,\varepsilon}(K^{-1/2+\varepsilon}q\sqrt r),\\
 D_{R,S,K}(U,V)&=D_{R,S}(U,V)+o(1),\\
 D_{R,S}(U,V)&=\int_0^{1-U}R(1-U-y)S(1-V-y)\,dy .
\end{align*}
The convergence on the second line is coefficientwise in bounded
degree. To verify it, the sum to evaluate for each $u,v$ is
$\sum_{(m,q)=1} V_R(um)B_S(vm)/m$. Put
$Z_q(s)=\zeta(s)\prod_{p\mid q}(1-p^{-s})$. For a monomial
$(\log m/T)^b$ in $B_S(vm)$ the Mellin integrand contains
$(-1/T)^b Z_q^{(b)}(1+s)$. Shift to an arbitrarily far fixed
left line as in Section~\ref{sec:PoissonB}. On $\Re s=-C$, $C>1$,
differentiation of the finite factor costs at most
$\tau(q)q^{C-1}(1+\log q)^b$, absorbed by $(u/K)^C$ and the
Gaussian. Define $D_{R,S,K}$ by the residue divided by $c_qT$.
In this residue set $z=Ts$. Then $D_K(z/T)\to e^z$ and
$Z_q(1+z/T)/(c_qT)\to 1/z$ coefficientwise as Laurent series.
For the latter, the logarithmic derivatives of order $h\ge1$
of the finite factor at one cost
$O_h(\sum_{p\mid q}(\log p)^h/(p-1))
 =O_h((1+\log\log(3q))^h)$ by splitting at $\log(3q)$.
The same convergence holds after differentiating in $z$.
The term from $r_j y^j$ and $(\log m/T)^b$ is thus governed by
\[
 \operatorname*{Res}_{z=0}
 \frac{j!b!e^{(1-U)z}}{z^{j+b+2}}
 =\int_0^{1-U}(1-U-y)^j y^b\,dy ,
\]
which proves the formula for $D_{R,S}$. Keeping the exact residue
polynomial until after summation avoids multiplying its errors by
the absolute mass of the mollifier coefficients.

For the mollification, write $x_m^{(g)}=x_m[w]$ with $w(t)=g(at)$,
using the notation of Section~\ref{sec:mollifier}. The two generating functions needed are
\begin{align*}
 F_g(s)&=\sum_{m\in\mathcal S}\frac{x_m^{(g)}}m m^{-s/T},\\
 F_{g,G}(s,t)&=\sum_{m,n\in\mathcal S}
 \frac{x_m^{(g)}x_n^{(G)}}{mn}\sum_{b\mid(m,n)}b
       \sum_{uv=mn/b^2} u^{-s/T}v^{-t/T}.
\end{align*}
For the next two limits, take Taylor coefficients at zero through
any fixed total degree. With $h=Jg$, $j=J^2g$, $H_1=JG$ and
$J_1=J^2G$, we claim
\begin{align}
 \frac{F_g(s)}{c_Q T}
 &=\int_0^a(g+sh)\,dx+o(1),\label{eq:rankF1}\\
 \frac{F_{g,G}(s,t)}{c_Q T}
 &=\int_0^a(g+(s+t)h+stj)(G+(s+t)H_1+stJ_1)\,dx+o(1).
 \label{eq:rankF2}
\end{align}

Here are details of the coefficient limits. Extend the profiles by
zero above $a$. At a prime $p\nmid Q$ with $p\le X$ put
$l_p=\log p/T$, $b_p=e^{-s l_p}$, $d_p=e^{-t l_p}$. The second
matrix before changing variables is
\[
 \begin{pmatrix}
 1&(b_p+d_p)/p\\
 (b_p+d_p)/p&(p+b_p^2+b_pd_p+d_p^2)/p^2
 \end{pmatrix}.
\]
Use $V_p^{-1}=\left(\begin{smallmatrix}1&-2/p\\0&1\end{smallmatrix}\right)$ on both indices as in Section~\ref{sec:mollifier} and
include the factors $-p/(p-1)$ from $z$ when an index contains $p$.
In the order $00,10,01,11$ the entries become
\[
 1,\quad b_p^*,\quad b_p^*,\quad
 \frac{p+b_p^2+b_pd_p+d_p^2-4(b_p+d_p)+4}{(p-1)^2},
 \quad b_p^*=\frac{2-b_p-d_p}{p-1}.
\]
The last entry is $1/(p-1)+O(l_p/p^2)$ coefficientwise. The
off-diagonal entries have zero constant term and coefficient norm
$O(l_p/p)$ in the truncated Taylor ring. For the first moment
the entry at exponent one becomes
$(2-b_p)/(p-1)=1/(p-1)+(1-b_p)/(p-1)$.

In either expansion sum the primes giving $1/(p-1)$ as a common
squarefree integer $d$ of weight $1/\varphi(d)$. All other chosen
primes carry factors of positive degree, so there are at most as
many as the truncation degree. Their absolute coefficient masses
sum to $O(1)$ by $\sum_{p\le X}l_p/p\ll1$. Terms involving
$O(l_p/p^2)$ have total size $O(H_Q(X)/T)$. We may drop the
requirements that the remaining chosen primes be distinct and
coprime to $d$ at a cost $o(c_Q T)$, writing ordered prime sums
divided by the appropriate factorials. Indeed
$\sum_{p\le X}(l_p/p)^2\ll T^{-2}$, and restricting to $p\mid d$
costs at most $H_Q(X)/(p-1)$ in the $d$-sum, while
$\sum_{p\le X}l_p/(p(p-1))\ll1/T$.

By the estimate for $H_Q$ in Section~\ref{sec:mollifier}, the common
variable $x=\log d/T$ with measure
$1/(c_Q T\varphi(d))$ tends to Lebesgue measure on $[0,a]$.
The measures placing mass $l_p/(p-1)$ at $l_p$ also tend to
Lebesgue measure on this interval by Mertens' estimate. The omitted
primes cost $O_P((1+\log\log(3q))/T)$. These convergences hold for
each fixed product of the measures. The zero extensions give only
hyperplanes of discontinuity of limiting measure zero.

For a single index of the second moment the resulting sum over
additional primes is therefore the operator exponential of
\[
 g(x)\longmapsto
 \int_0^{a-x}\frac{2-e^{-su}-e^{-tu}}u g(x+u)\,du .
\]
Indeed the $k$th power divided by $k!$ is the integral over $k$
ordered additional prime variables with the factorial just obtained.
Since $J^k g(x)=\int_0^{a-x}u^{k-1}g(x+u)\,du/(k-1)!$ for $k\ge1$,
the operator inside the exponential is
$\log(1+sJ)+\log(1+tJ)$ as a formal series. Exponentiating gives
$(1+sJ)(1+tJ)$ on each index separately. For the first moment the
kernel has numerator $1-e^{-su}$, giving just $1+sJ$.
This proves \eqref{eq:rankF1}--\eqref{eq:rankF2}.

All Hecke indices in the mollified moments are $O_{P,\mathcal C}(X^2)$.
Since $X=(Kq)^a\ll_{C_0',a}K^{a(1+\delta)}$ and
$a(1+\delta)<(1-2\delta)/3$, both $q^2X^2\ll K^{1-\eta}$
and $q^{4/3}X^2\ll K^{2/3-\eta}$ hold for some $\eta>0$.
The summed trace errors are $O_\eps(K^{-1/3+\eps}q^{2/3}X)=o(1)$
by the aggregate estimate and the coefficient bound in
Section~\ref{sec:mollifier}. At primes in $P$ the
local factors from $\mathcal C T_P$ and $\mathcal C T_P^2$ in the first and second
moments are $\langle \mathcal C\rangle_P$ and
$\langle \mathcal C\rangle_P c_Q/c_q$ at zero shifts, respectively, by
Section~\ref{sec:mollifier}. Every derivative hitting one of these factors
gives $O_{P,\mathcal C}(1/T)$, since only bounded indices occur there.
The limits \eqref{eq:rankF1}--\eqref{eq:rankF2} show that such
terms, and the coefficientwise errors in the residues, are negligible
after normalization.

It remains to apply $R(1+\partial_s)$ in \eqref{eq:rankF1} and
$D_{R,S}(-\partial_s,-\partial_t)$ in \eqref{eq:rankF2}, evaluating
at zero. The former gives $m(g,R)$. For clarity, write
$D_{ik}=(-1)^{i+k}\partial_U^i\partial_V^kD_{R,S}(0,0)$,
$R_1=R(1)$, $R'_1=R'(1)$, and similarly for $S$. Differentiating
$\int_U^1R(y-U)S(y-V)\,dy$ gives
\begin{align*}
 D_{00}&=\int_0^1 RS, &
 D_{10}+D_{01}&=R_1S_1, &
 D_{11}&=\int_0^1 R'S',\\
 D_{20}+2D_{11}+D_{02}&=R'_1S_1+R_1S'_1, &
 D_{21}+D_{12}&=R'_1S'_1, &
 D_{22}&=\int_0^1 R''S'' .
\end{align*}
For example, the boundary terms in $D_{11}$ and $D_{22}$ are
$R(0)S'(0)$ and $-R(0)S'''(0)+R'(0)S''(0)$, both zero by common
parity. In the product on the right of \eqref{eq:rankF2}, the
coefficients paired with these six quantities are respectively
$gG$, $gH_1+hG$, $gJ_1+jG$, $hH_1$, $hJ_1+jH_1$ and $jJ_1$.
Integrate in $x$ using
\[
 \int_0^a hH_1
 =h(0)J_1(0)-\int_0^a gJ_1
 =j(0)H_1(0)-\int_0^a jG .
\]
Use the first expression for the coefficient $R_1S'_1$ and the
second for $R'_1S_1$. The other boundary products follow from
$(hH_1)'=-gH_1-hG$ and $(jJ_1)'=-hJ_1-jH_1$. Integrating
$\int R'S'$ by parts in the two respective ways now gives the
asserted mixed moment.
\end{proof}

\subsection{Optimization over the derivative orders}

Kowalski, Michel and VanderKam \cite[\S8.3]{KMV} propose
optimizing the polynomial in the derivatives at fixed degree and
parity, with one optimal mollifier for each polynomial. Allowing
each monomial its own profile will let us prescribe every
coefficient of the polynomial in the second moment below.

\begin{proof}[Proof of Theorem~\ref{thm:ranktails}]
Choose profiles $g_k$ for $k\in I_n$ and take the sum of
$Y(g_k,y^k)$ over these indices. By Proposition~\ref{prop:rankmom}
its two limiting moments, apart from $\langle \mathcal C\rangle_P$, are
$m$ and $m^2+\|E\|_2^2$ with
\begin{align*}
 U(x,y)&=\sum_{k\in I_n}(J^2g_k)(x)y^k,
 &E&=U_{xx}-U_{yy},\\
 m&=(\partial_y-\partial_x)U(0,1)
   =\int_0^a E(x,1+x)\,dx .
\end{align*}
Here the norm uses Lebesgue measure on $[0,a]\times[0,1]$.
The last identity follows by differentiating
$(\partial_y-\partial_x)U(x,1+x)$ and using
$U(a,y)=U_x(a,y)=0$. Evaluation at $1+x$ is legitimate since
the dependence on $y$ is polynomial.

Every smooth $E(x,y)=\sum_{k\in I_n} e_k(x)y^k$ occurs. Starting
at $k=n$ and descending in steps of two, set
\[
 g_k=e_k+(k+2)(k+1)J^2g_{k+2},\quad g_{n+2}=0 .
\]
This construction preserves vanishing on a neighborhood of $a$.
By Legendre orthogonality the representing function for the linear
functional $E\mapsto m$ is
\[
 E_*(x,y)=\sum_{k\in I_n}(2k+1)P_k(1+x)P_k(y),
 \quad \|E_*\|_2^2=S_n(a).
\]
Thus $m^2/\|E\|_2^2\le S_n(a)$ with equality for $E_*$.
Multiply $E_*$ by a smooth cutoff in $x$ vanishing near $a$ and
tending boundedly to one on $[0,a)$. The quotient still tends to
$S_n(a)$, and each resulting profile is admissible for
the estimate \eqref{fine} after smooth extension to negative arguments.
Indeed the exponent $\log X/\log K=aT/\log K$ stays in a compact
subinterval of $(0,(1-2\delta)/3)$, and the proof of \eqref{fine}
uses only Petersson for the mollifier and so applies to both signs.

For each fixed cutoff write $Y$ for the sum and $\mathcal A$ for
the event in \eqref{eq:rankprob}. By \eqref{fine}, outside harmonic
mass $o(1)$, all the finitely many
mollifiers have modulus at most $(\log K)^{3/2}e^{b(K)\sqrt B/2}$
on its complement. There, on $\mathcal A^c$, we have
$|Y|\ll_n c_Q^{-1}e^{-b(K)\sqrt B/2}=o(1)$, since
$c_Q^{-1}\ll_P 1+B$.
The exceptional set contributes $o(1)$ to $\mathbb E_K[\mathcal C Y]$ by
Cauchy--Schwarz and the bounded second moment. Hence for each
nonnegative polynomial test $\mathcal C$ of positive integral,
\[
 \mathbb E_K[\mathcal C\mathbf 1_{\mathcal A}]
 \ge \langle \mathcal C\rangle_P\frac{m^2}{m^2+\|E\|_2^2}+o(1).
\]
Pass first to the weight limit, then remove the cutoff, and let
$a\uparrow a_\delta$. Approximation by squares of polynomials
extends the bound to nonnegative continuous tests. Taking $\mathcal C=1$
gives the harmonic assertion. Taking $\mathcal C=W_P$ and exhausting the
primes as in Section~\ref{sec:natural} gives the same bound in natural
counting by the $L^2$ approximation of $W$ by $W_P$.

Finally $S_0(a)=a$ and $S_1(a)=(1+a)^3-1$. In the latter case
the optimal profile before cutoff is proportional to $1+x$.
For $\sigma=-1$ we have $T A_1(f)=L'(f\otimes\chi_D,K/2)$
and $T\ge\log K$, proving \eqref{eq:explicitderiv}.
\end{proof}

\clearpage
\part{Hilbert modular forms of arbitrary fixed level}
\section{The family over a totally real field}\label{hilb}
We change notation in this part. The weight parameter $K$ is now
a product, and all finite data are fixed. The trace calculation
is independent of the classical moment formulas above.
Let $F$ be totally real of degree $d$, let $\n$ be a nonzero integral
ideal, and let $\chi$ be a Hecke character with $\chi^2=1$, possibly
trivial. All three are fixed. By a newform we mean a cuspidal
automorphic representation $\rho$ of $\mathrm{PGL}_2(\A_F)$ of exact
conductor $\n$, with holomorphic discrete series of weights
$\bk=(k_v)_{v\mid\infty}$. Equivalently, we count normalized Hilbert
newforms, once each. We use the unitary normalization and finite
$L$-functions. Put
\[
 K=\prod_{v\mid\infty} k_v,\qquad k_v\in 2\Z,\qquad k_v\ge4,\qquad
 \epsilon_\infty=\prod_{v\mid\infty}i^{k_v}.
\]
Twisting by $\chi$ leaves these archimedean representations unchanged.
At a finite place write $a(\sigma)$ for the conductor exponent and
$\epsilon(\sigma)=\epsilon(1/2,\sigma)\in\{1,-1\}$ for the local
root number. It is independent of the nontrivial additive character
because the central character is trivial.

Fix a finite set $S_0$ containing the primes of $\n$, the different,
and the conductor of $\chi$. At $v\in S_0$ prescribe the value of
$\epsilon(\rho_v\otimes\chi_v)$, say $\eta_v$. One may also prescribe
$\epsilon(\rho_v)$ and $a(\rho_v\otimes\chi_v)$, separately at any of
these places. We require \emph{local compatibility}, meaning that at each place there
exists a tempered irreducible generic representation of $\mathrm{PGL}_2(F_v)$ with these data
and $a(\rho_v)=\operatorname{ord}_v\n$. Denote the resulting family
by $\calF_{\bk}$. We assume
\begin{equation}\label{sign}
 \epsilon_\infty\prod_{v\in S_0}\eta_v=1 .
\end{equation}
If this product is $-1$, every central twist in the family vanishes.

\begin{theorem}\label{main}
Under these hypotheses, $\#\calF_{\bk}\asymp K$ for large $K$.
For any real function $h(K)\to+\infty$ put
\[
 b_h(K)=(\log K)^{-1/2}\exp\{-h(K)\sqrt{\log\log K}\}.
\]
Then, through the individual weights satisfying \eqref{sign},
\[
 \liminf_{K\to\infty}
 \frac{\#\{\rho\in\calF_{\bk}:
  |L(1/2,\rho\otimes\chi)|>b_h(K)\}}{\#\calF_{\bk}}
 \ \ge\ \frac14 .
\]
In particular one can take the threshold $(\log K)^{-1/2-\eps}$
for each fixed $\eps>0$, or require simply nonvanishing.
\end{theorem}

All constants implicit in family estimates can depend on the fixed
data. There is no balance condition on the weights. No assumption on
the narrow class group, the residue characteristic, or the common
prime factors of the level and the twist is needed.
The same lower bound holds for any nonempty union of compatible
families, provided every member has positive global sign.
For instance, one may prescribe just the positive global sign,
or add some individual signs. Partition the union into disjoint
families by specifying all local signs and both conductors at
$S_0$. There are finitely many choices, since
$a(\rho_v\otimes\chi_v)\le a(\rho_v)+2a(\chi_v)$ by the local
argument in Section~\ref{loc}. Apply the theorem in each compatible
part and sum the bounds, taking the largest of the finitely
many errors. The assertion is along the weights for which at least
one of these parts satisfies \eqref{sign}.

\begin{corollary}\label{rational}
Let $N$ be fixed and squarefree and let $D$ be a fixed fundamental
discriminant with $N\mid D$. If $(-1)^{K/2}D>0$, the lower limit of
the proportion of normalized newforms in
$S_K^{\rm new}(\Gamma_0(N))$ for which
$|L(f\otimes\chi_D,K/2)|>b_h(K)$ is at least $1/4$.
The same holds in each fixed choice of Atkin--Lehner signs at $p\mid N$.
Here the argument $K/2$ uses classical Fourier coefficients.
\end{corollary}
\begin{proof}
At a prime of $D$, an unramified principal series or an unramified
twist of Steinberg, after twisting by $\chi_{D,p}$, has root number
$\chi_{D,p}(-1)$. In the first case multiply the two local character
epsilon factors for inverse characters. In the second case the two
ramified factors differ by opposite norm shifts, which cancel, and
there are no inertia invariants in the monodromy correction.
These are the local formulas recorded by Schmidt
\cite[\S\S1.1, 3.1--3.2]{Sch}.
All other finite signs are positive. The product of the finite
signs is $\operatorname{sgn}D$ by evaluating the global character at
$-1$. Both unramified twists of Steinberg occur as local options,
and their signs are opposite. Now apply Theorem~\ref{main}.
\end{proof}

\begin{corollary}\label{hilbertlocal}
In Theorem~\ref{main} one may in addition condition on a fixed
box of normalized Hecke eigenvalues of $\rho$ at finitely many
places outside $S_0$, each interval in $[-2,2]$ having nonempty
interior. More generally for a nonnegative continuous test $G$
at such a set $P$, the limiting mean of $G$ is $\nu_P(G)$ and
the lower limit with the event inserted is at least $\nu_P(G)/4$.
Here $\nu_P$ is the product of $w_q\,d\mu_{\rm ST}$ with $q$
the respective residue cardinalities, as in Section~\ref{intro}.
\end{corollary}
\subsection{Context and method}
At fixed weight and growing prime level, Trotabas
\cite[Th\'eor\`emes~1.1 and~1.3]{Tro} gives nonvanishing bounds
in ordinary and harmonic counting.
Wei, Yang and Zhao \cite[Corollary B and Theorems C, E]{WYZ} prove
a one-fifth bound for the untwisted full-level family, as well as a
prime-level result and estimates with varying parameters. Their
first and second relative traces are our starting point. The
adelic Petersson kernel is used as in Knightly and Li \cite{KL}.
Our fixed-level result gives a one-quarter bound after
restricting to compatible signs at arbitrary prime powers. It
does not address uniformity as the level varies. At level one over
$\Q$ the earlier one-fifth result of Balkanova and Frolenkov
\cite[Theorem 1.1]{BF} provides another point of comparison.
We extend the two shifts of Section~\ref{sec:lat} to ideal lattices,
using product bounds in the field and its trace dual. The elementary
absolute estimate already gives one fifth. Cancellation in the
regular terms raises this to one quarter. We also adapt the squarefree
inversion and smoothing of Section~\ref{sec:mollifier}.

The analytic assertion behind the improvement is
Proposition~\ref{prop:quarter}. For the normalized regular term
$\mathcal R(\m)$ in the Hecke-weighted second moment it gives
\[
 \sum_{\substack{\N\m\le R\\(\m,S)=1}}
 \frac{|\mathcal R(\m)|}{\sqrt{\N\m}}
 \ll_\eps K^{-1/3+\eps}\sqrt R,\qquad R\le K^{2/3},
\]
where $S$ is any fixed set containing $S_0$. A mollifier of length
$X=K^\theta$ needs this sum up to $X^2$. The saving holds for
$\theta<1/3$, and the limiting lower bound from the two moments
is $\theta/(1+\theta)$. The absolute estimate in
Proposition~\ref{traces} gives the same argument for $\theta<1/4$
without Section~\ref{sec:quarter}.

The change of variable $\pi=\rho\otimes\chi$ makes the desired value
an ordinary central value. It would be insufficient to include all
$\pi$ of the new conductor. They need not twist back to level $\n$.
Instead we impose the two sets of local conditions on a common
one-dimensional subspace. At conductor one the construction uses
a uniform limit on the tempered spectrum. We take the weight limit
for each fixed test before improving this approximation. Throughout
the proof, every $\pi$ under consideration is tempered at all finite
places by Blasius \cite[Theorem 1]{Bl}, since the weights are of the
same parity. This includes the representations entering through
the approximating local tests, whose conductors can differ from
those of the prescribed family. Twisting and twisting back are inverse operations on
the representations. In particular possible quadratic self-twists
do not affect the count.

\section{Local conditions on a single line}\label{loc}
This section is local. Suppress the place, write $q$ for the residue
cardinality, $\varpi$ for a uniformizer and $G=\mathrm{PGL}_2(F_v)$.
Write
\[
 a(y)=\begin{pmatrix}y&0\\0&1\end{pmatrix},\quad
 n(x)=\begin{pmatrix}1&x\\0&1\end{pmatrix},\quad
 w=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad w_j=a(\varpi^{-j})w .
\]
Give the maximal compact subgroup volume one and take $d^\times y$
of mass one on $\OO_v^\times$. Use an additive character $\psi^0$
of conductor $\OO_v$. In a tempered Kirillov model take the
invariant norm $\int|W(y)|^2\dx y$, where $W(y)=W(a(y))$.
Let $h_0=\1_{\OO_v^\times}$ and let $P_0$ be orthogonal projection
onto this unit vector. Let $e_r$ be normalized averaging over
$K_0(\p^r)$, the matrices in the maximal compact with lower left
entry in $\p^r$.

For generic representations with unramified central character,
Nelson \cite[Theorem~4 and Corollary~5]{Nelson} constructs a
projector onto the newvector line for any prescribed conductor
exponent at least three. Here we need tests for a representation
and its twist, including their signs and the small conductors.
To multiply these tests we make them act on a common line.

\begin{lemma}\label{localtest}
On all irreducible tempered representations $\sigma$ of $G$ there
are compactly supported smooth tests acting as $A(\sigma)P_0$,
$0\le A\le1$, approximating uniformly the indicator of any specified
conductors and signs for $\sigma$ and $\sigma\otimes\chi_v$,
provided one of the conductors is fixed. The supports of the
spectral functions lie in a common bounded conductor range.
For $r\ge2$ the multiplier $\1_{a(\sigma)\le r}$ is available exactly.
\end{lemma}
\begin{proof}
Let $U$ multiply a Kirillov function by $\1_{\OO_v^\times}$.
It is the difference of the normalized unipotent averages over
$\OO_v$ and $\varpi^{-1}\OO_v$. These are compactly supported
measures. Every use below includes convolution with a smooth
test, hence gives a smooth test.

For the dimension formula in local newform theory we use
Schmidt \cite[Theorem~1.2.1(ii)]{Sch}, who refers to Casselman
and Deligne. We also use Schmidt's description of the newvector
in the Kirillov model and of its Atkin--Lehner eigenvalue
\cite[\S2.4 and Theorem~3.2.2]{Sch}.
Write $c=a(\sigma)$ and normalize the newvector $W_0(1)=1$.
It vanishes in negative valuations and is constant on unit cosets.
At $c\ge2$ it is $h_0$. At $c=1$ its values at $\varpi^j$, $j\ge0$,
are $(\delta/q)^j$ for $\delta=\pm1$. At $c=0$ they are $u_j$ with
$u_{-1}=0,u_0=1$ and
$u_{j+1}=b u_j-q^{-1}u_{j-1}$,
$b=\lambda_\sigma(\p)q^{-1/2}$. Put
$W_j=\sigma(a(\varpi^{-j}))W_0$. The vectors $W_j$ for
$0\le j\le r-c$ span the $e_r$ space if $r\ge c$, by invariance,
their triangular values, and the dimension formula. Otherwise that
space is zero. The Fricke operator $w_c$ acts on $W_0$ by
$\epsilon(\sigma)$. In particular
\[
 h_0=\begin{cases}
 W_0-bW_1+q^{-1}W_2&c=0,\\
 W_0-\delta q^{-1} W_1&c=1,\\
 W_0&c\ge2.
 \end{cases}
\]
The operator $U$ alone retains all functions supported on the units.
But $U W_j=0$ for $j>0$ and $U W_0=h_0$, so $Ue_rU$ has image in
$\C h_0$. If $c\le r$ and $r\ge2$, the displayed expressions also
give $e_r h_0=h_0$. Since $Ue_rU$ is self-adjoint and vanishes for
$c>r$, the test $E_r=Ue_rU$ acts as $\1_{c\le r}P_0$.

Put $D_q=1-q^{-2}$ and set
\[
 E_1=D_q^{-1}Ue_1U,\qquad V=D_q^{-1}U\delta_{w_1}e_1U ,
\]
with $\delta_g$ the point mass at $g$. At $c=1$ the multipliers
are $1$ and $\epsilon(\sigma)$ since $\|W_0\|^2=D_q^{-1}$.
At $c=0$ the Gram matrix of $W_0,W_1$ is
$N_0\left(\begin{smallmatrix}1&x\\ x&1\end{smallmatrix}\right)$,
where $x=b/(1+q^{-1})$ and $N_0^{-1}=D_q(1-x^2)$.
Indeed summing the recurrence against $u_j$ gives
$\sum_{j\ge0}u_ju_{j+1}=x\sum u_j^2$, and squaring the recurrence
gives the second identity. Since $w_1$ interchanges $W_0,W_1$
and $U$ sends them to $h_0,0$, the projection of $h_0$ is
\[
 e_1h_0=\frac{W_0-xW_1}{N_0(1-x^2)}
       =D_q(W_0-xW_1).
\]
This gives multipliers $1,-x$ for $E_1,V$, respectively. Both operators
vanish for $c>1$. As $|x|\le2\sqrt q/(q+1)<1$, the convolution
polynomials
\[
 E_1-V^{2m},\qquad V^{2m}(E_1+\eta V)/2
\]
converge uniformly to the multipliers for $c=0$ and
$(c,\epsilon)=(1,\eta)$, respectively. For $r\ge2$ use
$D_r'=E_r-E_{r-1}$ and
$D_r'(\delta_1+\eta\delta_{w_r})D_r'/2$ for exact conductor and sign.
Every displayed approximating multiplier lies in $[0,1]$.

For the twisted condition replace a local test $f(g)$ by
$\chi_v(\det g)f(g)$. Under the isometry
$W(y)\mapsto\chi_v(y)W(y)$ to the twisted Kirillov model, the
projection line pulls back to $\chi_v h_0$. Conjugate on the two
sides by multiplication by $\chi_v h_0$ to recover $P_0$.
This multiplication is a compact unipotent average by additive
Fourier inversion of the locally constant compactly supported function
$\chi_v h_0$ in the additive variable. More explicitly the
multiplication operator $M$ is self-adjoint, and
$M(\chi_v h_0)=h_0$. Hence $M P_{\chi_v h_0} M=P_0$, where
$P_{\chi_v h_0}$ denotes the orthogonal projection onto the line
spanned by $\chi_v h_0$. Compose the tests by convolution.

For clarity, if $a(\chi_v)=r>0$, then
$a(\sigma\otimes\chi_v)\le c+2r$. Indeed integrate
$\chi_v(x)\sigma(n(x))W_0$ over $\varpi^{-r}\OO_v^\times$
with additive measure. Evaluation at $1$ is a nonzero primitive
Gauss sum. For $g=\left(\begin{smallmatrix}a&b'\\c'&d'\end{smallmatrix}\right)
\in K_0(\p^{c+2r})$, the change
$x'=(ax+b')/(c'x+d')$ preserves this annulus. Both $a,d'$ are
units and $c'x,b'/x\in\p^r$, so $x'/x\equiv a/d'\pmod{\p^r}$.
The Jacobian has absolute value $|\det g/(c'x+d')^2|_v=1$ and
the inverse substitution preserves the annulus as well. Since
$a/d'\equiv\det g/(d')^2\pmod{\p^r}$, quadraticity gives
$\chi_v(x'/x)=\chi_v(\det g)$ even in residue characteristic two.
The matrix $n(-x')gn(x)$ has zero upper right entry, lower left
entry $c'$ and diagonal entries $\det g/(c'x+d'),c'x+d'\in\OO_v^\times$.
Hence it lies in $K_0(\p^c)$.
Thus the integral is fixed at the asserted level in the twist.
For unramified $\chi_v$ the conductor is unchanged.
This bound in both directions permits finite summation over any
unspecified conductor, or insertion of an exact upper cutoff $E_R$,
$R\ge2$, common to all approximants. Indeed if one conductor
equals $c_*$ we may bound both by $R=\max(2,c_*+2a(\chi_v))$.
Use this same $R$ for all pairs of conductors under consideration.
The three multipliers for conductor zero and the two signs at
conductor one sum exactly to $E_1$. Adding the higher conductor and
sign multipliers gives $E_R$. For the joint conditions multiply
the two partitions on the common line. Summing over any selection
of pairs therefore gives a multiplier between zero and one, with
error tending to zero uniformly since the number of pairs is fixed.
\end{proof}

Let $\mu_v$ be group Plancherel measure. A locally compatible set
of the indicated kind has positive measure. Discrete series have
positive formal degree. In a tempered principal series
$\xi\boxplus\xi^{-1}$ the conductor and sign are
$2a(\xi)$ and $\xi(-1)$, respectively. Both are constant under
unitary unramified variation of $\xi$, also after a fixed quadratic
twist. The image of the circle in the tempered dual has positive
Plancherel measure. The two cases $\xi^2|_{\OO_v^\times}\ne1$
and $\xi^2|_{\OO_v^\times}=1$ are covered by De la Mora
\cite[Theorems~28 and~30]{Mora}, respectively, with no restriction
on the residue characteristic. For group Plancherel inversion
we use De la Mora \cite[Theorem~1]{Mora} and Waldspurger's
account of Harish-Chandra's formula \cite[\S VIII.1]{Wal}.
Finiteness on bounded conductor sets follows by integrating the
trace of $e_R$. Consequently the scalar of a local test can be
integrated over this set. Write
\[
 B(f)=\int f(a(y))\dx y,\qquad B^w(f)=\int f(a(y)w)\dx y .
\]
\begin{lemma}\label{localscalar}
Suppose $\sigma(f)=A(\sigma)P_0$ as above. Then
\[
 B(f)=f(1)=\int A\,d\mu_v,\qquad
 B^w(f)=\int \epsilon(\sigma) A(\sigma)\,d\mu_v(\sigma).
\]
For $\delta=1,w$, write $B^\delta=B,B^w$, respectively.
If $db$ gives $\OO_v$ mass one, then
\begin{align}
 \int f(a(y)\delta n(b))\psi^0(b)\dd b\dx y
    &=\zeta_v(1) B^\delta(f),\label{localWT}\\
 \int f(n(b))\psi^0(b)\dd b&=\zeta_v(1) B(f).\label{localWW}
\end{align}
\end{lemma}
\begin{proof}
With inner product linear in the first variable, inversion gives
\[f(g)=\int A(\sigma)\langle\sigma(g^{-1})h_0,h_0\rangle\,d\mu_v.\]
For $g=a(y)$ the coefficient equals $\1_{\OO_v^\times}(y)$.
Let $P(W)=\int W(y)\dx y$. The relation
$\sigma(w)W_j=\epsilon(\sigma)W_{-c-j}$, with the same definition
of translates for negative subscripts, shows that
$P(\sigma(w)h_0)=\epsilon(\sigma)P(h_0)=\epsilon(\sigma)$.
Indeed $P(W_j)=P(W_0)$ for every integral $j$ by dilation
invariance, so this follows by applying $P$ to the three formulas
for $h_0$.
The $L^1(d^\times y)$ norms here are uniformly bounded, since the
newvector at valuation $j\ge0$ is bounded by $(j+1)q^{-j/2}$.
This justifies integration of the matrix coefficients and proves
the first two assertions. For the remaining integrals one can first
fix $b$ and integrate in $y$ on the spectral side with the same
bound. On the group side the map $(y,b)\mapsto a(y)\delta n(b)$
identifies its domain with the closed upper triangular subgroup
or a Weyl translate of it. Thus a compact support condition there
makes the original double integral absolutely convergent. For \eqref{localWT}, the coefficient at
$g=a(y)\delta n(b)$ is
\[
 \int_{\OO_v^\times}\psi^0(-bu)
    [\sigma(\delta^{-1}a(y^{-1}))h_0](u)\dx u .
\]
Integrate first in $y$, using $\delta^{-1}a(y^{-1})=a(y)\delta^{-1}$
for $\delta=w$. The result is $1$ or $\epsilon(\sigma)$ times
$\int_{\OO_v^\times}\psi^0(-bu)\dx u$. This last function has
compact support in $b$, and its Fourier integral against
$\psi^0(b)$ equals $\zeta_v(1)$ since $d^\times u=\zeta_v(1)\,du$
on the units. The same calculation without $y$ gives
\eqref{localWW}.
\end{proof}

\section{Three moments in a common normalization}\label{mom}
Let $S\supseteq S_0$ be any fixed finite set of finite primes.
Outside $S$ we sum over unramified representations, and at $S$
over bounded conductors. In formulas with a test $A=\prod_{v\in S}A_v$,
only its support is summed. At $v\in S$ take tests $f_v$ as in
Lemma~\ref{localscalar}. Define
\[
 B=\prod_{v\in S} B(f_v),\qquad B^w=\prod_{v\in S} B^w(f_v),
 \qquad B_+=B+\epsilon_\infty B^w .
\]
Thus $B_+$ is twice the integral of $A$ on the positive global sign
part of the local parameter space. Put
\[
 L_S(\pi)=L^S(1/2,\pi),\quad
 Z_S=\prod_{v\in S}\zeta_v(1),\quad
 \kappa_S=\Res_{s=1}\zeta_F^S(s),\quad
 W_S(\pi)=L^S(1,\Ad\pi)/\zeta_F^S(2).
\]
A superscript $S$ deletes the factors at $S$. All these $L_S(\pi)$
are real by self-duality.

Use the usual additive character $\psi$ of $\A_F/F$ with real
component $\e^{2\pi i x}$. Use self-dual additive measure, finite
multiplicative measure of unit mass on the units, and $dy/|y|$
at real places. In particular our multiplicative volume of
$\OO_v^\times$ is one even at the different, where the convention
of \cite[\S1.4.4]{WYZ} gives $q_v^{-d_v/2}$ for different exponent
$d_v$. Write $D$ for the absolute field discriminant.
Let $\Delta$ be the finite idèle of inverse different, with
$\Delta_\infty=1$. Thus $\psi_v^0(x)=\psi_v(\Delta_v x)$ has
conductor $\OO_v$. Write $C_F=F^\times\backslash\A_F^\times$.

For a unit automorphic vector $\phi_\pi$ on the chosen line define
\[
 {\cal W}(\phi_\pi)=\int_{F\backslash\A_F}
  \phi_\pi(n(b)a(\Delta))\overline{\psi(b)}\dd b,\qquad
 {\cal P}(\phi_\pi)=\int_{C_F}\phi_\pi(a(y))\dx y.
\]
At infinity use a lowest weight vector, at $S$ use $h_0$ relative
to $\psi_v^0$, and elsewhere the spherical line. Normalizing local
Whittaker functions at $a(\Delta_v)$ amounts to evaluating the
$\psi_v^0$ model at $1$. Indeed changing the character to $\psi_v$
replaces $W(y)$ by $W(\Delta_v^{-1}y)$. Put $l_v=k_v/2$ and
\[
 g_{\bk}=\prod_{v\mid\infty}\frac{\Gamma(l_v)}{(2\pi)^{l_v}},
 \qquad e_\infty=\exp(-2\pi d),\qquad
 c_{\bk}=\prod_{v\mid\infty}\frac{k_v-1}{4\pi}
                       \frac{(4\pi)^{k_v}}{\Gamma(k_v)} .
\]
The Fourier expansion and unfolding the Mellin integral give
\begin{equation}\label{coeff}
 {\cal W}(\phi_\pi)=\rho_\pi e_\infty,\qquad
 {\cal P}(\phi_\pi)=\rho_\pi g_{\bk} L_S(\pi)
\end{equation}
with the same scalar $\rho_\pi$. In fact the real Whittaker
function is $\1_{y>0}y^{l_v}e^{-2\pi y}$, and at the good finite
places the values are $q^{-j/2}\lambda_\pi(\p^j)$ for $j\ge0$.
At $S$ the Mellin integral at zero is one. Unfold first in a right
half-plane, then continue to zero by cuspidality. This is the
calculation of Wei, Yang and Zhao \cite[\S3.1]{WYZ} with the
indicated local vectors.

Define positive masses and an unnormalized sum by
\[
 d_S(\pi)=\frac{|\rho_\pi|^2}{\sqrt D\, Z_S c_{\bk}},
 \qquad {\cal E}_S(A;Y)=\sum_{\pi}d_S(\pi)A(\pi)Y(\pi).
\]
The notation includes the restriction to weight $\bk$. Write
$m=\N\m$ for an integral ideal $\m$ prime to $S$ and $\tau(\m)$ for
its number of divisors.

\begin{proposition}\label{traces}
For $1\le m\le K$, uniformly with the local tests fixed, one has
\begin{align}
 {\cal E}_S(A;\lambda_\pi(\m))
 &= B\1_{\m=\OO_F}+O_\eps\big(K^{-3+\eps}m^{3/2+\eps}\big),
       \label{ww}\\
 {\cal E}_S(A;\lambda_\pi(\m)L_S)
 &= B_+m^{-1/2}+O_\eps\big(K^{-3/2+\eps}m^{5/2+\eps}\big),
       \label{wt}\\
 {\cal E}_S(A;\lambda_\pi(\m)L_S^2)
 &=2\kappa_S\frac{\tau(\m)}{\sqrt m}
   \left[B_+\left(\log K-\tfrac12\log m\right)+C_{\bk,f}\right]
   +{\cal R}(\m),\label{tt}\\
 |{\cal R}(\m)|&\ll_\eps K^{-1/2}m^{1/2+\eps}.\label{abstt}
\end{align}
Here $C_{\bk,f}=O_f(1)$ is independent of $\m$. Implied constants
can also depend on $F,S$ and the local test functions.
\end{proposition}

\subsection{Kernel and measures}
Give the maximal compact subgroup volume one at finite places.
At the real places we use the normalized discrete series
projector of Wei, Yang and Zhao \cite[\S2.1, (2.1)]{WYZ} and
Knightly and Li \cite[(16)]{KL},
\[
 f_k\begin{pmatrix}a&b\\c&d'\end{pmatrix}
 =\frac{k-1}{4\pi}
   \frac{(2i)^k\det(g)^{k/2}\1_{\det g>0}}
   {(-b+c+i(a+d'))^k}.
\]
Here the numerator is understood as zero for negative determinant.
We choose the real Haar measure for which the formal degree is
$(k-1)/(4\pi)$ as in \cite[\S3.2 and (16)]{KL}. At $v\notin S$ use $q^{-r/2}$ times the
characteristic function of matrices integral of determinant
valuation $r=\operatorname{ord}_v\m$ up to scalar. With trivial
central character this is the test of
\cite[Proposition~4.4]{KL} multiplied by $q^{-r/2}$. For Satake
parameters $\alpha,\alpha^{-1}$ that factor cancels $q^{r/2}$
in the spherical eigenvalue, leaving
$\sum_{j=0}^r\alpha^{2j-r}=\lambda_\pi(\p^r)$.
Write $f$ for the product. On $\mathrm{PGL}_2$ use the product Haar
measure, with counting measure on rational points. The kernel is
\begin{equation}\label{kernel}
 \sum_{\gamma\in G(F)} f(g_1^{-1}\gamma g_2)
 =\sum_\pi A(\pi)\lambda_\pi(\m)
       \phi_\pi(g_1)\overline{\phi_\pi(g_2)} .
\end{equation}
Here $G$ denotes the global group. This is the kernel of
\cite[Proposition 4.1 and \S5]{KL}, \cite[(2.5)--(2.6)]{WYZ}.
To check the finite invariance in \cite[Proposition~4.1]{KL},
at $v\in S$ choose $R\ge2$ above the conductors on the support
of $A_v$. By the formulas for $h_0$ in Lemma~\ref{localtest},
this vector is $K_0(\p_v^R)$-fixed there. Hence $e_R*f_v*e_R$
and $f_v$ act identically on every tempered representation,
including those where $A_v=0$. By Plancherel their difference
has zero $L^2$ norm, hence vanishes everywhere by local constancy.
It follows that $f_v$ is
bi-invariant under $K_0(\p_v^R)$ and in particular under
$K_1(\p_v^R)$. The other finite factors are spherical.
All the archimedean weights exceed two. Thus
\cite[Proposition~4.1]{KL} applies with trivial central character.
It annihilates the orthogonal complement of the space of holomorphic
cusp forms of the given weights and finite invariance. This space
is finite dimensional. By multiplicity one and the local rank-one
actions, each representation in the image supplies exactly the
displayed scalar and line. For local uniform convergence of the
left side one can majorize on compact sets by a constant times
a compact finite support condition on $\gamma$ and
$\prod_{v\mid\infty}(\|\gamma_v\|_{\rm Frob}/
\sqrt{|\det\gamma_v|})^{-k_v}$. This bound is integrable for
$k_v>2$ by Cartan integration. It changes by at most a fixed
factor under small right translations, with the finite support
enlarged. Disjoint small right neighborhoods of the rational
points therefore give summability. This also gives a pointwise
kernel identity from the operator identity.

Apply the two coefficient functionals, one on each side, conjugating
the one in the second variable. We call the three cases $WW,TW,TT$
in that order, where $T$ denotes the split torus period.
By \eqref{coeff} we must divide their geometric sides by
\begin{equation}\label{divisions}
 \sqrt D\,Z_S c_{\bk}\ \cdot\
       (e_\infty^2,\ g_{\bk}e_\infty,\ g_{\bk}^2),
\end{equation}
respectively. We give details of the estimates since it is important
that $S$ may include arbitrary local tests as in Lemma~\ref{localtest}.

Here is the measure calculation common to all three divisions.
If $d_v$ is the different exponent, then $\vol(\OO_v,db)=q_v^{-d_v/2}$
for self-dual measure. Consequently $b=\Delta_v u$ converts $db$
to $|\Delta_v|_v^{1/2}$ times the additive measure assigning mass
one to $\OO_v$. The product of these factors over $S$ is $\sqrt D$.
At each $v\in S$ a special cell in either Fourier trace has just
one surviving additive integral, producing one $\zeta_v(1)$ by
\eqref{localWT} or \eqref{localWW}. In the torus square the same
$\sqrt D$ will come from Fourier inversion, while division by
$Z_S$ converts the residue of the full Dedekind zeta function to
$\kappa_S$.

We use the following counting observation. If $t\ne0$ belongs to
$\fb^{-1}\m^{-1}$ for a fixed integral $\fb$, a box $|t_v|\le H_v$
has no such point unless $m\prod H_v\gg_{\fb}1$. The number of
points is then $O_{\fb}(m\prod H_v)$. Indeed the norm of a
nonzero difference is at least $1/(\N\fb\,m)$. Subdividing one
coordinate into intervals short enough that two points violate
this lower bound proves the estimate. At a fixed exceptional place
a fixed compactly supported function in every absolute estimate
may be dominated by a finite sum of spherical tests of fixed
exponents with fixed constants. One thus replaces $\m$ by one
of finitely many fixed multiples. The finite translation by
$a(\Delta)$ is also fixed.

\section{The two traces with a Fourier coefficient}\label{first}
For the real calculations we use
\begin{equation}\label{fourier}
 \int_{\R}(a+ix)^{-k}\e^{2\pi i b x}\dd x
   =\frac{(2\pi)^k}{\Gamma(k)}b^{k-1}e^{-2\pi a b}\1_{b>0}
 \qquad(\Re a>0,\ k\ge2).
\end{equation}
This follows by Fourier inversion of the gamma integral.

\subsection{Two Fourier coefficients}
The upper triangular cell, after unfolding the rational unipotent
translations, forces the diagonal ratio to be $1$ by orthogonality
on $\A_F/F$. Indeed a ratio $z\in F^\times$ scales one additive
variable by $z$, leaving a character of frequency $1-z$ in the other
integration. The surviving integral has local integrand
$f_v(n(b/\Delta_v))\psi_v(b)$. At a good prime the integral for
$r>0$ vanishes. In fact an integral lift must have scalar valuation
$r/2$, and the integral of the character over
$\p^{-r/2}$ vanishes if $r/2$ is a positive integer.
For $r=0$ it is one. At $S$ the substitution $b=\Delta_v u$
costs $|\Delta_v|_v^{1/2}$ relative to measure of mass one on
$\OO_v$. Now use \eqref{localWW}. At a real place
$f_k(n(b))=f_k(1)(1+ib/2)^{-k}$. Thus \eqref{fourier} gives
$f_k(1)(4\pi)^k e^{-4\pi}/\Gamma(k)$ there and the product is
$c_{\bk}e_\infty^2$. These terms give the
diagonal in \eqref{ww}. Absolute integration of the upper
triangular cell before orthogonality is justified by compact
finite support of the diagonal ratio and, at infinity, the bound
$O_k(z^{k/2}(1+z)^{1-k})$ for $z>0$ after integrating the
unipotent variable. Summing over the resulting unit translates
converges by the unit theorem.

For the open cell write the unfolded matrix, suppressing fixed
finite translations, as
\[
 \begin{pmatrix}x&xy-b\\1&y\end{pmatrix},\qquad
 b\in F^\times,\qquad \text{character }\psi(x+y).
\]
This parametrizes the double unipotent orbits by determinant after
normalizing the bottom left entry to one. Put $t=1/b$.
At a finite place a scalar of valuation $j=(r-\operatorname{ord}b)/2$
must have $j\ge0$ integral. With $X=\varpi^j x,Y=\varpi^j y$
we need $X,Y\in\OO_v$ and
$XY\equiv\varpi^{2j}b\bmod\p^j$. Splitting by the valuation of $X$
gives at most $(r+1)q^j$ residue pairs. Indeed if
$\operatorname{ord}X=a<j$, then $a\le r$, there are at most
$q^{j-a}$ choices of $X$ and at most $q^a$ choices of $Y$.
The class $X=0$ is possible only for $r\ge j$ and then contributes
$q^j$ pairs. Each pair pulls back to a translate of $\OO_v^2$
in $(x,y)$, of self-dual measure $q^{-d_v}\le1$. At a good prime
this measure is one, so the absolute integral is at most
$(r+1)q^{j-r/2}=(r+1)|b|_v^{1/2}$. At $v\in S$ apply the compact
support majorization of Section~\ref{mom} to
$g\mapsto f_v(a(\Delta_v)^{-1}g a(\Delta_v))$. This absorbs both
fixed translations without a change of variables. The same estimate
for each spherical majorant of fixed exponent gives
$\ll_{f_v,\Delta_v}|b|_v^{1/2}$ there. Thus $t\in\fb^{-1}\m^{-1}$,
with finite factor
$\ll_\eps m^\eps|\N_{F/\Q} t|^{1/2}$.
At a real place $b>0$. Integration in $y$ of the absolute value
leaves, up to a weight-dependent factor,
\[
 b^{k/2}\int_\R\frac{(1+x^2)^{k/2-1}}{(1+x^2+b)^{k-1}}\dd x
 \ll_k \min(b^{k/2},b^{1/2}).
\]
For $b\ge1$ scale $x$ by $\sqrt b$. Combined with the finite bound,
this gives a product of $O_k(\min(1,|t_v|^{-3/2}))$, summable by
the counting observation. This justifies unfolding absolutely.

The denominator before taking the $k$th power is
$(1+ix)(1+iy)+b$. Apply \eqref{fourier} in $x$, expand
$\exp(-2\pi b/(1+iy))$ and apply it again in $y$. The series
is absolutely dominated for fixed $b$ by a constant times
$|1+iy|^{-k}$. Relative to the real diagonal we obtain, up to a
phase, $2\pi\sqrt b\,J_{k-1}(4\pi\sqrt b)$ by the defining series.
The square root cancels the finite norm factor. By the integral
bounds $|J_\nu(x)|\le\min(1,(x/2)^\nu/\Gamma(\nu+1))$ for positive
integer $\nu$ and $x>0$, the remaining factor is
$\ll\min(1,(k^2|t_v|)^{-3/2})$, uniformly for $k\ge4$.
These bounds follow respectively from the angular representation
and Poisson's integral for $J_\nu$.
Use dyadic boxes $k_v^2|t_v|\asymp H_v$ with $H_v=2^{a_v}$
for \emph{all} $a_v\in\Z$, and put $H=\prod H_v$. A nonempty box
has $O(mH/K^2)$ points and $mH/K^2\gg1$. We may thus multiply
the count by $(mH/K^2)^{1/2-\eps}$ at bounded cost. For
$0<\eps<1/2$ the sum of the bounds is at most a constant times
\[
 m^\eps(m/K^2)^{3/2-\eps}
 \prod_{v\mid\infty}
 \left(\sum_{a_v\le0}2^{(3/2-\eps)a_v}
       +\sum_{a_v>0}2^{-\eps a_v}\right).
\]
Both series converge, giving \eqref{ww} after adjusting $\eps$.
In particular a coordinate of $t$ can tend to zero without any
assumption on the relative sizes of the weights.

\subsection{One torus and one Fourier coefficient}
Knightly and Li \cite[\S\S3.1--3.2, (4)--(6)]{KL10} pair a
Fourier coefficient with a split torus period over $\Q$.
Here we use the Hilbert version of this trace with the local
tests of Section~\ref{loc}.

The rational double cosets for left diagonal matrices and right
unipotents have representatives $1,w$ and
$\left(\begin{smallmatrix}-t&-1\\1&0\end{smallmatrix}\right)$,
$t\in F^\times$, by examining the first column.
Unfolding as in Wei, Yang and Zhao \cite[\S9.2]{WYZ}, the
first two integrals are
\[
 \int_{\A^\times}\int_\A
 f(a(z)^{-1}\delta n(b)a(\Delta))\psi(b)\dd b\dx z
 \qquad(\delta=1,w).
\]
At $S$ put $b=\Delta_v u$ and absorb $a(\Delta_v)$ on the left
by changing $z$, inverting the dilation when $\delta=w$. This
gives \eqref{localWT} with the factor $|\Delta_v|_v^{1/2}$.
At good places the two answers coincide by left compact invariance.
For $\delta=1$ a scalar of valuation $j$ gives
$0\le j\le r$, $\operatorname{ord}z=2j-r$ and
$\operatorname{ord}b\ge j-r$. The additive integral thus retains
only $j=r$, giving $q^{-r/2}$. At infinity, with $l=k/2$ and
$z>0$, the first integrand before inserting the character is
$f_k(1)2^k z^l(1+z+ib)^{-k}$. Formula \eqref{fourier} and the
gamma integral give the local factor
\[
 f_k(1)\frac{(4\pi)^k}{\Gamma(k)}
             e^{-2\pi}\frac{\Gamma(l)}{(2\pi)^l}.
\]
Thus the first cell has real product $c_{\bk}g_{\bk}e_\infty$.
Left multiplication
by $w$ gives the factor $\epsilon_\infty$ for the second. This
proves the two main terms in \eqref{wt}.

For the regular cell, suppressing the fixed finite translation,
the matrix is
\[
 \begin{pmatrix}-t/z&-(bt+1)/z\\1&b\end{pmatrix}.
\]
Write $e=\operatorname{ord}t$ locally. The finite restrictions are
\[
 j\ge0,\quad \operatorname{ord}z=2j-r,\quad e\ge j-r,\quad
 \operatorname{ord} b\ge-j,\quad \operatorname{ord}(1+bt)\ge j-r.
\]
There are at most $r+1$ possibilities with $j\le r$, each of
$b$-volume at most $q^r$ in unit additive normalization.
For $j>r$ we need $e\le j\le e+r$, and $b$ belongs to a ball of
volume $q^{e+r-j}\le q^r$. At $r=e=0$ the volume is one.
Consequently $t\in\fb^{-1}\m^{-1}$ and the absolute finite factor
is $\ll_\eps m^{1/2+\eps}(1+|\N_{F/\Q}t|)^\eps$ by the divisor
bound for $\fb\m(t)$.

For $k=2l$ and $z>0$ put $u=z/(z^2+t^2)$ at a real place.
The square of the absolute denominator after clearing $z$ is
\[
 (z^2+t^2)(b+t/(z^2+t^2))^2+
           (z^2+t^2+z)^2/(z^2+t^2).
\]
Integration absolutely in $b$ leaves a constant times
$u^l(1+u)^{1-2l}$. Its integral in $d^\times z$ is
$\ll_k\min(1,|t|^{-l})$. For $|t|\le1$ split at
$t^2,|t|,1$ and use $u\asymp z/t^2$ below $|t|$ and $u\asymp1/z$
above. For $|t|>1$ scale by $|t|$. The finite loss from $|\N_{F/\Q}t|$
is bounded by a constant times $\prod_v\max(1,|t_v|)^\eps$ at
the real places. On boxes of sides $H_v=1,2,4,\ldots$, with one
initial range $|t_v|\le1$ and then dyadic annuli, the count is
$O(m\prod H_v)$. The sum over these boxes converges since
$1-l_v+\eps<0$ at every place for $\eps<1$. The two special cells have the same
convergence by the computation with $t=0$ and by inversion.
This proves absolute unfolding.

Integrating instead against $\e^{2\pi i b}$ by \eqref{fourier}
gives, relative to the first special cell, an absolute bound
\[
 \frac{(2\pi)^l}{\Gamma(l)}
       \int_0^\infty u^l e^{-2\pi u}\,\frac{dz}{z}
 \ll \sqrt k\,(1+k|t|)^{-2}.
\]
Indeed the denominator before raising to the $k$th power,
after clearing $z$, is
$(z-it)(1+ib+1/(z-it))$.
The real part of the additional shift $1/(z-it)$ is $u$, and
$z^l|z-it|^{-k}=u^l$. For the
bound substitute $u$ on the two branches. The measure becomes
$2\,du/(u\sqrt{1-4t^2u^2})$. Up to $1/(4|t|)$ use the full
gamma integral. Above that point the density with respect to
$du/u$ is $O(\sqrt k)$ by Stirling and the remaining measure
has bounded integral. When $k|t|$ exceeds a sufficiently large
constant, discard the exponential and use
$\int u^l\dx z=|t|^{-l}\mathrm B(l/2,l/2)/2$ and Stirling.

Take boxes $k_v|t_v|\le H_v$ with $H_v=1,2,4,\ldots$, using a
single initial interval and dyadic annuli thereafter. The counting
bound is $O(mH/K)$ and $H\gg K/m$. The normalized total is
\[
 \ll_\eps K^{-1/2}m^{3/2+\eps}
        \sum_{H\gg K/m} H^{-1+\eps}
 \ll_\eps K^{-3/2+\eps}m^{5/2+\eps}
\]
after shrinking intermediate exponents to absorb the number of
tuples of equal product. This proves \eqref{wt}.

\section{Two torus periods}\label{torus}
Integrating the kernel over two copies of the split torus goes
back to Jacquet's relative trace formula \cite[\S7]{Jacquet}.
Ramakrishnan and Rogawski \cite[Lemma~1, p.~707, and \S2.7]{RR}
give the orbit representatives and the regular orbital integrals
over $\Q$. Over $F$ we use the orbits of Wei, Yang and Zhao
\cite[(2.11)]{WYZ}. In the discussion following their
Theorem~2.3 they relate this trace to Yang's regularized
formula \cite[Theorem~3.2 and Corollary~3.3]{Yang}.
We truncate directly at the center, since interchanging the
individual upper triangular terms with an untruncated integral would give
divergent integrals. Denote $\bar n(u)=
\left(\begin{smallmatrix}1&0\\u&1\end{smallmatrix}\right)$.

\subsection{Regular orbits}\label{regular}
The four singular types are the upper triangular subgroup and
its right translate by $w$, and the two double orbits of
$\bar n(1)\delta$, $\delta=1,w$. All remaining orbits have
representatives $\left(\begin{smallmatrix}1&t\\1&1\end{smallmatrix}\right)$
for $t\in F\setminus\{0,1\}$. The ratio of the product of the
off-diagonal entries to the product of the diagonal entries is
$t$. Their total contribution before division is
\begin{equation}\label{regdef}
 \sum_{t\in F\setminus\{0,1\}}\int_{\A^\times}\int_{\A^\times}
 f\begin{pmatrix}y&t/x\\xy&1\end{pmatrix}\dx x\dx y .
\end{equation}
We verify absolute convergence and \eqref{abstt} simultaneously.

Put $u=t/(1-t)$, so $1+u=1/(1-t)$. At a finite place let
$A=\operatorname{ord}u$, $B'=\operatorname{ord}(1+u)$,
$i=\operatorname{ord}x$, $j=\operatorname{ord}y$. A scalar of
valuation $b$ gives the restrictions
\[
 2b+j=r+B',\quad b\ge0,\quad b+j\ge0,\quad
             -b-j\le i\le b+A-B' .
\]
Hence the good local integral is exactly
$q^{-r/2}(r+A+1)(r+B'+1)$ when $r+A,r+B'\ge0$ and zero otherwise.
The same upper bound at a fixed prime follows by majorization,
with a fixed finite selection of $r$'s. Thus
$u,1+u\in(\fb\m)^{-1}$ and the finite product is bounded by
\[
 \ll_\eps m^{-1/2}
     \big(m^2|\N_{F/\Q}(u(1+u))|\big)^\eps .
\]

At a real place now set $A=|1+u|$, $B'=|u|$ and
$C=\max(1,A,B')$. The sign of $y$ must be that of $1-t$.
Set $|y|=e^{2a}$, $|x|=\sqrt{|t|}e^{b-a}$. Substitution gives
\[
 |f_k(g)|=\frac{k-1}{4\pi}
       \big(C+A\sinh^2 a+B'\sinh^2 b\big)^{-k/2}.
\]
In fact the constant part is $A\1_{1+u>0}+B'\1_{u<0}=C$.
The two signs of $x$ and the Jacobian give a factor four.
Change variables to $\sqrt{A/C}\sinh a,\sqrt{B'/C}\sinh b$.
Integration in polar coordinates gives the absolute bound
$\ll (AB')^{-1/2} C^{1-k/2}$ since
$\int_0^\infty r(1+r^2)^{-k/2}\dd r=1/(k-2)$.

For dyadic $C_v\asymp H_v\ge1$, put $H=\prod H_v$. The sum over
$u$ in the box of $|\N_{F/\Q}(u(1+u))|^{-1/2}$ is
$\ll_\eps m(mH)^\eps$. Indeed
$2/\sqrt{ab}\le1/a+1/b$ for $a,b>0$. For the first resulting
sum group by integral ideals $\fb\m(u)$ of norm $\ll mH$.
Their reciprocal norms sum to $O_F(\log(2mH))$.
For each ideal, every $|u_v|$ is bounded above by $O(H_v)$ and
below by $\gg H_v/(mH)$ by its norm. The logarithmic unit lattice
therefore allows $O_F((1+\log(2mH))^d)$ generators. Use the same
argument for $1+u$. Summation of $H^{-1+O(\eps)}$ over boxes now
gives $\ll_\eps m^{1/2+\eps}$ for \eqref{regdef} in absolute value.
Since $c_{\bk}g_{\bk}^2\asymp\sqrt K$ by Stirling, this proves
\eqref{abstt}. The regular term $\mathcal R(\m)$ in \eqref{tt}
is \eqref{regdef} divided by $\sqrt D Z_S c_{\bk}g_{\bk}^2$.

\subsection{The singular terms at the center}
Truncate the first torus to $T^{-1}\le |x|_{\A}\le T$ in $C_F$,
leaving the second torus untruncated. The expansion on the spectral
side is finite, and cuspidality and the rational Weyl element give
rapid decay at both ends. Thus the limit is the desired period.
For each $\delta=1,w$ define
\[
 H_\delta(z)=\int_{\A^\times} f(n(z)a(y)\delta)\dx y,\qquad
 G_\delta(z)=\int_{\A^\times} f(\bar n(z)a(y)\delta)\dx y .
\]
They agree at zero. Unfolding the diagonal rational subgroup in
the upper triangular cells and the second torus in the two lower
cells gives the respective integrands on the truncated first torus
\[
 \sum_{\alpha\in F} H_\delta(\alpha/x),\qquad
 \sum_{\alpha\in F^\times} G_\delta(\alpha x).
\]
For the second identity use
$a(x)^{-1}\bar n(\alpha)a(y)=\bar n(\alpha x)a(y/x)$.
For $\delta=w$ invert the second torus variable before unfolding.
The regular cells are absolutely integrable by the preceding
calculation, so their truncated integrals converge to \eqref{regdef}.

All singular-cell manipulations up to Poisson summation take
place at \emph{fixed} $T$. Representatives of the first class
variable then lie in a compact set by compactness of the
norm-one idèle class group. At the
finite places the two additive functions are locally constant of
compact support. Indeed one intersects the support with the closed
triangular subgroup and uses its coordinates. At infinity the absolute
integrals in $y$ are $\ll_k(1+|z|)^{-k/2}$ by the substitution
$y=(1+|z|)v$ in the upper integral. The lower integral reduces
to the upper one with $y$ inverted and $z$ negated. Indeed
$\bar n(z)=w^{-1}n(-z)w$ and $w$ acts on both sides by $i^k$.
Thus the original sums with absolute integrals in $y$ converge
locally uniformly. The Fourier transforms, with positive phase,
have zero value at zero and exponential decay at infinity by
\eqref{fourier}. For example the upper real transform with
$\delta=1$ is
\begin{equation}\label{HT}
 \frac{k-1}{4\pi}\frac{2^k}{\Gamma(k)}
  \Gamma(k/2)(2\pi)^{k/2}\,
  \1_{\xi>0}\xi^{k/2-1}e^{-2\pi\xi}.
\end{equation}
Indeed the original integral is $I_v(1+iz)^{-k/2}$, with $I_v=f_k(1)2^k\mathrm B(k/2,k/2)$ by beta integration. Its transformed Mellin integral is $I_v\Gamma(k/2+s)/(\Gamma(k/2)(2\pi)^s)$.
The lower transform reflects $\xi$ and $\delta=w$ multiplies either
by $i^k$. These estimates justify additive Poisson summation by
absolute convergence of the periodization and its Fourier series.

For either $J=H_\delta,G_\delta$ write
\[
 {\cal Z}_J(s)=\int_{\A^\times}\widehat J(x)|x|_{\A}^{1+s}\dx x,
 \qquad
 I_J(T)=\int_{T^{-1}\le|x|_{\A}\le T}
         \widehat J(x)|x|_{\A}\dx x .
\]
Both integrals here are over idèles. To apply Poisson to the lower
sum, first add its missing rational term $G_\delta(0)$ and subtract
it outside the sum. In the two completed sums Poisson gives
\[
 |x|_{\A}\sum_{\xi\in F^\times}\widehat H_\delta(\xi x),
 \qquad
 |x|_{\A}^{-1}\sum_{\xi\in F^\times}\widehat G_\delta(\xi/x).
\]
Here the \emph{Fourier} zero terms vanish by \eqref{HT}. The
subtracted \emph{rational} zero term remains. Unfolding the two
nonzero frequency sums therefore gives for each pair of cells
\begin{equation}\label{trunc}
 I_{H_\delta}(T)+I_{G_\delta}(T)
       -2\,\vol(C_F^1)H_\delta(0)\log T.
\end{equation}
We use the measure on norm-one classes disintegrated against
$dr/r$. The inversion $x\mapsto x^{-1}$ preserves the truncation.
In particular the lower triangular cell need not equal the upper
one as a function of the finite variables.

We justify extraction of the constant term in \eqref{trunc}.
For $\Re s>0$, $\mathcal Z_J(s)$ converges absolutely by
\eqref{HT} and the good finite factors below. On classes of norm
$r$ the integrand after unfolding backwards, without $r^s$, is
$r\sum_{\alpha\ne0}\widehat J(\alpha x)$.
For $r\ge1$ this decreases more rapidly than any power. Indeed write
$x$ as a bounded norm-one representative times the real scalar
$r^{1/d}$ at each infinite place and use exponential decay on a
fixed fractional lattice. For $r\le1$ Poisson identifies it with
$\sum_{\alpha\in F} J(\alpha/x)$, which is
$J(0)+O(r^{2/d})$ uniformly. For the last bound the finite factors restrict $\alpha$
to a fixed fractional lattice, and at infinity $k_v\ge4$ gives
the majorant $\prod_v(1+|\alpha_v|r^{-1/d})^{-2}$. Each nonzero
lattice point has some coordinate $|\alpha_v|\gg1$ by the
lower bound for its absolute norm. At that coordinate
\[
 (1+|\alpha_v|r^{-1/d})^{-2}
 \ll r^{2/d}(1+|\alpha_v|)^{-2}.
\]
At all others use $r\le1$. The remaining product
$\prod_v(1+|\alpha_v|)^{-2}$ sums absolutely, since every
translated unit box contains boundedly many lattice points.
This includes the endpoint $k_v=4$. Therefore
\[
 I_J(T)=\Res_{s=0}{\cal Z}_J(s)\log T+
             \operatorname{CT}_{s=0}{\cal Z}_J(s)+o(1),\qquad
 \Res_{s=0}{\cal Z}_J(s)=\vol(C_F^1)J(0).
\]
Since $G_\delta(0)=H_\delta(0)$, the two residues cancel the
subtracted term in \eqref{trunc}. It is the paired expression
whose limit we take. Neither individual singular integral needs
to converge without the truncation.

At a good place the local factor of either $\mathcal Z$ is
\[
 q^{-r/2}\zeta_v(1+s)\sum_{j=0}^r q^{-js},
 \qquad r=\operatorname{ord}_v\m .
\]
For the upper group the scalar of valuation $j$ requires
$\operatorname{ord}y=r-2j$ and $z\in\p^{-j}$. Fourier transformation
gives $q^j\1_{\p^j}(\xi)$. The lower group gives the same integral
by compact Weyl invariance and inversion of $y$.
At $v\in S$ divide the local factor by $\zeta_v(1+s)$. The quotient
is holomorphic near $s=0$ by local constancy at zero, and has value
$|\Delta_v|_v^{1/2} J_v(0)$ by Fourier inversion, since
$|\xi|_v\,d^\times\xi=\zeta_v(1)|\Delta_v|_v^{1/2}\,d\xi$
for self-dual additive measure. Here $J_v(0)=B^\delta(f_v)$
for both choices. Its derivative after this normalization is
bounded in terms of the fixed test, even when the value is zero.

By \eqref{HT} the real Mellin product at zero is
$c_{\bk}g_{\bk}^2$ times $1$ or $\epsilon_\infty$ according to
$\delta$. Its logarithmic derivative is
$\sum_v(\Gamma'(l_v)/\Gamma(l_v)-\log(2\pi))=\log K+O_F(1)$.
The finite divisor polynomial has value $\tau(\m)/\sqrt m$
and logarithmic derivative $-\frac12\log m$.
In the constant term of each Mellin integral the derivative of
the real and divisor factors is multiplied by
$\Res_{s=1}\zeta_F(s)$ and by the product of the normalized bad
factors, which is $\sqrt D B$ or $\sqrt D B^w$. After division
by \eqref{divisions}, the residue becomes
$\Res_{s=1}\zeta_F(s)/Z_S=\kappa_S$. The two transforms for a
given $\delta$ contribute the same logarithmic term, giving the
factor $2$. Summing over $\delta$ gives $B+\epsilon_\infty B^w$.
The constant term of the zeta function and derivatives of the
normalized bad factors contribute only a bounded multiple of
$\tau(\m)/\sqrt m$, with coefficient independent of $\m$. This
expansion uses the product rule even if $B^w=0$. It gives
\eqref{tt}.
This completes the proof of Proposition~\ref{traces}.
\section{Cancellation among the regular torus orbits}\label{sec:quarter}

We give an estimate summed over the Hecke ideal. The local geometry
is that of Wei, Yang and Zhao
\cite[Proposition~7.7 and Remark~7.8]{WYZ}. The two directions
of differencing, and the use of an arbitrary coefficient on the sum
of the variables, are those of Section~\ref{sec:lat}. Here both shifts run
over an ideal lattice. The relation with continuous trilinear estimates is through the
operator $\partial_y\partial_x(\partial_x-\partial_y)$, as in
Xiao \cite[Theorem 1.3 and \S2]{Xiao} and Gressman--Xiao
\cite[\S1]{GX}. Xiao traces the method to Li
\cite[\S5, (5-6)--(5-7)]{Li}. Here we choose the shift sizes separately at the real
places and use the product formula on the dual lattice.

For $t\in F-\{0,1\}$ set $u=t/(1-t)$ and write
\[
 g(a,b;t)=\begin{pmatrix}ab&at\\ b&1\end{pmatrix},
 \qquad
 J_v(t)=\iint_{(F_v^\times)^2} f_v(g(a,b;t))\dx a\dx b .
\]
The change $a=x^{-1}$, $b=xy$ preserves multiplicative measure.
At infinity divide $J_v$ by
$I_v=\int f_v(\mathrm{diag}(y,1))\dx y$. At $v\in S$ take arbitrary
fixed locally constant compactly supported functions on
$\mathrm{PGL}_2(F_v)$. At the other finite places take the spherical
Hecke function for $r=\operatorname{ord}_v\m$, of value $q_v^{-r/2}$
on matrices admitting an integral representative of determinant
valuation $r$ and zero elsewhere. Put
\[
 E(\m)=\sum_{t\in F-\{0,1\}}
       \prod_{v<\infty}J_v(t)\prod_{v\mid\infty}\frac{J_v(t)}{I_v}.
\]
Since $I_v=(k_v-1)2^{k_v}\mathrm B(l_v,l_v)/(4\pi)$,
$\prod_{v\mid\infty} I_v=c_{\bk}g_{\bk}^2$.
Thus by \eqref{divisions} the remainder in \eqref{tt} is
$\mathcal R(\m)=E(\m)/(\sqrt D\,Z_S)$.

\begin{proposition}\label{prop:quarter}
For $1\le R\le K^{2/3}$ and every $\eps>0$ one has
\begin{equation}\label{eq:quarter}
 \sum_{\substack{\N\m\le R\\(\m,S)=1}}
    \frac{|\mathcal R(\m)|}{\sqrt{\N\m}}
 \ll_{\eps,F,S,f_S} K^{-1/3+\eps}\sqrt R .
\end{equation}
\end{proposition}

\subsection{The real integral}

Write $k=2h$, $h\ge2$. Dividing the real matrix coefficient by
$I_v$ leaves the scalar $i^k/\mathrm B(h,h)$ in front of the
determinant and denominator factors. We may conjugate the real matrix
coefficient, so that the complex denominator before raising to
the $k$th power is $i-b+a(t+ib)$. Only $ab(1-t)>0$ occurs.
The two signs of $b$ give conjugate integrals. Take $b>0$ and
$\sigma=\operatorname{sgn}(1-t)$. Integrating in $|a|$ gives
\[
 \int_0^\infty\frac{x^{h-1}\dd x}
 {(i-b+\sigma x(t+ib))^{2h}}
 =\frac{\mathrm B(h,h)}{[(i-b)\sigma(t+ib)]^h}.
\]
Indeed the ratio $\sigma(t+ib)/(i-b)$ has real part
$b|1-t|/(1+b^2)>0$,
so the usual beta integral extends by holomorphy. The remaining
integrand, with measure $\dx b$, is the $h$th power of
$-(1-t)b/((i-b)(t+ib))$. Set $b=\sqrt{|t|}\exp s$. Since
$(i-b)(t+ib)=-(1+t)b+i(t-b^2)$, the integral for $b>0$ is
\[
 \int_{\R}\left(\frac{1-t}{1+t+i(b-t/b)}\right)^h\dd s .
\]

For $t<0$ put
\[
 \theta=2\arctan\sqrt{-t},\qquad
 Z=\cos\theta=\frac{1+t}{1-t},\qquad
 A=\sin\theta=\frac{2\sqrt{-t}}{1-t}.
\]
With $c=iA e^{-i\theta}$ the integral is
\begin{equation}\label{eq:qreal}
 \int_\R(Z+iA\cosh s)^{-h}\dd s
 =2e^{-ih\theta} B_h(c),\qquad
 B_h(c)=\int_0^\infty\frac{(1+v)^{-h}\dd v}{\sqrt v\sqrt{v+2c}} .
\end{equation}
To see this, put $w=\cosh s-1$ on the positive half-line, then
$v=cw$. The ray rotates to the positive axis since $\Re c=A^2>0$.
Use principal roots. The integrand is $O_c(|v|^{-1/2})$ at the
origin and $O_h(|v|^{-h-1})$ at infinity. As
$|v+2c|\gg v+|c|$ on the resulting path,
\begin{equation}\label{eq:qamp}
 |B_h(c)|+|cB_h'(c)|\ll (h|c|)^{-1/2}.
\end{equation}
This follows by bounding the remaining integral by
$\mathrm B(1/2,h-1/2)\ll h^{-1/2}$.

For $t>0$ define $\cosh\theta=(1+t)/|1-t|$ and
$A=\sinh\theta=2\sqrt t/|1-t|$, with $\theta>0$. After removing
the factor $\sigma^h$, the integral is
\begin{align*}
 \int_\R(\cosh\theta+iA\sinh s)^{-h}\dd s
 &=\int_\R(\cosh\theta+A\cosh s)^{-h}\dd s\\
 &=2e^{-h\theta}B_h(Ae^{-\theta})
 \ll (hA)^{-1/2}e^{-(h-1/2)\theta}.
\end{align*}
On shifting the line down by $i\pi/2$ the denominator has positive
real part and the vertical edges tend to zero exponentially.
The integral on the shifted line is positive and decreases with
$\theta$. In both cases $A=2\sqrt{|u(1+u)|}$.

\subsection{The arithmetic variables}

For the moment suppose $v\notin S$ is finite. Let
$A_v=\operatorname{ord}_v u$, $B_v=\operatorname{ord}_v(1+u)$,
and write $\beta,\gamma$ for the valuations of $a,b$.
The matrix $\varpi^\ell g(a,b;t)$ is integral with determinant
valuation $r$ precisely when
\[
 \beta+\gamma=r+B_v-2\ell,\qquad
 0\le\ell\le r+B_v,\qquad -\ell\le\gamma\le r+A_v-\ell .
\]
Thus the orbital integral is zero unless $A_v,B_v\ge-r$, and
otherwise equals
\begin{equation}\label{eq:qfin}
 q_v^{-r/2}(1+r+A_v)(1+r+B_v).
\end{equation}
For $v\in S$ use integral representatives having at least one unit
entry. By compactness the determinant valuations $r$ lie in a fixed
finite set of nonnegative integers. The same inequalities apply,
and the local integral is bounded by a constant times the sum of
the products $(1+r+A_v)(1+r+B_v)$ over the admissible $r$.
For fixed $A_v,B_v$ the local integral depends only on the unit
part of $t$ modulo a fixed power of $\p_v$. In fact on each compact
set of such primitive representatives $f_v$ factors through a fixed
residue ring. With $\ell,\beta,\gamma$ fixed, the entries are scaled
monomials with nonnegative valuations, so their residues require at
most this precision on all unit parts. The condition of primitivity
also uses only these residues.

Split into dyadic intervals $T\le\N\m<2T$, $1\le T\le K^{2/3}$,
retaining the original cutoff. For each narrow ideal class choose
an integral ideal $\fc$ in the inverse class. Choose one totally
positive generator $\alpha$ of $\fc\m$ with
$\alpha_v\asymp P=T^{1/d}$ at every real place, possible by
Dirichlet's unit theorem. The choices are fixed throughout a sum.
Put
\[
 z=-\alpha u,\qquad w=\alpha(1+u),\qquad z+w=\alpha,\qquad t=-z/w .
\]
For a fixed fractional ideal $\Lambda$ all contributing $z,w$
belong to $\Lambda-\{0\}$, by the valuation conditions above.
Indeed take $\Lambda=\fc\prod_{v\in S}\p_v^{-r_v^*}$ where $r_v^*$
bounds the determinant valuations at $v$. Outside $S$, $r+A_v$
and $r+B_v$ are the valuations of $(z)\fc^{-1}$ and
$(w)\fc^{-1}$. Therefore after extraction of $(\N\m)^{-1/2}$
the product in \eqref{eq:qfin} separates into two divisor functions,
one of $z$ and one of $w$. At $S$, $\operatorname{ord}_v\alpha$
is fixed, as $(\m,S)=1$. Thus $A_v,B_v$ are determined separately
by the valuations of $z,w$, and the unit part of $t=-z/w$ is
the negative quotient of their unit parts. Splitting $z,w$
separately by valuations and unit residues of the precision just
described makes the remaining finite factors constant. The number of these splits
will be at most a power of $\log(2K)$ after truncation.

\subsection{Boxes and truncation}

By duality assign coefficients of modulus at most one to the
ideals so as to remove the absolute values in \eqref{eq:quarter}.
The coefficients, the restriction on $\m$ and the selection of
generators are all functions of $z+w$. The two factors $(\N\m)^{-1/2}$ together cost $O(T^{-1})$,
with $T/\N\m$ absorbed in that same coefficient.
Fix the signs of all real coordinates and use dyadic boxes
$U_v\le |z_v|<2U_v$, $V_v\le |w_v|<2V_v$. Put
\[
 m_v=\min(U_v,V_v),\quad M_v=\max(U_v,V_v),\quad
 \rho_v=m_v/M_v,\quad D_v=\max(1,M_v/P).
\]
Within this calculation write $U,V,m,M,\rho,D$ for the products
of their respective local quantities. In particular $D$ here
measures the size of the box and $m$ is the product of the
smaller side lengths. On a nonempty box
\[
 M_v\gg P,\qquad M\asymp TD,\qquad m=\rho M,\qquad
 UV=mM,\qquad U,V\gg1,\qquad \rho\gg (TD)^{-2}.
\]
The last two inequalities use the lower bound on the absolute
norm of a nonzero element of the fixed ideal lattice.
The finite factors after extraction are
$O_\eps((TD)^\eps)$ by the ideal divisor bound applied to
$(z)\Lambda^{-1},(w)\Lambda^{-1}$. The product of the normalized
real factors is
\begin{equation}\label{eq:qsize}
 \ll K^{-1/2}\rho^{-1/4}D^{-2}.
\end{equation}
Indeed $A=2\sqrt{|z_v w_v|}/\alpha_v\asymp D_v\sqrt{\rho_v}$.
When $D_v$ is larger than a fixed constant the signs are opposite,
$\rho_v\asymp1$ and $e^\theta\gg D_v$, so the exterior bound above
gives the additional $D_v^{-3/2}$.

We recall a useful counting observation. For any fixed fractional
ideal lattice, a translated rectangular box of side lengths $l_v$
contains $O(1+\prod l_v)$ points. Subdivide one edge until every
subbox has volume smaller than the lower bound on the absolute
norm of a nonzero lattice element, and apply this to differences.
Conversely a box centered at zero contains $\gg\prod l_v$ points.
A translate of the box of half the side lengths contains this many
by averaging over a fundamental domain. Taking differences from
one of those points proves the assertion. The same estimates hold
on the trace dual, also a fractional ideal lattice.

For fixed dyadic $D$ there are $O((1+\log(2TD))^{O_d(1)})$
boxes, since the coordinate sizes are bounded above by $O(PD)$
and below by a fixed constant times $(PD)^{1-d}$. The number
of pairs is $O(T^2D)$ by first choosing $\alpha$ and then $z$.
Thus a single box costs at most
\[
 \ll_\eps K^{-1/2}T^{3/2}D^{-1/2}(TD)^\eps
\]
by \eqref{eq:qsize} and the lower bound for $\rho$. This also
proves absolute convergence of the sum of orbital integrals.
The boxes with $D>K^6$ together cost $O(K^{-1})$, using small
enough $\eps$ and $T\le K^{2/3}$. Henceforth all coordinate
sizes lie between fixed powers of $K$ and the asserted logarithmic
bound on the number of finite splits follows from the norms.

Call a place active if both $z_v,w_v$ are positive. At any
inactive place the signs are opposite. There $\theta\gg\sqrt{\rho_v}$
since $\sinh\theta\asymp D_v\sqrt{\rho_v}$. We discard the boxes
having $k_v\sqrt{\rho_v}>K^{1/(10d)}$ at any inactive place.
They contribute $O_B(K^{-B})$ for every fixed $B$, by the exterior
exponential bound and the polynomial ranges just obtained.

\subsection{Separation of the real amplitudes}

At each active place \eqref{eq:qreal} gives two possible phases.
After expanding their product write the total phase as
\[
 \Phi(z,w)=\sum_{v\ {\rm active}}\pm k_v
                 \arctan\sqrt{z_v/w_v}.
\]
The product of the remaining amplitudes separates into functions
of $z$ and of $w$ at a cost of \eqref{eq:qsize} times a power of
$\log(2K)$ in the sum of absolute coefficients. Here are details.
At an active place $D_v\ll1$, and as $z_v/w_v$ varies in its
dyadic range, $|\partial_{\log(z_v/w_v)}c|\ll |c|$.
Thus \eqref{eq:qamp} bounds both the supremum and total variation
of the amplitude by $O(k_v^{-1/2}\rho_v^{-1/4})$. At an inactive
place $t_v=|z_v/w_v|$ stays on one side of $1$, determined by
the two signs and $\alpha_v>0$. The amplitude is monotone there.
On the smallest interval containing the occurring ratios its
supremum and total variation are therefore bounded by
$O(k_v^{-1/2}\rho_v^{-1/4}D_v^{-2})$. Extend constantly past the
endpoints. All phases of modulus one suppressed in the local
calculations are constant on these sign ranges.

On a finite set of ratios, a function of bounded variation is a
linear combination of constants and cutoffs $|z_v|\ge b|w_v|$,
with total absolute cost at most its supremum plus its variation.
For each cutoff, rank the two lists of $|z_v|$ and $b|w_v|$
jointly, giving ties equal ranks. If there are $L$ ranks, the
indicator of nonnegative rank difference has a Fourier expansion
on $\Z/(2L)\Z$ of absolute coefficient sum $O(\log(2L))$. Indeed
use the interval $[0,L-1]$ and sum the geometric progression at
each frequency. Every character of the rank difference separates.
Here $L$ is polynomial in $K$ by the lattice count. Multiplying
over the places proves the assertion.

\subsection{Two shifts on an ideal lattice}

It remains to bound
\[
 \Sigma=\sum_{z,w\in\Lambda}
 A_1(z)A_2(w)A_3(z+w)\exp(i\Phi(z,w))
\]
for arbitrary coefficients of modulus at most one. Include the
signed box restrictions in $A_1,A_2$. The lattice count gives
$|\Sigma|\ll UV$. Hence by \eqref{eq:qsize} the cost of a box,
including all the splittings, is at most
\begin{equation}\label{eq:qcost}
 \ll_\eps K^{-1/2+\eps}T\rho^{3/4}\frac{|\Sigma|}{UV},
\end{equation}
where the ratio denotes the supremum over the resulting sums.
The required saving is
\[
 G=K^{-1/6}T^{1/2}\rho^{3/4}.
\]
Fix an arbitrarily small $\tau>0$. We may assume $G>K^\tau$.
We will prove $|\Sigma|/(UV)\ll_\tau K^\tau/G$.

\paragraph{Choice of lengths.}
Put $\kappa_v=k_v\sqrt{\rho_v}$. For a sufficiently small fixed
$c_0>0$ we choose positive lengths
$H_v\le c_0m_v$ and $J_v\le c_0 U_v$. Write
\[
 H=\prod H_v,\quad J=\prod J_v,\quad
 L=\prod_{v\ {\rm active}}
 \max\left(1,\kappa_v\frac{H_vJ_v}{m_v U_v}\right).
\]
The lengths can be chosen to satisfy
\begin{equation}\label{eq:qchoose}
 H\gg K^{-\tau}G^2,\qquad J\gg K^{-\tau}G^4,\qquad
 K^{-\tau}G^4\ll L\le K^{-\tau}V .
\end{equation}
At maximum lengths the active factors are
$\max(1,c_0^2\kappa_v)$. Their product satisfies
\[
 K^{9/10}\sqrt\rho\ll L_{\max}\le K,
\]
because $\prod_v\kappa_v=K\sqrt\rho$, every inactive $\kappa_v$
is at most $K^{1/(10d)}$, and every active factor is at most
$k_v$. Since $T\le K^{2/3}$ and $\rho\le1$,
\[
 G^4=K^{-2/3}T^2\rho^3
 \le \min(K^{2/3}\sqrt\rho,T\rho).
\]
Consequently $L_{\max}\gg G^4$ and $U,V\ge m\gg T\rho\ge G^4$.
If there is no active place, $L_{\max}=1$, contrary to $G>K^\tau$
for large $K$. All these comparisons are of products. An individual
$V_v$ can be less than one, and all but one of the weights can
remain bounded.
Set $L=\min(L_{\max},K^{-\tau}V)$, which exceeds one for large $K$.
Choose $s_v\in(0,1]$ reducing $H_vJ_v$ from its maximum by a
factor $s_v$, with $\prod s_v=L/L_{\max}$. This is possible by
reducing the factors of $L_{\max}$ larger than one only until
each reaches one. Thus
\[
 HJ\gg mU\min(1,K^{-\tau}V/K)\gg K^{-\tau}G^6.
\]
For the last step $mU\gg G^8$ and
$mUV/K=m^2M/K\gg \rho^2T^3/K\ge G^6$.
Taking $H_v=c_0m_v s_v^b$, $J_v=c_0U_v s_v^{1-b}$ with $0\le b\le1$
keeps $HJ$ fixed. At $b=0$ we have $H=c_0^d m\gg G^4$
and at $b=1$ we have $J=c_0^d U\gg G^4$. If already
$J\ge K^{-\tau}G^4$ at $b=0$, use that choice. Otherwise
increase $b$ until $J=K^{-\tau}G^4$, which is possible for
large $K$. Then the product bound gives $H\gg G^2$. This proves
\eqref{eq:qchoose} without rounding any individual length.

\paragraph{The two Cauchy--Schwarz inequalities.}
For a vector $\mathbf a$ use
$\Delta_{\mathbf a}\Phi(\mathbf x)=\Phi(\mathbf x+\mathbf a)-\Phi(\mathbf x)$.
With $h,j\in\Lambda$ set
\[
 \Psi_{h,j}(z,w)=\Delta_{(j,0)}\Delta_{(h,-h)}\Phi(z,w).
\]
Take a nonnegative smooth product cutoff $\Omega(w)$ at least
one on the $w$ box, supported on the signed intervals
$V_v/2\le |w_v|\le 3V_v$, with all derivatives in $w_v/V_v$
bounded. We obtain
\begin{align}
 \left(\frac{|\Sigma|}{UV}\right)^4
 &\ll H^{-2}+J^{-1}\notag\\
 &\quad+\frac1{HJUV}
 \sum_{\substack{h,j\in\Lambda-\{0\}\\
       |h_v|\le H_v,\ |j_v|\le J_v\ (\forall v)}}
 \sum_{z}^{*}
 \left|\sum_{w\in\Lambda}\Omega(w)
                  \exp(i\Psi_{h,j}(z,w))\right| .\label{eq:qcs}
\end{align}
Here $z$ is restricted to the intersection for which
$z,z+h,z+j,z+h+j$ belong to the first box.

For detail, average the translation $(a,-a)$ over
$a\in\Lambda$, $|a_v|\le H_v/2$. The count is $\asymp H$
by the lattice estimates and \eqref{eq:qchoose}. The factor
$A_3$ is invariant. Apply Cauchy--Schwarz over the enlarged
rectangle, containing $O(UV)$ pairs, and expand the square.
Translating back by one shift and grouping equal differences gives
\[
 \frac{|\Sigma|^2}{(UV)^2}
 \ll H^{-1}+H^{-1}\sum_{h\ne0}\frac{|\Sigma_h|}{UV},
\quad
 \Sigma_h=\sum_{z,w\in\Lambda}A_{1,h}(z)A_{2,h}(w)
                \exp(i\Delta_{(h,-h)}\Phi(z,w)),
\]
where $A_{1,h}(z)=A_1(z+h)\overline{A_1(z)}$ and
$A_{2,h}(w)=A_2(w-h)\overline{A_2(w)}$. Each difference occurs
$O(H)$ times. Square this inequality and use Cauchy--Schwarz
in $h$. For each $\Sigma_h$ average translations $(a,0)$ with
$|a_v|\le J_v/2$ in the lattice. In the next Cauchy--Schwarz
inequality use $|A_{2,h}|^2/\Omega$ on the support of $A_{2,h}$
and $\Omega$ in the square of the translated inner sum, extending
that square over all $w$. Expand and translate in $z$ as before.
The diagonal costs $O(1/J)$ in the normalized square and every
other difference occurs $O(J)$ times. Taking absolute values
after summing over $w$ gives \eqref{eq:qcs}. All shifted arguments
at active places stay positive on the resulting support by the
choice of $c_0$.

\paragraph{Poisson summation in the last variable.}
For each active $v$ set
\[
 \ell_v=\kappa_v\frac{|h_vj_v|}{m_v U_v},
 \qquad L_v'=\max(1,\ell_v).
\]
At inactive places put $\ell_v=0$, $L_v'=1$. Then
$\prod_v L_v'\le L$. Writing $\Psi_{h,j}=\sum_v\Psi_v$, on the
cutoff in the scaled variable $s=w_v/V_v$ we have at active places
\begin{equation}\label{eq:qder}
 |\partial_s\Psi_v|\asymp\ell_v,\qquad
 |\partial_s^a\Psi_v|\ll_a \ell_v\quad(a\ge1).
\end{equation}
In fact for $F_0(x,y)=\arctan\sqrt{x/y}$,
\[
 \partial_y\partial_x(\partial_x-\partial_y)F_0
             =\frac1{8(xy)^{3/2}} .
\]
Integrate over the two shifts. The integrand has a fixed sign
and the absolute derivative is comparable to
$k_v|h_v j_v|/(U_v^{3/2}V_v^{1/2})=\ell_v$. The identity
$m_v/\sqrt{\rho_v}=\sqrt{U_vV_v}$ proves the last equality
regardless of which side of the box is shorter. Every embedding
of a nonzero $h$ or $j$ is nonzero, so the first derivative never
vanishes at an active place.
Further differentiation in $s$ only costs a bounded factor at
each order.

Poisson summation over $\Lambda$ now gives
\begin{equation}\label{eq:qpois}
 \left|\sum_{w\in\Lambda}\Omega(w)
                   \exp(i\Psi_{h,j}(z,w))\right|
 \ll V\prod_v(L_v')^{-1}+O_{\tau,B}(V K^{-B})
\end{equation}
for every fixed $B$. For the zero frequency the integrals factor.
In a scaled variable with $\ell_v>1$, integrate once using
$(i\Psi_v')^{-1}\partial_s$ on the exponential. Both
$1/\Psi_v'$ and $\Psi_v''/(\Psi_v')^2$ are $O(1/\ell_v)$
by \eqref{eq:qder}. The cutoff eliminates endpoint terms.
Use the trivial bound in the remaining scaled variables. Restoring
the Jacobian $V$ gives precisely the first term. For the other frequencies
let $\Lambda^\vee$ be the trace dual. Put
$B_v'=K^{\tau/(2d)}L_v'/V_v$. The box $|\xi_v|\le B_v'$ contains
no nonzero point of $\Lambda^\vee$ for large $K$, since
$\prod B_v'\le K^{\tau/2}L/V\le K^{-\tau/2}$. Indeed the
absolute norm of a nonzero dual point is bounded below by a fixed
positive constant. This remains true when some of the $B_v'$ are
large.
Group the remaining points into shells
$2^a<\max_v|\xi_v|/B_v'\le2^{a+1}$, $a\ge0$ integral.
Each has $O(2^{ad})$ points by the counting observation.
In a maximizing coordinate the scaled linear frequency dominates
the derivatives in \eqref{eq:qder} by a factor
$\gg 2^a K^{\tau/(2d)}$. Integrating by parts $b$ times in that
coordinate gives
$O_b(V(2^a K^{\tau/(2d)})^{-b})$. This follows also by
differentiating the smooth amplitude times $e^{i\Psi_v}$, whose
$b$th scaled derivative is $O_b((L_v')^b)$.
Taking $b$ large proves \eqref{eq:qpois}.

Finally,
\begin{equation}\label{eq:qaverage}
 \sum_{\substack{0\ne h,\,0\ne j\ {\rm in}\ \Lambda\\
          |h_v|\le H_v,\ |j_v|\le J_v\ (\forall v)}}
       \prod_v(L_v')^{-1}
 \ll \frac{HJ}{L}\big(1+\log K\big)^{2d}.
\end{equation}
Split $|h_v|/H_v$ and $|j_v|/J_v$ into dyadic intervals
$(a_v/2,a_v]$ and $(b_v/2,b_v]$. None of these coordinates
is zero. A nonempty box has
$H\prod a_v\gg1$ and $J\prod b_v\gg1$ by norm separation.
Hence there are $O((1+\log K)^{2d})$ choices, since $H,J$ are
polynomially bounded. The number of pairs is
$O(HJ\prod a_vb_v)$, whereas $\prod L_v'\gg L\prod a_vb_v$.
This proves \eqref{eq:qaverage}.

There are $O(U)$ choices of $z$. It follows from
\eqref{eq:qcs}--\eqref{eq:qaverage} and \eqref{eq:qchoose} that
\[
 \left(\frac{|\Sigma|}{UV}\right)^4
 \ll_{\tau} H^{-2}+J^{-1}+\frac{(1+\log K)^{2d}}{L}+K^{-4}
 \ll_{\tau} K^{4\tau}G^{-4}.
\]
This proves the asserted saving. Substitution in \eqref{eq:qcost}
gives $O_{\eps,\tau}(K^{-1/3+\eps+\tau}\sqrt T)$ per box,
also in the trivial range $G\le K^\tau$. Sum the logarithmically
many boxes and the dyadic intervals in $T$. Taking the auxiliary
exponents sufficiently small proves Proposition~\ref{prop:quarter}.

\section{Mollification away from the fixed places}\label{moll}
Fix $0<\theta<1/3$ and $X=K^\theta$. All estimates in this section
are for fixed $\theta$, fixed $S$ and fixed tests. Write $\mu$ for
the ideal M\"obius function, $\varphi(\fa)=\#(\OO_F/\fa)^\times$,
and $\mathcal D$ for the squarefree integral ideals of norm at most
$X$ prime to $S$. The letter $p$ in sums over prime ideals denotes
$\N\p$, so equal norms are counted with their multiplicities.
We use
\begin{equation}\label{Hsize}
 H_S(x)=\sum_{\substack{\N\fd\le x\\(\fd,S)=1}}
        \frac{\mu^2(\fd)}{\varphi(\fd)}
      =\kappa_S\log x+O_{F,S}(1)\quad(x\ge1),\qquad H=H_S(X).
\end{equation}
Indeed the Dirichlet series is $\zeta_F^S(1+s)$ times the product
of $(1-p^{-1-s})(1+p^{-s}/(p-1))$ outside $S$. The product equals
one at zero and its coefficients have an absolutely convergent
logarithmic moment. Convolve with the reciprocal ideal sum, whose
asymptotic with bounded remainder follows by partial summation of
the ideal counting theorem and finite inclusion-exclusion.
We also use the prime ideal theorem for the fixed field in the
forms $\sum_{p\le x}(\log p)/p=\log x+O_F(1)$ and
$\sum_{p\le x}1/p=\log\log x+O_F(1)$ for $x\ge2$.

\subsection{The two quadratic forms}
Wei, Yang and Zhao
\cite[\S1.4.8, (1.20)--(1.21), and \S8.3]{WYZ} use an ideal
mollifier with a quadratic logarithmic weight, as in the classical
construction of Balkanova and Frolenkov \cite[\S8.1]{BF}. We apply
the squarefree inversion of Section~\ref{sec:mollifier} to ideals
prime to $S$. Put
\[
 \alpha(\fa)=\tau(\fa)/\N\fa,\qquad
 \beta(\fa)=\varphi(\fa)/(\N\fa)^2,\qquad
 z_\fd=\frac{\mu(\fd)\N\fd}{\varphi(\fd)}\quad(\fd\in\mathcal D).
\]
Set all other $z_\fd$ equal to zero and define
\[
 x_\fa=\sum_{\fa\fb\in\mathcal D}\mu(\fb)\alpha(\fb)z_{\fa\fb},
 \qquad M(\pi)=\sum_{\fa\in\mathcal D}
       \frac{x_\fa\lambda_\pi(\fa)}{\sqrt{\N\fa}} .
\]
Inversion gives $z_\fd=\sum_{\fd\fb\in\mathcal D}\alpha(\fb)x_{\fd\fb}$.
All summands defining $x_\fa$ have the sign of $\mu(\fa)$ and
\[
 |x_\fa|\le\frac{\N\fa}{\varphi(\fa)}
       \prod_{\substack{p\le X\\\p\notin S}}(1+2/(p-1))
       \ll_\eps K^\eps.
\]
This bound holds for any replacements $|z'_\fd|\le |z_\fd|$.

For the fixed local tests as above,
\begin{align}
 {\cal E}_S(A;ML_S)&=B_+H+o(H),\label{oneM}\\
 {\cal E}_S(A;M^2 L_S^2)&=
   2\kappa_S B_+ H(\log K+\log X)+o(H^2).\label{twoM}
\end{align}
First we justify the error estimates, including for the replacements.
The total error from \eqref{wt} is
$O_\eps(K^{-3/2+\eps}X^{3+\eps})$. In the square,
Hecke multiplication gives the indices $\m=\fa\fb/\fd^2$ for
$\fd\mid(\fa,\fb)$. At each $\m$ the total absolute coefficient is
$\ll_\eps K^\eps/\sqrt m$. Indeed write $\fa=\fd\fa'$, $\fb=\fd\fb'$
and sum $1/\N\fd$ for each of the at most $\tau(\m)$ factorizations
$\fa'\fb'=\m$. Proposition~\ref{prop:quarter} gives total error
$\ll_\eps K^{-1/3+\eps}X=o(1)$, taking $\eps$ small enough.
For comparison, \eqref{abstt} alone gives
$O_\eps(K^{-1/2+\eps}X^2)$, sufficient for $\theta<1/4$.

The first main term uses $\sum x_\fa/\N\fa=H$. This follows
by substitution since $\sum_{\fa\mid\fd}
\mu(\fd/\fa)\tau(\fd/\fa)=\mu(\fd)$ for squarefree $\fd$.
In the second main term the form from $\tau(\m)/\sqrt m$ has entry
\[
 \frac{1}{\N\fa\,\N\fb}\sum_{\fd\mid(\fa,\fb)}
       \N\fd\,\tau(\fa\fb/\fd^2).
\]
Extend the two coefficient arrays by zero to the divisors of
the product of primes in $\mathcal D$. Because $\mathcal D$ is
closed under divisors the inversion still holds on the enlarged set.
The transformation $x\mapsto z$ and the displayed form are tensor
products with factors $V_p$ and $A_p$ below. The term
$-\frac12\log m$ subtracts, at each prime, the same product
with that $A_p$ replaced by $D_p\log p$. The three matrices are
\[
 V_p=\begin{pmatrix}1&2/p\\0&1\end{pmatrix},\quad
 A_p=\begin{pmatrix}1&2/p\\2/p&(p+3)/p^2\end{pmatrix},\quad
 D_p=\begin{pmatrix}0&1/p\\1/p&3/p^2\end{pmatrix}.
\]
Conjugating by $V_p^{-1}$, with transpose on the left, gives
$\diag(1,\beta(\p))$ and
$\left(\begin{smallmatrix}0&1/p\\1/p&-1/p^2\end{smallmatrix}\right)$
for the two forms. Thus the first is
$\sum\beta(\fd)z_\fd^2=H$, so the term $C_{\bk,f}$ in \eqref{tt}
costs $O_f(H)$. The logarithmic contribution, including its sign
and before multiplication by $2\kappa_S B_+$, is
\begin{align*}
 &\sum_{\substack{p\le X\\\p\notin S}}\log p
        \left(\frac{2}{p-1}+\frac1{(p-1)^2}\right)
        \sum_{\p\fd\in\mathcal D}\frac1{\varphi(\fd)}
   =\kappa_S\log^2 X+O_{F,S}(\log(2X)).
\end{align*}
Indeed $z_{\p\fd}=-p z_\fd/(p-1)$ on the indicated support,
and excluding multiples of $\p$ from $H_S(X/p)$ costs
$O_{F,S}(\log(2X)/(p-1))$. The remaining calculation is
$2\sum_{p\le X}p^{-1}\log p\,\log(X/p)=\log^2 X+O_F(\log(2X))$
by integration of the prime sum above. This proves \eqref{twoM}.

\subsection{Size of the mollifier on most of the family}
To keep the threshold close to $(\log K)^{-1/2}$ we adapt the
smoothing argument in Section~\ref{sec:mollifier}.
Fix $0<\delta<1/2$. Take a smooth real function
$w_0$ of compact support, equal to one on $[0,1-\delta]$,
zero on $[1,\infty)$, and between zero and one. Write $M_0$
for the polynomial with $z_\fd$ multiplied by
$w_0(\log\N\fd/\log X)$. Then
\begin{equation}\label{smoothdiff}
 H^{-2}{\cal E}_S(A;(M-M_0)^2 L_S^2)\ll_{f,\theta}\delta+o(1),
\end{equation}
with implied constant independent of $\delta$. Indeed the changed
coefficients for the difference are supported on $\N\fd>X^{1-\delta}$.
Their diagonal form is bounded by
$H_\partial=H_S(X)-H_S(X^{1-\delta})=\delta H+O(1)$.
In a logarithmic term at $\p$ the two indices agree off $\p$.
Writing the larger one as $\p\fd$, the absolute contributions of
the three nonzero entries after the change of variables are bounded by
$1/(\varphi(\fd)(p-1))$ for each cross term and by
$1/(\varphi(\fd)(p-1)^2)$ for the last entry. Each is at most
$1/\varphi(\p\fd)$. Summing $\log p$ over prime divisors costs
at most $\log X$, giving \eqref{smoothdiff}.

Put $R_0=\log\log K$, $Y=K^{1/R_0^4}$, $J=\lceil R_0^2\rceil$,
\[
 S_\pi=\sum_{\substack{p\le Y\\\p\notin S}}
           \lambda_\pi(\p)/\sqrt p,\qquad F_J(s)=(1+s/J)^J .
\]
We claim that
\begin{equation}\label{typ}
 {\cal E}_S(A;M_0^2 F_J(S_\pi)^2)
          \ll_{f,w_0}(\log K)^3 R_0^8,\qquad
 {\cal E}_S(A;S_\pi^2)\ll_f R_0 .
\end{equation}
Replace each $\lambda_\pi(\p)$ by an independent real variable
$t_\p$ of law $(2\pi)^{-1}\sqrt{4-t^2}\,dt$ on $[-2,2]$.
The polynomials for the prime powers are $U_j(t/2)$, where
$U_j(\cos v)=\sin((j+1)v)/\sin v$. By orthogonality the identity
coefficient is the independent expectation. Formula \eqref{ww}
therefore evaluates both sums by multiplying these expectations
by $B$, up to $o(1)$. Indeed the largest norm is
$X^2 Y^{2J}=K^{2\theta+o(1)}$. The sum of absolute coefficients
after multiplication is bounded by
\[
 \left(\sum_{\fa\in\mathcal D}
       |x_\fa|\tau(\fa)/\sqrt{\N\fa}\right)^2
 \left(1+\frac2J\sum_{p\le Y}p^{-1/2}\right)^{2J}
 \ll_\eps X K^\eps ,
\]
using nonnegativity of the Hecke relations and their solution
$\lambda(\fa)=\tau(\fa)$. The second sum is easier. The resulting
error is $O_\eps(K^{-3+\eps}X^4)$.

In the independent model only, Fourier inversion
$w_0(v)=\int\widehat w_0(u)e^{iuv}\dd u$ gives
\[
 M_0=\int_\R\widehat w_0(u)
   \prod_{\substack{p\le X\\\p\notin S}}
   \left(1+e^{iu\log p/\log X}
          \frac{2-\sqrt p\,t_\p}{p-1}\right)\dd u.
\]
Indeed expansion and integration impose the original cutoff and
the weight $w_0$. No expansion with indices beyond $X$ was used
in the trace. Uniformly for $|z|=1$ and $a=0,2,-2$ the local
expectation is
\[
 \mathbb E\left[e^{at/\sqrt p}
      \left|1+z\frac{2-\sqrt p\,t}{p-1}\right|^2\right]
 =1+\frac{1+a^2/2+(4-2a)\Re z}{p}+O(p^{-3/2}).
\]
This uses the mean zero, variance one and bounded support. At $a=2$
the coefficient is exactly three. The other two upper bounds are
five and eleven. For real $s$ we have
$F_J(s)^2\le e^{2s}+e^{-4J-2s}$, using
$(v-1)e^{-v}\le e^{-2}$ at $v=-s/J>1$ in the second range.
Cauchy--Schwarz against $|\widehat w_0(u)|\,du$, followed by
independence and the prime ideal estimates, now gives
\[
 \ll_{f,w_0}(\log Y)^3(\log X/\log Y)^5
              +e^{-4J}(\log X)^{11}+o(1)
\]
for the first sum in \eqref{typ}. The second follows by adding
variances. This proves the claim.

\subsection{The lower bound with a local test}
For any $h(K)\to\infty$ put $b=b_h(K)$. We first show
\begin{equation}\label{smallabs}
 H^{-1}{\cal E}_S(A;\1_{\{|L_S|\le b\}}|ML_S|)=o(1).
\end{equation}
Choose $r_K=\min(h(K)/2,R_0^{1/6})$, eventually positive.
By \eqref{typ}, outside a set of mass $o(1)$ with respect to
$d_S A$, both $|S_\pi|\le r_K\sqrt{R_0}$ and
$|M_0 F_J(S_\pi)|\le(\log K)^{3/2}R_0^5$. On this set of typical
points $\log F_J(S_\pi)=S_\pi+O(S_\pi^2/J)=S_\pi+o(1)$, whence
\[
 H^{-1}|M_0|b\ll_{S,\theta}R_0^5
             \exp\{-(h(K)-r_K)\sqrt{R_0}\}=o(1).
\]
The exceptional set costs $o(1)$ after normalization by Cauchy--Schwarz
and \eqref{twoM}, \eqref{smoothdiff}. Replacing $M_0$ by $M$ costs
$O_{f,\theta}(\sqrt\delta)+o(1)$. First let $K$ grow, then decrease
$\delta$ to zero. This proves \eqref{smallabs}.

On the complement use \eqref{oneM}, \eqref{twoM} and
Cauchy--Schwarz. With $\epsilon_\infty$ fixed we obtain
\begin{equation}\label{condlower}
 \liminf_{K\to\infty}{\cal E}_S(A;\1_{\{|L_S|>b\}})
 \ \ge\ \frac{B_+}{2}\frac{\theta}{1+\theta}.
\end{equation}
Indeed the ratio is $(B_+H)^2/(2\kappa_S B_+ H
(\log K+\log X))$ to leading order when $B_+>0$.
For $B_+=0$ use positivity. At the finitely many removed places
the central factors and their reciprocals are uniformly bounded
by temperedness. Thus the same inequality holds with $L(1/2,\pi)$
in place of $L_S$, by first using $h/2$ in \eqref{condlower}.

Let $\Omega$ denote the local conditions on $\pi=\rho\otimes\chi$
at $S_0$, together with sphericity at $S\setminus S_0$.
Write $b_\Omega$ for their product Plancherel measure. This is
positive and independent of $S$ since each spherical dual has
measure one by inversion at the spherical idempotent. For the
approximations of Lemma~\ref{localtest}, $B\to b_\Omega$.
Under \eqref{sign} we also have $B_+\to 2b_\Omega$. To replace $A$ by
$\1_\Omega$ on either side of \eqref{condlower}, bound the
spectral error by the uniform approximation error times
$\mathcal E_S(A_*;1)$ where $A_*$ is the product of the fixed
conductor cutoffs $E_{R_v}$ of that lemma. This mass is bounded
by \eqref{ww}. The analogous Plancherel mass is finite.
First take the limit in weight for a fixed test, then the uniform
approximation limit. No uniform remainder for the approximants
is required. In particular applying the same argument to
\eqref{ww} at $\m=\OO_F$ gives
$\sum_{\pi\in\Omega}d_S(\pi)\to b_\Omega$ \emph{for either sign}.
The sign condition enters the event estimate through $B_+$.
With \eqref{sign} in force, let $\theta\uparrow1/3$ to obtain
\begin{equation}\label{harm}
 \sum_{\pi\in\Omega}d_S(\pi)\longrightarrow b_\Omega,\qquad
 \liminf_{K\to\infty}
   \sum_{\substack{\pi\in\Omega\\ |L(1/2,\pi)|>b_h(K)}}d_S(\pi)
 \ \ge\ b_\Omega/4 .
\end{equation}
In sums $\pi\in\Omega$ includes sphericity outside $S$ and the
specified infinite components. The family in these sums is
independent of the enlargement of $S$.

\section{Passage to ordinary counting}\label{count}
The factor discarded at a ramified prime can depend on the
representation even at fixed conductor. We keep the incomplete
adjoint value throughout. The next step compares the weights
on the event itself, after the mollifier has been removed.

\begin{lemma}\label{normlemma}
There is a positive $c(F)$, independent of $\pi,S,\bk$, such that
\begin{equation}\label{weight}
 d_S(\pi) W_S(\pi)=\frac{c(F)}{\prod_{v\mid\infty}(k_v-1)}
                 =:a_{\bk}.
\end{equation}
Here $\pi$ is spherical off $S$ at finite places.
\end{lemma}
\begin{proof}
Use the Whittaker norm formula of Michel and Venkatesh
\cite[(2.2)--(2.5), Lemma 2.2.3]{MV} for a cuspidal representation. Changing their Haar measures
to ours introduces only a field constant. In detail, the squared
automorphic norm is a field constant times the completed adjoint
value at one times the product of the local Kirillov integrals
divided by $\zeta_v(1)L_v(1,\Ad\pi)/\zeta_v(2)$, with the scalar
$|\rho_\pi|^2$ extracted. The adjoint value at one is finite and
nonzero by the simple pole of the Rankin--Selberg function
$L(s,\pi\times\widetilde\pi)=\zeta_F(s)L(s,\Ad\pi)$ there. At a good finite place this normalized
factor is one, since for the spherical vector
\[
 \sum_{j\ge0}\lambda_\pi(\p^j)^2p^{-j}
   =\zeta_v(1)L_v(1,\Ad\pi)/\zeta_v(2).
\]
At $v\in S$ the unnormalized integral is exactly one, including
at the different by multiplicative invariance. At a real place it
is $\Gamma(k_v)/(4\pi)^{k_v}$, and the archimedean adjoint
factor cancels. In the finite product the
factors at $S$ cancel $L_v(1,\Ad\pi)$, leaving
$\zeta_v(2)/\zeta_v(1)$ there. The product outside $S$ contributes
$L^S(1,\Ad\pi)=\zeta_F^S(2)W_S(\pi)$. Thus the norm-one
condition reads
\[
 1=c_1(F)|\rho_\pi|^2
    \prod_{v\mid\infty}\frac{\Gamma(k_v)}{(4\pi)^{k_v}}
    \frac{\zeta_F(2)}{Z_S} W_S(\pi).
\]
By the definition of $c_{\bk}$ this gives \eqref{weight} with
$c(F)=(4\pi)^d/(c_1(F)\sqrt D\,\zeta_F(2))$.
For example, on moving a spherical prime $v$ into $S$, the squared
norm of its original local vector is
$\zeta_v(1)L_v(1,\Ad\pi)/\zeta_v(2)$ and that of $h_0$ is one.
The squared global normalizing scalar therefore acquires the
first factor, while $Z_S$ acquires only $\zeta_v(1)$. Hence
\[
 \frac{d_{S\cup\{v\}}(\pi)}{d_S(\pi)}
 =\frac{L_v(1,\Ad\pi)}{\zeta_v(2)} .
\]
\end{proof}

Write $d_0=d_{S_0}$, $W=W_{S_0}$, and for $R\ge2$ put
$S_R=S_0\cup\{\p:\N\p\le R\}$. At good primes define
\[
 w_p(t)=\frac{1+p^{-1}}{(1+p^{-1})^2-p^{-1}t^2},\qquad
 P_R(\pi)=\prod_{\p\in S_R\setminus S_0}w_p(\lambda_\pi(\p)).
\]
The even part of the Hecke generating function gives
\[
 w_p(\lambda_\pi(\p))
  =\sum_{j\ge0}\lambda_\pi(\p^{2j})p^{-j}
  =L_v(1,\Ad\pi)/\zeta_v(2).
\]
In particular \eqref{weight} yields $d_{S_R}=d_0 P_R$ on the
family. All products at fixed $R$ are bounded by temperedness.

In the comparison below we use only the total mass assertion
preceding \eqref{harm}. Thus we allow either choice of global sign
for the family $\Omega$ in this comparison. The set $S_0$ and
all finite local conditions are fixed.

\begin{lemma}\label{locweight}
Uniformly over all subsets $\mathcal A_{\bk}$ of the family in
\eqref{harm},
\[
 \lim_{R\to\infty}\limsup_{K\to\infty}
 \left|a_{\bk}\#\mathcal A_{\bk}-
     \sum_{\pi\in\mathcal A_{\bk}}d_{S_R}(\pi)\right|=0 .
\]
\end{lemma}

\begin{proof}
We prove the stronger assertion that
$\sum_{\pi\in\Omega}d_0(\pi)|W(\pi)-P_R(\pi)|$ tends to zero in
this order of limits. Wei, Yang and Zhao
\cite[\S\S1.2.4, 11.1]{WYZ} adapt to Hilbert modular forms
the short polynomial method of Kowalski and Michel
\cite[\S3.3, Proposition~2]{KM99}. Here we approximate the
incomplete adjoint value after imposing the local conditions.
The zero-density input below is used only for the change of measure.

\smallskip\noindent\emph{A short mean square.}
For arbitrary complex coefficients supported on ideals prime to
$S_0$ of norm at most $K^{1/4}$,
\begin{equation}\label{sieve}
 \sum_{\pi\in\Omega} d_0(\pi)
       \left|\sum_\fa b_\fa\lambda_\pi(\fa)\right|^2
          \ll\sum_\fa |b_\fa|^2 .
\end{equation}
Majorize the family by the fixed conductor cutoffs $A_*$ at $S_0$
and use \eqref{ww}. Hecke multiplication contributes the identity
exactly when the two ideals agree, with multiplicity one. There
are $O_\eps(K^\eps)$ divisors per pair and the index is at most
$K^{1/2}$. The total error is bounded by
$O_\eps(K^{-9/4+\eps}(\sum|b_\fa|)^2)$, which suffices by the
ideal count. This estimate uses only the base set $S_0$ and its fixed conductor cutoffs. In particular
\begin{equation}\label{individual}
 d_0(\pi)\ll K^{-1/8}\log K\qquad(\pi\in\Omega).
\end{equation}
Indeed in \eqref{sieve} take coefficients equal to the eigenvalues
of the given form on primes $p\le K^{1/8}$ outside $S_0$ and on
their squares, and retain this form alone on the left. Its sum of
squares is $\gg K^{1/8}/\log K$ by
$t^2+(t^2-1)^2\ge3/4$ and the prime ideal theorem.

\smallskip\noindent\emph{The exceptional set.}
Since the central character is trivial, $\Ad\pi=\operatorname{Sym}^2\pi$.
This lift is automorphic on $\mathrm{GL}_3$ and is cuspidal
precisely when $\pi$ is not dihedral, by Gelbart and Jacquet
\cite[Theorem~(9.3)]{GJ} and the classification recalled by
Thorner and Zhao \cite[Lemma~3.2(1)--(2)]{ThZ}.
In our family there are $O(1)$
dihedral forms for each $\bk$. Here are details that also control the multiplicities in the
zero count. At $v\in S_0$ the conductor of $\pi=\rho\otimes\chi$
is at most $\operatorname{ord}_v\n+2a(\chi_v)$ by
Lemma~\ref{localtest}, and $\pi$ is spherical elsewhere.
A quadratic character $\nu$ taking one member to another by
twisting must be unramified at every finite $v\notin S_0$.
Indeed the two unramified inducing characters at such a place
would both acquire conductor $a(\nu_v)$, giving conductor
$2a(\nu_v)$ by \cite[\S1.2, conductor table]{Sch}.
At the remaining places the local square class groups are finite,
so all such characters factor through a fixed ray class group,
allowing the real places in the modulus. This argument applies
also to a quadratic self-twist.

For a dihedral $\pi$, the inducing quadratic extension $E/F$
corresponds to a nontrivial self-twist, hence ranges over finitely
many possibilities. Write $\xi$ for the inducing Hecke character.
We recall the local description in \cite[\S3.7]{GJ}. At a split
place the sum of the conductor exponents of its two components
equals that of $\pi_v$. At a nonsplit finite place $v$ with $w\mid v$ and
regular inducing character the exponent of $\pi_v$ is
$f(E_w/F_v)a(\xi_w)+\operatorname{ord}_v\fd_{E/F}$ by
\cite[Theorem~2.3.2]{Sch}, where $f$ denotes residue degree and
$\fd_{E/F}$ the relative discriminant. In the remaining case
$\xi_w=\mu\circ\N_{E_w/F_v}$. Induction of the restriction
of $\mu$ gives $\mu$ tensored with the regular representation
of the quadratic quotient, so the two characters are $\mu,\mu\nu_v$, where $\nu$ corresponds to
$E/F$. Thus $a(\mu)\le a(\pi_v)$ and
$a(\xi_w)\le 2a(\mu)$ since a norm of a unit congruent to one
modulo $\p_v^{a(\mu)}\OO_{E_w}$ is congruent to one modulo
$\p_v^{a(\mu)}$. The norm of any unit is a unit when $\mu$
is unramified. This bounds the finite conductor of $\xi$ in all
cases. The extension must be complex above every real place
by discreteness there. The two possible angular characters above
$v$ have exponents $\pm(k_v-1)$ and the central character fixes
the real norm component. At each fixed infinity type, quotients of
two choices factor through a fixed finite ray class group.

The other lifts have trivial central character and analytic conductor
$\ll K^{C_F'}$ for a field-dependent exponent. Indeed the real
adjoint parameters consist of a sign character and a two-dimensional
parameter of angular weight $2(k_v-1)$. Finite conductors are
bounded since the original ones are bounded. For example on
Weil--Deligne parameters the codimension of inertia invariants of
a tensor product is bounded by the sum of the two codimensions
weighted by the opposite dimensions. Apply this also on the
higher ramification groups and bound the additional monodromy
term by the dimension. Only $S_0$ can contribute. By Ramakrishnan
\cite[Theorem 4.1.2]{Ram}, equality of the adjoint parameters at
almost all primes gives a character twist. Equality of central
characters forces the square of this character to be trivial.
The finite set just described therefore bounds the size of each
fiber of the lift, even without any uniqueness assertion for the
twisting character.

By Thorner and Zaman \cite[Theorem 1.2]{TZ} there is a fixed
$0<\eta<1/8$ such that all but $O(K^{1/16})$ forms in the family
have cuspidal adjoint and no adjoint zero in
\[
  \Re s\ge1-\eta,\qquad |\Im s|\le 2(\log K)^2 .
\]
Their theorem is for the universal family over $F$, with the
central character trivial on the diagonal positive reals. The bound
for $n=3$ is a fixed power of $QT^{[F:\Q]}$ raised to $1-\sigma$.
Use $Q=K^{C_F'+1}$, $T=2(\log K)^2$, $\sigma=1-2\eta$ to cover the closed rectangle and take
$\eta$ sufficiently small, then use the fiber bound.
For fixed $R$ write $\mathcal X$ for the exceptional set,
including the dihedral forms. Since $a_{\bk}\asymp_F K^{-1}$
even for unbalanced weights, \eqref{weight} and
\eqref{individual} give, respectively,
\[
 \sum_{\mathcal X}d_0 W\ll K^{-15/16},
 \qquad
 \sum_{\mathcal X}d_0 P_R\ll_R K^{-1/16}\log K .
\]
Both terms tend to zero. No uniform lower bound for
individual adjoint values is required.

\smallskip\noindent\emph{Approximation off the exceptional set.}
Write $L^*(s)=L^{S_0}(s,\Ad\pi)$. For a nonexceptional form,
\[
 |L^*(\sigma+it)|\le K^{o(1)}
 \qquad(\sigma\ge1-\eta/4,\ |t|\le(\log K)^2).
\]
To see this, take the logarithm continued from the Euler product
on the disk centered at $2+it$ of radius $1+3\eta/4$. The deleted
inverse Euler factors have no zero there by temperedness.
The standard polynomial bound from the functional equation and
Stirling gives $\Re\log L^*\ll\log K$ there. More explicitly,
absolute convergence on $\Re s=2$, the degree-three functional
equation on $\Re s=-1$ and Phragm\'en--Lindel\"of on the intervening
strip give a bound polynomial in the analytic conductor and $2+|t|$.
The finitely many deleted factors cost a bounded amount in this
strip. Borel--Carath\'eodory bounds $|\log L^*|$ by $O_\eta(\log K)$
on radius $1+\eta/2$. It is bounded on radius $1/2$ by the Euler
product. Hadamard's three-circles theorem at radius $1+\eta/4$
therefore gives $O_\eta((\log K)^b)$ with some fixed $b<1$.

For $\Re s>1$ the Hecke identity gives
\[
 \frac{L^*(s)}{\zeta_F^{S_0}(2s)}
  =\sum_{(\fa,S_0)=1}\lambda_\pi(\fa^2)(\N\fa)^{-s}.
\]
Let $Y_1=K^{1/16}$, $Y_2=K^{1/8}$. Mellin inversion yields uniformly
on the good set
\begin{equation}\label{short}
 W(\pi)=\sum_{\substack{\N\fa\le Y_2\\(\fa,S_0)=1}}
       \frac{\lambda_\pi(\fa^2)}{\N\fa}\,e^{-\N\fa/Y_1}+o(1).
\end{equation}
In fact integrate the ratio at $1+s$ against
$\Gamma(s)Y_1^s\,ds/(2\pi i)$ from the line $\Re s=1$,
moving to $-\eta/4$ up to height $(\log K)^2$. The residue is
$W$, the new line costs $Y_1^{-\eta/4}K^{o(1)}$, and the
horizontal integrals and discarded tails are negligible by
exponential gamma decay. The reciprocal zeta factor is absolutely
convergent throughout. The tail beyond $Y_2$ is negligible by
$|\lambda_\pi(\fa^2)|\le\tau(\fa^2)$.

For fixed $R$, expand $P_R$ by the same Hecke identity on ideals
supported on $S_R\setminus S_0$. Its series converges uniformly
and absolutely by the divisor bound. Truncate it at $Y_2$ with
error $o_R(1)$. Subtract from \eqref{short}. On the good set
Cauchy--Schwarz and \eqref{sieve} bound the upper limit of the
absolute sum by a constant times
\[
 \left(\sum_{\substack{(\fa,S_0)=1\\
                   \exists\,\p\mid\fa,\ \N\p>R}}(\N\fa)^{-2}\right)^{1/2}.
\]
Here $\sum_{\Omega}d_0$ is bounded by the sign-independent
mass calculation preceding \eqref{harm}. For the
polynomial difference we enlarged the good set to the entire
family in the nonnegative square, then used dominated convergence
for the square sum of the coefficients. The bound tends to zero.
This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Apply Lemma~\ref{locweight} to the entire family in \eqref{harm}
and to its displayed event. The first application gives
$a_{\bk}\#\calF_{\bk}\to b_\Omega>0$. The second gives lower limit
at least $b_\Omega/4$ after the same scaling. In both applications
$S_R$ is fixed during the weight limit, and the event is in the
full central value, independent of $R$. Divide and use the
bijection $\pi=\rho\otimes\chi$. This proves the theorem.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{hilbertlocal}]
Take $S$ containing $P$. First let $G$ be a product of squares of
real polynomials in the individual coordinates. At $v\in P$ the
coordinate is $\chi_v(\varpi)\lambda_{\pi_v}(\p)$ on the spherical
spectrum. In Lemma~\ref{localtest} multiply the spherical approximant
by the square of the indicated polynomial in
$-\chi_v(\varpi)(\sqrt q+1/\sqrt q)V$ using convolution, with $E_1$
as identity on the line for conductors at most one. This is exact
on the desired coordinate up to the original approximation factor
and vanishes at conductor one. Divide by a fixed upper bound where
necessary. By addition and rescaling we may therefore use finite
positive sums of these tests. They approximate every nonnegative
continuous function uniformly. Indeed the multivariate Bernstein
polynomials on the cube, rescaled to $[0,1]^P$, have nonnegative
coefficients in the product Bernstein basis. Each one-variable
basis function is uniformly approximable by a polynomial square.
All trace estimates used for a fixed test are linear before the
moment inequality, and \eqref{condlower} is additive in the
lower bounds for nonnegative sums.

The spherical Plancherel law is $w_q\,d\mu_{\rm ST}$.
In fact inversion at the identity of the spherical Hecke function
of index $\p^j$ in Section~\ref{mom} gives zero for odd $j$ and
$q^{-j/2}$ for even $j$. These are exactly the Chebyshev moments
of the stated measure by the even generating series in
Section~\ref{count}. Polynomial approximation identifies the law,
which is unchanged by the factor $\chi_v(\varpi)$. Thus $b_\Omega$
in both parts of \eqref{harm} is multiplied by $\nu_P(G)$.
The absolute sum estimate proved in Lemma~\ref{locweight} still
holds after multiplication by a bounded test, with cost at most
its supremum. Divide by the unweighted count. The measures are
absolutely continuous with full support, so approximation of box
indicators from below and above proves the conditional assertion.
\end{proof}
\section{Squarefree level over the rationals}
Let $N$ be squarefree and now allow an arbitrary fixed fundamental
discriminant $D$. Write $N_0=\prod_{p\mid N,\ p\nmid D}p$.
For a pattern of Atkin--Lehner eigenvalues $\eta_p$ of the
original newform, the root number of the twist is
\begin{equation}\label{clas}
 i^K\chi_D(-N_0)\prod_{p\mid N_0}\eta_p .
\end{equation}
This is the formula of Petrow and Young
\cite[\S8.1, (8.1)--(8.2)]{PY}. Indeed the ramified primes of
$\chi_D$ contribute as in Corollary~\ref{rational}, and twisting
a Steinberg representation at $p\mid N_0$ multiplies its sign by
$\chi_D(p)$. At $D=1$ the empty ramified product is one.

\begin{corollary}\label{allpatterns}
In each pattern with \eqref{clas} positive the lower limit is at
least $1/4$ at the threshold of Theorem~\ref{main}. In each negative
pattern all values vanish. If $N_0>1$, the lower limit in the
whole newspace, through all even weights, is at least $1/8$.
\end{corollary}
\begin{proof}
Each pattern gives a product of nonempty local sets for the twisted
representations. For the count alone \eqref{ww}, the approximation
of Lemma~\ref{localtest} and Lemma~\ref{locweight} apply without
the sign condition. In fact they give the same count asymptotic
$a_{\bk}\#\calF_{\bk}\to b_\Omega$ in either sign. Flipping the
Atkin--Lehner sign at one $p\mid N_0$ is effected locally by the
unramified quadratic character $\xi$ with $\xi(p)=-1$. It
interchanges the two Steinberg twists, hence reverses
\eqref{clas}. The twist commutes with twisting by $\chi_{D,p}$.
To compare the two local masses replace the local test $f_p(g)$
by $\xi(\det g) f_p(g)$. This interchanges the spectral traces
on the two sets and preserves the value at the identity, hence
their Plancherel integrals agree after uniform approximation.
No global character realizing this local change is required. Thus the
positive patterns account for half the forms asymptotically.
Apply Theorem~\ref{main} on each positive pattern, separately
in the two even residue classes modulo four.
\end{proof}

For instance, at level $11$ with $D=5$ we have $\chi_5(11)=1$.
When $4\mid K$ the positive Atkin--Lehner eigenspace is the
one to which the quarter bound applies. When $K\equiv2\bmod4$
the negative eigenspace takes its place. With $D=-11$ the
local twist is ramified at $11$, and for $K\equiv2\bmod4$
the bound applies in \emph{both} eigenspaces.

\section*{Acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}
The author gratefully acknowledges partial support from a Simons
Foundation Collaborative Grant (Award~No.~\mbox{MPS-TSM-00007873}).

\section*{Declaration on the use of AI}
\addcontentsline{toc}{section}{Declaration on the use of AI}
\noindent\textit{Manuscript.}
The author used ChatGPT (OpenAI) to develop the mathematical arguments
and to draft and revise the manuscript, including the proofs.

\medskip
\noindent\textit{Formalization.}
The author used ChatGPT and Codex (OpenAI), together with Claude Code
(Anthropic), to generate and revise the Lean~4 code for the relative
formalization of Sections~1--30 described in \S\ref{rem:formal-verification}.
Lean checks the deductions from explicit hypotheses, including
specified results from the literature and conditions on the data.

\medskip
\noindent
The author takes responsibility for the content of the paper and for
the correspondence between the mathematical statements and their
formalizations.

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\small\raggedright

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}\small
\textsc{Ramin Takloo-Bighash}\\
Department of Mathematics, Statistics, and Computer Science (MC 249)\\
University of Illinois at Chicago\\
851 S. Morgan Street, Chicago, IL 60607-7045, USA\\
Office 420 SEO \quad \href{mailto:rtakloo@uic.edu}{\texttt{rtakloo@uic.edu}}
\end{minipage}
\end{document}